\documentclass[a4paper,11pt]{article}
\ifdefined\pdftexversion
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,tikz,xcolor,fancyhdr}
\usetikzlibrary{arrows.meta,calc,positioning,patterns}
\usepackage{mathtools,enumitem,booktabs}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\definecolor{clay}{HTML}{A24419}
\definecolor{hint}{HTML}{526778}
\setlist{leftmargin=*,itemsep=2pt,parsep=0pt,topsep=4pt}
\definecolor{ink}{HTML}{153F59}
\definecolor{sea}{HTML}{007A74}
\definecolor{rust}{HTML}{B84221}
\definecolor{pale}{HTML}{E9F4F2}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\eps}{\varepsilon}
\hypersetup{bookmarksdepth=2,bookmarksnumbered=true,pdftitle={Independent Set versus Clique in Segment Graphs},
 pdfsubject={Geometric approximation algorithms and hardness of approximation},
 pdfauthor={Rishikesh Gajjala and Arindam Khan},
 pdfkeywords={geometric intersection graphs, polygons, independent set,
 maximum clique, approximation algorithms, ordered constraint systems, hardness}}
\title{\bfseries Independent Set versus Clique in Segment Graphs}
\author{
  Rishikesh Gajjala\\
  {\small Pramaana Labs}
  \and
  Arindam Khan\thanks{\href{mailto:arindamkhan@iisc.ac.in}{\texttt{arindamkhan@iisc.ac.in}}}\\
  {\small Indian Institute of Science, Bengaluru, India}
}

\date{}

\newcommand{\blk}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\QP}{\mathrm{QP}}
\newcommand{\SUBEXP}{\mathrm{SUBEXP}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\code}{\mathcal D}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\secant}{\operatorname{sec}}
\begin{document}
\maketitle
\vspace{-2.0em}
\begin{abstract}
Given $n$ line segments in the plane, how many can we choose so that
every two are \emph{disjoint}? How many so that every two
\emph{intersect}? We show that, unless $\NP\subseteq\QP$, these two
problems differ in approximability even for unit segments crossed by
a common line.

For every fixed $\nu>0$, we give a polynomial-time
$O_\nu((\log(2\alpha))^\nu)$-approximation for maximum-weight
independent set, where $\alpha$ is the independence number.
This improves the $O_\nu(\alpha^\nu)$ bound obtained by running
the unweighted algorithm of Cslovjecsek, Pilipczuk, and
W\k{e}grzycki (SODA 2024) on dyadic weight classes.
For every fixed $\eps>0$, we also obtain a $(1-\eps)$-approximation
in time $n^{O_\eps(\log\log n)}$. Both algorithms extend to polygons
of bounded complexity. The key is to describe a balanced division
of an unknown packing using very few bits.

For maximum clique, we give a polynomial-time
$2^{O(\log n/\log\log n)}$-approximation, improving the
$n^{1-\delta}$ bound of Fox and Pach (SODA 2011).
The algorithm uses line transversals to certify that solutions to
different subproblems can be combined. We show that the exponent
is tight up to a constant factor unless $\NP\subseteq\SUBEXP$.
Moreover, even a polylogarithmic approximation in quasipolynomial
time would imply $\NP\subseteq\QP$. Both hardness results hold even
for unit segments crossed by a common line. The reduction uses a
constant-gap PCP whose tests partition into a constant number of
increasing matchings in a common order of the variables.

The clique algorithm extends to convex polygons of bounded complexity.
For concave quadrilaterals and grounded one-bend paths with at most
one crossing per pair, we show that approximating maximum clique within
$(\log n)^C$ is NP-hard for every fixed $C>0$. Under the Projection
Games Conjecture, the hardness factor increases to $n^\delta$ for
some $\delta>0$.
\end{abstract}

\begin{quote}

\medskip
\noindent\textbf{AI Disclosure.}
The results in this paper were obtained through an extended
interaction with GPT Astra 6.3. The authors' contributions consisted
primarily of formulating the research questions, suggesting
directions, guiding successive iterations, and drafting parts of
the manuscript. Almost all mathematical ideas and proofs were
generated by AI. GPT Astra and Claude Fable were also used to
improve the exposition and check the mathematical arguments.
The proofs have not yet been independently verified in full,
and we welcome feedback on their presentation.
\end{quote}
\vspace*{\fill}

\clearpage
\begingroup
\setlength{\parskip}{0pt}
\linespread{0.92}\footnotesize
\tableofcontents
\endgroup
\clearpage

\section{Introduction}
\emph{Maximum independent set} and \emph{maximum clique} are two fundamental
problems in combinatorial optimization. On general graphs, they
are equivalent by complementation. In a geometric intersection
graph, however, the two problems ask for quite different
configurations of the same objects. We study how this distinction
affects the approximability of the two problems for one of the
simplest geometric objects, a line segment in the plane.

The \emph{intersection graph} of a family of objects has one vertex for
each object and an edge between two vertices precisely when the
corresponding objects intersect. A \emph{segment graph} is the intersection
graph of a family of line segments in the plane. Given such a
family, the maximum independent set problem asks for a largest
subfamily of pairwise disjoint segments, and the maximum clique
problem asks for a largest subfamily of pairwise intersecting
segments. We denote their respective sizes by $\alpha$ and
$\omega$. In the weighted versions, each segment has a nonnegative
weight and the objective is to maximize the total weight of the
chosen subfamily.

We assume throughout that the geometric representation is given.
The input consists of $n$ closed objects with rational coordinates
and, in the weighted case, nonnegative rational weights. A single
point of contact counts as an intersection. Polygons include their
interiors. A line stabs a family if it meets every member.
We use $\log$ for the binary logarithm and $\ln$ for the natural logarithm.
Running times omit polynomial factors in the binary input length
$\mathcal L$ unless stated otherwise.

One reason to study the two problems together comes from graph
coloring. Suppose that intersecting objects cannot be selected
in the same round. An independent set is a collection that can
be selected in one round, whereas a clique of size $t$ certifies
that at least $t$ rounds are necessary to select all the objects.
Thus, if $\chi$ denotes the chromatic number of the intersection
graph of $n$ objects, then $\chi \ge \max\{n/\alpha,\omega\}$.
The connection is also algorithmic. Repeatedly finding a large
independent set gives a natural approach to coloring, and repeatedly
finding a large clique gives the analogous approach to covering
the vertices by cliques.

For arbitrary segments, Fox and Pach~\cite{fp} gave a polynomial-time
$n^\eps$-approximation for independent set for every fixed $\eps>0$.
Cslovjecsek, Pilipczuk, and W\k{e}grzycki~\cite{cpw} subsequently
improved the factor to $\alpha^\eps$. For clique, Fox and
Pach~\cite{fp} obtained an $n^{1-\delta}$-approximation for an
absolute constant $\delta>0$. They asked whether clique, too,
admits an $n^\eps$-approximation for every fixed $\eps>0$.
Their question applies more generally to curves with a bounded
number of intersections per pair.

We answer this question affirmatively for segments. Assuming
$\NP\not\subseteq\SUBEXP$, we also determine the polynomial-time
approximation threshold for clique up to a constant factor in
the exponent. Our main finding is that the two problems differ
at the scale of polylogarithmic approximation.\footnote{Throughout
the paper, $\QP$ and $\SUBEXP$ denote the
complexity classes $\bigcup_{d>0}\mathrm{DTIME}(2^{(\log s)^d})$
and $\bigcap_{a>0}\mathrm{DTIME}(2^{s^a})$, respectively, where
$s$ is the input length.}

\begin{quote}
For every fixed $\nu>0$, maximum-weight independent set on segments
admits a polynomial-time $O_\nu((\log(2n))^\nu)$-approximation.
However, unless $\NP\subseteq\QP$, maximum clique admits no polylogarithmic
approximation even in quasipolynomial time.
\end{quote}

The separation already holds for unit segments whose left and
right endpoints lie in arbitrarily small fixed disks about $(0,0)$
and $(1,0)$, respectively. In particular, a single vertical line
meets every segment. Thus the freedom to move the endpoints in two
small neighborhoods suffices to separate the two problems even
when all lengths are equal.

\subsection{Our results}\label{sec:results}
Table~\ref{tab:bounds} summarizes the bounds for segments.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}p{.345\linewidth}p{.335\linewidth}p{.32\linewidth}@{}}
\toprule
\textbf{Problem on segments} & \textbf{Earlier guarantee} & \textbf{This paper} \\
\midrule
Independent set & $\alpha^\nu$~\cite{cpw} & $O_\nu((\log(2\alpha))^\nu)$\\
Weighted independent set & $O_\nu((r^*)^\nu)$~\cite{cpw}$^{*}$ &
$O_\nu((\log(2r^*))^\nu)$\\
Time for a weighted\newline $(1-\eps)$-approximation &
$2^{\poly(\log n,1/\eps)}$~\cite{ahw,pvw} &
$n^{O_\eps(\log\log(4n))}$\\
Maximum clique & $n^{1-\delta}$~\cite{fp} & $2^{O(\log(2\omega)/\log\log(4\omega))}$\\
\midrule
\multicolumn{3}{@{}l}{Hardness of maximum clique on unit segments stabbed by one line}\\
\textbf{Assumption} & \textbf{Time bound} & \textbf{Hardness factor}\\
\midrule
$\mathrm{P}\ne\NP$ & Polynomial & Every constant $C>1$\\
$\NP\not\subseteq\QP$ & Quasipolynomial & $2^{(\log n)^{1-\gamma}}$\\
$\NP\not\subseteq\SUBEXP$ & Polynomial & $2^{c_0\log n/\log\log n}$\\
\bottomrule
\end{tabular}
\caption{Approximation bounds for segments. The algorithms are deterministic and run in polynomial time
unless indicated otherwise. Here $\alpha$ and $\omega$ are the independence and clique
numbers, and $r^*$ is the minimum cardinality of a maximum-weight
independent set, taken to be one if all weights vanish.
The constants $\nu,\eps,\gamma\in(0,1)$ are arbitrary, and $\delta,c_0>0$
are absolute constants. Section~\ref{sec:related} derives the starred
bound.
}
\label{tab:bounds}
\end{table}

\blk{Maximum-weight independent set}
We call a family of pairwise disjoint objects a \emph{packing}. Our
algorithm allows each object to be a nonempty connected union of
at most $k$ pieces, each a closed segment or a filled triangle.
The pieces of an object may overlap. This includes polygonal chains
with at most $k$ edges and, by triangulation, simple polygons with at
most $k$ sides. Polygons with holes require $O(k)$ triangles when
$k$ counts all boundary edges. There is no restriction on the
number of distinct directions among the input edges.

We state the result with a bound $r$ on the number of objects
that may be selected. This formulation allows the approximation
factor and the running time of the approximation scheme to depend
on the size of the solution.

\begin{theorem}[Weighted packing]\label{thm:packing}
Let $\OPT_r$ be the maximum weight of a packing of at most $r$
objects, where $1\le r\le n$. For fixed $k$, both of the
following algorithms return a packing of at most $r$ objects.
\begin{enumerate}
\item For $0<\nu\le1$, there is an
$O_{k,\nu}((\log(2r))^\nu)$-approximation in time
$n^{O_k(1/\nu)}\operatorname{poly}(\mathcal L)$.
\item For $0<\eps<1$, one can obtain weight at least
$(1-\eps)\OPT_r$ in time
\[
        n^{O_k((\log\log(4r)+\log(1/\eps))/\eps)}
        \operatorname{poly}(\mathcal L).
\]
\end{enumerate}
\end{theorem}

Taking $r=n$ gives the unrestricted problem. For a sharper bound,
let $r^*$ be the minimum cardinality of a maximum-weight packing,
with $r^*=1$ if all weights vanish. Trying all values of $r$ and
keeping the heaviest packing gives an approximation factor of
$O_{k,\nu}((\log(2r^*))^\nu)$, since the optimum for $r=r^*$ is
the unrestricted optimum. In particular, $r^*\le\alpha$, with
equality for unit weights. For fixed $\eps>0$, the second
algorithm gives a $(1-\eps)$-approximation in time
$n^{O_{k,\eps}(\log\log(4n))}$.

\blk{Maximum clique}
For clique, convexity plays an essential role in our algorithm.
We first give the guarantee for segments and convex polygons and
then examine what happens when a polygon has a single reflex vertex.

\begin{theorem}[Clique approximation]\label{thm:clique}
For every fixed $k\ge3$, maximum clique on line segments and
convex polygons of at most $k$ sides admits a deterministic
polynomial-time approximation with factor
\[
                  2^{O_k(\log(2\omega)/\log\log(4\omega))}.
\]
For nonnegative rational weights the same bound holds with
$\omega$ replaced by the size $r$ of a smallest maximum-weight
clique, taking $r=1$ if the optimum weight is zero.
\end{theorem}

In particular, the approximation factor on segments is
$2^{O(\log n/\log\log n)}=n^{o(1)}$. How much smaller can the
exponent be? Keil and Mondal~\cite{km} proved that computing a
maximum clique is NP-hard even for unit segments stabbed by a
common line. We show that this restricted family already exhibits
the full difficulty of approximation, up to a constant in the exponent.

\begin{theorem}[Clique hardness]\label{thm:hard}
For maximum clique on $N$ represented segments, the following
hold even for unit segments whose relative interiors meet one
common line. Their left and right endpoints may be confined to
arbitrarily small fixed disks about $(0,0)$ and $(1,0)$,
respectively, and every intersection is a proper crossing.
\begin{enumerate}
\item For every constant $C>1$, approximating within $C$ is NP-hard.
\item Unless $\mathrm{NP}\subseteq\mathrm{QP}$, for every fixed
$0<\gamma<1$ there is no quasipolynomial-time approximation within
$2^{(\log N)^{1-\gamma}}$.
\item If $\mathrm{NP}\not\subseteq\mathrm{SUBEXP}$, there is a
constant $c_0>0$ for which no polynomial-time algorithm approximates
within $2^{c_0\log N/\log\log N}$ for all sufficiently large $N$.
\end{enumerate}
The endpoints have rational coordinates of $O((\log N)^2)$ bits,
or $O_C(\log N)$ bits in the first assertion. All three bounds
hold also for congruent isosceles triangles and for congruent
rectangles, in each case with arbitrary orientations and a common
line through all the interiors. The aspect ratio can vary with the
instance.
For these polygons they hold for closed intersection, interior
intersection and intersection of the boundary curves.
\end{theorem}

Together, Theorems~\ref{thm:clique} and~\ref{thm:hard}(3) give
a polynomial-time approximation threshold of
\[
                       2^{\Theta(\log n/\log\log n)}
\]
as a function of the number of segments, assuming
$\NP\not\subseteq\SUBEXP$. The separation from independent set
uses only the weaker assumption $\NP\not\subseteq\QP$, by
Theorem~\ref{thm:hard}(2). The lower bounds also apply to
two-sided estimates of $\omega$ by taking a gap larger than
the square of the desired factor and adjusting the parameters.

\blk{A PCP with ordered tests}\phantomsection\label{sec:orderedintro}%
The main ingredient in the hardness proof is a refinement of the
PCP theorem that may be of independent interest. Consider a binary
constraint system over a finite alphabet. Each test specifies an
ordered pair of variables, possibly equal, and a relation on their
symbols. The error of an assignment is the fraction of tests it
fails, counting repetitions. We assume that the list of tests is
nonempty.

Fix a total order on the variables. A collection of tests is an
increasing matching if its pairs can be listed as
$(u_1,v_1),\ldots,(u_m,v_m)$ with
\[
                u_1<\cdots<u_m
                \qquad\text{and}\qquad
                v_1<\cdots<v_m.
\]
A variable may occur once on each side. To visualize this condition,
place two copies of the variables in the same order on two parallel
lines. Draw each test $(u,v)$ as a segment joining $u$ on the first
line to $v$ on the second. The segments are pairwise disjoint
precisely when the tests form an increasing matching.

\begin{theorem}[Ordered constraint systems]\label{thm:ordered}
There are absolute positive integers $q_*,k_*$ and a rational
$\delta_*>0$ with the following property. Given a Boolean circuit
verifying a witness, one can construct in deterministic polynomial
time a binary constraint system over an alphabet of size $q_*$,
a total order on its variables and a partition of its tests into
at most $k_*$ increasing matchings in this order. If the circuit
accepts some witness, the system is satisfiable. From any assignment
of error less than $\delta_*$ one can recover an accepting witness
in polynomial time.
\end{theorem}

Bounded degree alone allows us to partition the tests into a
constant number of matchings. The additional requirement is that
\emph{one order} makes all these matchings increasing while the
soundness gap remains constant. In the geometric reduction, the
number of matchings controls how many auxiliary segments we need.
Their contribution to the clique number is additive, so controlling
this number is essential to preserving the gap.

\blk{The role of convexity}\phantomsection\label{sec:convexityintro}%
Theorem~\ref{thm:packing} gives the same guarantees for convex and
concave quadrilaterals. For clique, the two classes have different
approximation thresholds under $\NP\not\subseteq\SUBEXP$. Indeed,
Theorem~\ref{thm:clique} and Corollary~\ref{grid:cor:hardness} give
\[
\begin{array}{ll}
\text{Convex quadrilaterals} &
  2^{O(\log n/\log\log n)}\text{ approximation},\\[3pt]
\text{Concave quadrilaterals} &
  2^{\Omega((\log n)(\log\log\log n)/\log\log n)}\text{ hardness}.
\end{array}
\]
The factor $\log\log\log n$ in the exponent separates the two
bounds. The same hard instances can be represented by grounded
one-bend paths with at most one crossing per pair. Each such path
has one endpoint on a common line and otherwise lies in the same
open halfplane bounded by that line.

For concave quadrilaterals and for these grounded paths,
approximating clique within $(\log n)^C$ is NP-hard for every fixed
$C>0$. Thus the separation from independent set on these classes
requires only $\mathrm P\ne\NP$. Under the
Projection Games Conjecture~\cite{pgc}, the hardness factor increases
to $n^\delta$ for some constant $\delta>0$. Consequently, assuming
this conjecture and $\mathrm P\ne\NP$, the answer to the question
of Fox and Pach~\cite[Theorem~5.1 and concluding remarks]{fp}
changes when we allow a single bend, even if each pair of curves
still crosses at most once.

\blk{Coloring and clique cover}
Repeatedly removing an approximate independent set or clique gives
algorithms for coloring and minimum clique cover, respectively.
For segments the approximation factors are
$O_\nu((\log(2n/\chi))^{1+\nu})$ and
$2^{O(\log(2n/c)/\log\log(4n/c))}$, where $\chi$ is the chromatic
number and $c$ is the minimum clique cover size
(Corollaries~\ref{thm:color} and~\ref{cor:weighted-clique}).

\subsection{Our techniques}\label{sec:overview}

Both approximation algorithms build a solution by combining
solutions to smaller instances. For independent set, a geometric
partition gives a simple rule for combining solutions. Objects
contained in distinct open regions are disjoint. For clique, we
must ensure that every candidate in one subproblem intersects
every candidate in each of the others. A common difficulty arises
in both algorithms. To obtain the desired approximation factors,
we need divisions whose geometric descriptions appear to require
many input indices. Enumerating even a logarithmic number of such
indices would take quasipolynomial time. We show how to describe
an entire division in $O(\log n)$ bits for fixed approximation
parameters.

\subsubsection{Describing a balanced division of a packing}

Consider first $n$ unweighted segments and let $L=\lceil\log(2n)\rceil$.
Suppose that a polygonal cut with $M$ sides divides a packing into
balanced parts at the cost of discarding an $O(1/M)$ fraction of
its members. Over $O(L)$ levels, the approximation factor would be
$\exp(O(L/M))$. For a factor of $(\log n)^\nu$, we would therefore
like to take $M$ of order $L/(\nu\log L)$. Even if one input index
sufficed to specify each side, listing the indices separately could
require $\Theta(L^2/(\nu\log L))$ bits. A running time of
$n^{O(1/\nu)}$ allows only $O(L/\nu)$ bits per division, or about
$\log L$ bits per side on average.

Our starting point is to allow different sides to have different
description lengths. A few supporting lines can be specified by
their indices in a global list. Most must come from much shorter
local lists that depend on earlier choices. Two difficulties arise.
The current lists may omit the lines needed for a good division.
Even if the lists suffice, reconstructing them may require the
entire history of the subproblem.

\blk{Finding a division or learning about the packing}
Fix a packing for the analysis. For each member $s$ of the packing,
maintain a probability distribution $Q_s$ on the input, initially
uniform. We interpret $-\log Q_s(s)$ as the number of bits still
needed to identify $s$. When a suitable division is unavailable,
we find a test segment, called a gate, that meets many members of
the packing. For many such $s$, a common geometric parameter
specifies a set of small $Q_s$-mass containing $s$. Increasing the
relative weight of this set shortens the description of $s$.
The gain comes from specifying the gate and the parameter once
for many members of the packing.

The update can decrease $Q_s(s)$ for other members meeting the gate.
We bound this loss by ensuring that the product of the normalization
factors for each $s$ along a branch is bounded by a constant.
If the useful updates for $s$ multiply its unnormalized mass by
$2^{a_1},\ldots,2^{a_j}$, then
\[
              \frac{2^{a_1+\cdots+a_j}}{n}
              \le O(1)Q_s(s)\le O(1).
\]
Thus the total gain for a single member is at most $\log n+O(1)$
bits. This bound limits how often tests can take the place of
balanced divisions.

\blk{Why a short division exists}
In the absence of a useful test, we prove that a balanced cycle
of small cost exists in a suitable planar map
(Lemma~\ref{lem:short-disk}). The cost of each straight portion
accounts both for specifying its supporting line and for the
packing members it meets. Let $\Lambda$ be the minimum cost of
a balanced cycle. Parametrize a minimizing cycle by cost and map
it around a square of perimeter $\Lambda$. A short path through
the heavier of the two disks bounded by the cycle cannot join
points far apart on the square, since it would yield a cheaper
balanced cycle.

This observation allows us to extend the map over the disk and
estimate the area of its image at successively finer scales.
At each scale, the absence of a useful test lets us charge the
area still to be covered to packing members whose descriptions
remain expensive at that scale. Summing these charges gives
$\Lambda^2=O(\Lambda M+M^2)$, and hence $\Lambda=O(M)$.

\blk{How much history a subproblem needs}
A test changes the distributions without cutting the current region.
Several levels later, we cut along a selection of the earlier gates.
The delay allows the packing to split into smaller subproblems
before these cuts are made. A probabilistic argument shows that
some choice of gates preserves enough of the packing and limits
the history needed to reconstruct the local lists. The dynamic
program itself is deterministic. It enumerates short descriptions
of individual transitions and uses the subdivisions they specify.
The distributions associated with the unknown packing enter only
in the analysis.

To handle weights, we represent an object by a collection of nested
boundary curves. Disjoint curves can enclose overlapping regions,
so the dynamic program also records which object encloses each
hole of a subproblem. A bound on the total number of holes in a
transition keeps the additional indices within the same bit budget.

For an integer $1\le q\le r$, the resulting tradeoff is
\[
 \underbrace{O_k(q\log(2n))}_{\text{bits per transition}},
 \qquad
 \underbrace{n^{O_k(q)}}_{\text{running time}},
 \qquad
 \underbrace{\exp\!\left(O_k\!\left(
       \frac{\log\log(4r)+\log q}{q}\right)\right)}_{\text{approximation factor}}.
\]
Theorem~\ref{thm:poly} makes this tradeoff precise. Taking $q$ of
order $1/\nu$ gives the polynomial-time guarantee. For fixed
$\eps$, taking $q$ of order $\log\log(4r)$ suffices for a
$(1-\eps)$-approximation, with exhaustive search when $q>r$.

\subsubsection{Combining cliques using line transversals}

A family of compact convex sets is pairwise intersecting if and
only if in every direction there is a line meeting all its members.
Indeed, the projections of a clique onto any axis are pairwise
intersecting intervals and hence have a common point. Conversely,
two disjoint compact convex sets can be strictly separated.

For polygons, after a shear, it suffices to consider the slopes
of the input sides. For each such slope $x$, let $I_P(x)$ be the
interval of intercepts of lines of slope $x$ meeting polygon $P$.
For a clique $S$ we can choose
\[
                      X(x)\in\bigcap_{P\in S} I_P(x).
\]
If we knew these intercepts for a maximum clique, we could simply
take all polygons meeting every chosen line. The difficulty is that
there may be linearly many slopes.

\blk{Sampling directions}
For $m=|S|$, sample $O(B)$ slopes so that each open gap between
successive samples contains $O_k(m/B)$ side slopes of members
of $S$, counted with multiplicity. Interpolate the sampled
intercepts linearly. A polygon meeting the sampled lines can
miss an interpolated line only in a gap containing a slope of
one of its own sides. We say that the polygon fails this gap.

The polygons that fail no gap form a clique. A second useful case
arises when two polygons fail the same gap from the same side.
Extending the affine piece of the interpolation beyond the gap
shows that their projection intervals overlap everywhere outside
the gap (Lemma~\ref{lem:failed}). Hence all polygons failing the
same two gaps on prescribed sides form a clique. For each slope,
at least one of the two gaps certifies the required overlap.

It remains to handle polygons that fail exactly one gap. We would
like to recurse separately on each gap, since at most $O_k(m/B)$
members of $S$ fail any one gap. To combine the answers, we use
common supporting lines to pairs of ranges of the graph of $X$.
These lines bound the admissible intercepts within each range.
A polygon with $p$ sides requires special treatment in only $O(p)$
ranges. By retaining a suitable subset of the gaps, we preserve a
constant fraction of the clique and ensure that every candidate
in one child intersects every candidate in every other child.

\blk{Sharing the description}
With a constant loss per division and a reduction from $m$ to
$O_k(m/B)$ members per child, we would like $B$ to grow as a
small power of $\log\omega$. This would give only
$O_k(\log\omega/\log\log\omega)$ divisions along a branch.
But even one independently chosen input index per child could
require $\Theta(B\log n)$ bits.

We therefore require siblings to use the same subset of the input,
called a \emph{window}. Within a window we round the geometric
restrictions inwards, using a short list of choices. If enough
of the clique survives, we can describe all children together in
$O_k(\log n)$ bits. Otherwise, the lost candidates are covered by
a small collection of much smaller windows. We follow just one
of these windows. We charge the loss in clique size to the
decrease in window size. The algorithm checks all adjacencies
between candidate sets directly.
The analysis bounds the loss by tracking the two quantities
that can decrease, the clique size and the window size. Together
they contribute only $O_k(\log\omega/\log\log\omega)$ to the
logarithm of the approximation ratio.

\subsubsection{Preserving a gap in the reduction to unit segments}

Why do we need an ordered PCP? Consider a system of $m$ tests and
form its conflict graph $H$. A vertex specifies an accepting local
assignment to one test. Two vertices are adjacent if they disagree
on a shared variable. Thus $\alpha(H)$ is the maximum number of
simultaneously satisfiable tests. We want to represent conflicts
by disjoint pairs of segments, so that a consistent set of local
assignments gives a clique.

\blk{The cost of representing conflicts}
Given an ordering of the $v$ vertices of $H$ in which the $e$
oriented edges split into $d$ increasing matchings, we replace
vertices and edges by paths and realize the resulting graph as
the disjointness graph of segments. The intersection graph $G$
of these segments satisfies
\[
           |V(G)|=(4d+1)v+12e,\qquad
           \omega(G)=2dv+6e+\alpha(H).
\]
The additive term explains the importance of the order. For a
bounded-degree system over a fixed alphabet, $v+e=O(m)$. To
preserve a gap of $\Omega(m)$ in $\alpha(H)$ as a constant
relative gap in $\omega(G)$, we also need to control $d$.
The increasing matchings of Theorem~\ref{thm:ordered} induce
a constant number of increasing matchings of conflicts.

\blk{Obtaining a common order}
Routing bounded-degree tests through a network of logarithmic
depth costs a logarithmic factor in the gap. A single violated
equality on a long route can conceal an inconsistent answer.
Gap amplification by walks can recover this loss, but the new
tests need no longer respect the order of the original tests.

We therefore postpone the choice of a linear order until after
amplification. In the meantime, we represent tests by permutations
of a product of groups. In each coordinate the permutation acts
by left multiplication, with the multiplier determined by earlier
coordinates. Such permutations are closed under composition and
inversion, precisely the operations needed to follow walks.

After $O(\log\log n)$ rounds of amplification, where $n$ is the
size of the initial bounded-degree system, we encode all the
permutations in a common order. Consecutive copies of cyclic
coordinates handle wraparound. To decode an assignment, we
compare two routes to the same encoded answer, one testing a
predicate and the other testing equality. This final encoding
loses only a constant factor in the gap.

\blk{Taking powers}
We first insist that every segment have horizontal span one.
Substitute a thin affine copy of the drawing at each segment.
All pairs between two copies cross if their hosts cross, and
none do if their hosts are disjoint. Iterating gives the
lexicographic power $G^{\circ t}$, with $N=N_0^t$ vertices and
clique number $\omega(G)^t$, where $N_0=|V(G)|$. Only now do
we compress vertically and use a rational parametrization of
the unit circle to make every Euclidean length one.

The gap grows as $2^{\Omega(t)}$. A sufficiently large constant $t$
gives NP-hardness for any prescribed constant factor.
Taking $t$ to be a power of $\log s$, where $s$ is the number
of 3-SAT variables, gives the quasipolynomial-time lower bound.
For the tight bound, $\NP\not\subseteq\SUBEXP$ rules out a
$2^{O(s^\beta)}$-time algorithm for 3-SAT on $s$ variables for
some $\beta>0$, up to polynomial factors in the input length.
Removing duplicate clauses gives $N_0\le s^{O(1)}$. Taking $t=\lceil s^{\beta/2}\rceil$ gives
$\log N=O(t\log s)=O(t\log\log N)$, yet the reduction and a
polynomial-time algorithm on its output would take only
$2^{o(s^\beta)}$ time up to polynomial factors. This accounts for
the $\log\log N$ in the denominator of the exponent.

\subsubsection{What one bend permits}

A concave quadrilateral and its convex hull have the same
projection onto every line. A small polygon inside the missing
triangle can therefore pass every projection test and still be
disjoint from the quadrilateral. The two arms of a one-bend path
allow us to exploit this loss of information to encode arbitrary
bipartite binary constraints directly.

Index the rows and columns of a grid by the two sets of variables.
For each test, put a record for every accepting pair of answers
in the corresponding cell. We draw a path for each record so that
a clique imposes weakly decreasing row answers along each row and
weakly decreasing column answers along each column. An assignment,
however, requires the same answer at every occurrence of a variable.

We bridge this difference by repeating the grid in $M$ row blocks
and $M$ column blocks. In each block pair, decode a variable by
its largest selected answer. For a fixed record in a fixed row
block, only its first selected occurrence can disagree with the
decoded row answer. Every later occurrence forces the maximum
in its block pair to equal that answer by monotonicity. The same
argument applies to columns. Thus, among the $M^2$ copies of
each record, at most $2M$ selected copies are lost in decoding.
Closing each path near its bend realizes the same graph by
concave quadrilaterals.

\subsection{Related work}\label{sec:related}

\blk{Independent set and geometric packing}
Agarwal and Mustafa~\cite{am} gave a polynomial-time algorithm
that finds at least $\sqrt{\alpha/(2\log(2n/\alpha))}$ pairwise
disjoint segments. Fox and Pach~\cite{fp} obtained an
$n^\eps$-approximation for every fixed $\eps>0$ for curves with
a bounded number of intersections per pair. Cslovjecsek,
Pilipczuk, and W\k{e}grzycki~\cite{cpw} obtained an
$\alpha^\eps$-approximation in the more general setting of
connected subgraphs of a planar host graph. For segments, such
a host is obtained by subdividing their union at endpoints and
crossings. For polygons, one can triangulate the arrangement.

The earlier weighted bound in Table~\ref{tab:bounds} follows from
the unweighted algorithm of~\cite{cpw} by grouping weights into
dyadic classes. Let $W>0$ be the largest individual weight and
fix a maximum-weight packing of minimum size $r^*$. Its members
of weight below $W/(2r^*)$ contribute at most half the optimum.
Thus $O(\log(2r^*))$ classes account for at least half the optimum
weight. Run the unweighted algorithm with exponent $\nu/2$ on
every nonempty class of positive weights. In a class containing
$m>0$ members of the optimum, it returns at least
$m^{1-\nu/2}\ge m/(r^*)^{\nu/2}$ members. Since weights in one
class differ by at most a factor of two, the heaviest answer gives
an approximation factor of
$O((r^*)^{\nu/2}\log(2r^*))=O_\nu((r^*)^\nu)$ without prior
knowledge of $r^*$.

For connected subgraphs of a planar host graph, the exact
algorithm of Marx and Pilipczuk~\cite{mp} runs in time
$n^{O(\sqrt r)}$ in our setting. Pilipczuk, van Leeuwen, and
Wiese~\cite{pvw} gave a quasipolynomial-time approximation scheme
in the planar host model. For weighted polygons, Adamaszek,
Har-Peled, and Wiese~\cite{ahw} obtained such a scheme by recursive
geometric dissection. Our approach also uses recursive dissection.
The key issue for polynomial running time is the total number
of bits needed to specify a division, including the information
inherited from earlier divisions.

Stronger guarantees are known under restrictions on the directions
of the input edges. Grandoni et al.~\cite{ghmt} gave an
$8d/3$-approximation for unweighted packing of convex polygons
whose sides use a fixed set of $d$ directions. Cslovjecsek,
Pilipczuk, and W\k{e}grzycki~\cite{cpwesa} gave a parameterized
approximation scheme for weighted axis-parallel segments with a
cardinality bound. Theorem~\ref{thm:packing} allows even the $3n$
sides of $n$ triangles to have distinct directions.

When a common line stabs all the segments, the order in which it
meets the members of a packing gives a natural starting point for
a sweep. Reducing an arbitrary instance to stabbed families can
cost a logarithmic factor, which would already exceed our target
for $\nu<1$. The balanced cycles of Section~\ref{sec:disk-network}
allow us to treat the entire family at once.

\blk{Maximum clique}
Brimkov et al.~\cite{brimkov} proved that the number of maximal
cliques is polynomial for convex polygons with a fixed global set
of side directions. In this case one can also enumerate a common
transversal for each of the constantly many relevant directions.
Section~\ref{sec:convex} addresses the case in which the number
of directions can grow linearly with the input size.

The clique guarantee of Fox and Pach~\cite{fp} extends to segments
with collinear overlaps. To see this, thicken each segment by taking
its Minkowski sum with a small square, using equal squares for equal
lengths and slightly larger squares for shorter segments. Disjoint
pairs stay disjoint, and intersecting pairs now overlap in their
interiors. Noncontainment witnessed by an endpoint at positive
distance persists. In a nested pair the shorter segment now has
greater transverse width. Tiny generic translations separate
identical copies and avoid coincident sides. The polygon boundaries
therefore realize the graph with constantly many crossings per pair.

Cabello, Cardinal, and Langerman~\cite{ccl} proved NP-hardness for
clique by representing complements of even subdivisions of planar
graphs. The disjointness graphs in their construction are planar,
so Baker's approximation scheme~\cite{baker} applies to independent
set on those graphs. Keil and Mondal~\cite{km} proved NP-hardness
of exact computation for unit segments stabbed by a common line.
For grounded one-bend strings, Keil et al.~\cite{kmmn} proved
APX-hardness. The reduction in Section~\ref{sec:nonconvex}
starts from arbitrary bipartite binary constraints and gives
hardness for every polylogarithmic factor.

\blk{Gap amplification and ordered constraints}
Our proof of Theorem~\ref{thm:ordered} builds on Dinur's gap
amplification framework~\cite{dinur} and the analysis of assignment
testers by Goldreich and Meir~\cite{gm}. Two types of expanders
serve different purposes. We use Kassabov's expanders~\cite{kass}
in the construction of permutations on products of groups.
The monotone expanders of Bourgain and Yehudayoff~\cite{by} let
us enforce agreement among copies of a variable using increasing
matchings. The additional difficulty is to arrange the original
predicates and the consistency tests in the same order while
preserving a constant gap.

\subsection{Organization}\label{sec:organization}

Sections~\ref{sec:pack}--\ref{sec:retention} prove
Theorem~\ref{thm:packing}. Section~\ref{sec:pack} introduces the
description costs, Section~\ref{sec:disk-network} proves the
balanced division lemma, and Section~\ref{sec:retention} bounds
the total loss and gives the dynamic program.
Section~\ref{sec:convex} proves Theorem~\ref{thm:clique}
independently of the packing algorithm.

Section~\ref{sec:hardness} derives Theorem~\ref{thm:hard} from
the ordered constraint theorem. Section~\ref{sec:expansion}
proves Theorem~\ref{thm:ordered} and can be read independently
of the geometric arguments. Section~\ref{sec:nonconvex} treats
grounded one-bend paths and concave quadrilaterals. We conclude
with open problems. Appendix~\ref{grid:sec:orth} gives an
orthogonal representation of the graphs in
Section~\ref{sec:nonconvex} on an integer grid.

\section{Information-efficient geometric dissections}\label{sec:pack}

We prove Theorem~\ref{thm:packing} by allowing a parameter $q$
to govern the number of bits used to describe a single division.
For $q$ constant we can enumerate all such divisions in polynomial
time. Larger values of $q$ improve the fraction of an optimum that
survives the dissection.

\begin{theorem}[Packing tradeoff]\label{thm:poly}
For the objects of Theorem~\ref{thm:packing} and integers
$1\le q\le r\le n$, one can find a packing of at most $r$ objects
of weight at least
\[
     \exp\left(-C_k\,\frac{\log\log(4r)+\log q}{q}\right)\OPT_r
\]
in time $n^{O_k(q)}\operatorname{poly}(\mathcal L)$. The constant
$C_k$ depends only on $k$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:packing} from Theorem~\ref{thm:poly}]
Take $q=\lceil A_k/\nu\rceil$ for a sufficiently large constant
$A_k$ so that $C_k/(q\ln 2)\le\nu$. Then the first term in the
exponent gives an approximation factor at most $(\log(4r))^\nu$
and $\exp(C_k\log q/q)$ is bounded in terms of $k$.
For the second part put $x=\log\log(4r)+\log(1/\eps)\ge1$
and take $q=\lceil A_k x/\eps\rceil$. Since
$\log q\le\log(2A_k)+2x$, the magnitude of the exponent is at most
$\eps$ for sufficiently large $A_k$. Use
$\exp(-\eps)\ge1-\eps$. In either case, if $q>r$, use exhaustive
search through size $r$.
\end{proof}

To prove Theorem~\ref{thm:poly}, we first replace each object by
a polygonal disk preserving its intersections. For example,
we can thicken a segment by a sufficiently small square. A representation by disks lets us use
the same argument for a point segment, a chain and a polygon with
holes. We then represent an object's weight by a number of nested
boundary curves. The geometry of a division uses only these curves.
Containment is checked when combining the answers in the resulting
regions. Section~\ref{sec:holes} gives the check, and
Section~\ref{sec:weights} converts the number of curves back to
weight.

\subsection{Representing connected objects by disks}\label{sec:disks}
In the unweighted case a simple reduction is available. After
the disk construction below, remove all disks that properly contain
another input disk and keep one copy of any duplicates. A packing
can replace each of its disks by an inclusion-minimal disk inside
it. Two remaining disks intersect exactly when their boundaries
do. Replacements of this kind need not preserve profits. We give
the weighted construction as well and address strict containment
in its dynamic program in Section~\ref{sec:holes}.

A polygonal disk means the closure of the bounded component of
the complement of a simple polygonal cycle. It need not be convex.
Here and below the bounded component enclosed by a cycle is its
interior, and the closed region also includes the cycle itself.

\begin{lemma}[Preserving intersections]\label{lem:disks}
In polynomial time the input can be replaced by polygonal disks $D_i$
of complexity $O_k(1)$ with rational vertices such that
\begin{enumerate}
 \item disjoint input objects have disjoint disks,
 \item intersecting input objects have disks with a common interior
 point $z_{ij}$.
\end{enumerate}
One can also specify an interior point $z_i$ for each disk.
All data have polynomial bit length.
\end{lemma}
\begin{proof}
Thicken each piece by adding the square $[-\delta,\delta]^2$
in the Minkowski sense. Choose a positive rational $\delta$ so
small that pieces belonging to disjoint objects still have
disjoint thickenings. For example use less than a tenth of the
smallest positive Euclidean distance between disjoint pieces,
or a fixed small constant if there are no such pairs.
The required lower bound is available from rational squared
distances of vertices and edges.

Let $U_i$ be the union of the interiors of the thickened pieces
of object $i$. This is open and connected, since the intersection
graph of a finite family of compact connected sets with connected
union is connected, and every original contact is interior to
both thickenings. Two intersecting objects now have a nonempty
open intersection $U_i\cap U_j$.

For each $i$, draw the entire supporting lines of the thickened
piece edges and a bounding box. Each two-dimensional cell is either
contained in $U_i$ or disjoint from it. Keep the cells contained
in $U_i$. These are bounded open convex polygons. For each desired
pair choose a rational $z_{ij}\in U_i\cap U_j$ off both sets of
lines, and likewise $z_i\in U_i$ off its lines. This is possible
by taking a point inside a two-dimensional cell of the overlay.
The number of cells per object is bounded in terms of $k$.
There may be many witness points in one cell.

Join two retained cells of an object when they share a positive
length side portion in $U_i$. This graph is connected. A path
inside the connected open set can be chosen polygonal, avoiding
vertices and crossing the finitely many lines transversely.
Use a spanning tree of this graph. On each shared side used by
the tree choose a compact nondegenerate subinterval in $U_i$
away from all arrangement vertices. Shrink the closure of each
cell homothetically about an interior point by the factor
$1-\lambda$, with $\lambda>0$ small enough that all its witnesses
stay in its interior. The shrunken polygons are pairwise disjoint.
For each tree edge, take the convex hull of the two images of
the chosen subinterval in its incident cells.

This hull is a trapezoid meeting the two shrunken polygons exactly
in the two bases, since those bases are on parallel supporting
lines and the polygons lie on the opposite outer sides.
For sufficiently small $\lambda$ the trapezoids are disjoint
from one another and from all unrelated polygons, and each lies
in $U_i$. Indeed, at $\lambda=0$ the chosen subintervals are
disjoint, have positive clearance from unrelated cells and are
compactly contained in $U_i$. The maximal movement is bounded by
$\lambda$ times the box diameter. Gluing in tree order attaches a
trapezoid and a new disk along nondegenerate boundary intervals.
Induction gives a polygonal disk $D_i$ with every witness still in
its interior. In fact the arrangement of $O(k)$ lines has
$O(k^2)$ cells and total edge count $O(k^2)$. The tree adds only
$O(k^2)$ bridges, each of constant complexity. Thus the disk has
$O(k^2)$ sides.

All choices can be made rationally. Cell vertices are intersections
of rational lines. Relative interiors can be sampled by averages
of vertices. The clearances of the chosen intervals and the witness
margins have positive lower bounds with polynomial bit length by
the rational distance formulas. Halving $\lambda$ until the stated
tests pass thus takes polynomially many steps.
\end{proof}

For filled polygons we can also allow boundary contacts. If each
interior is nonempty and connected, take $U_i$ to be that interior
and use the lines of all boundary edges. All intersections to be
preserved are open, so the same cell and spanning tree argument applies.
This includes the usual interior-disjoint convention for
nondegenerate triangles and rectangles of arbitrary orientation.
For zero-width chains we always use the closed-set convention.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,line join=round,line cap=round]
\begin{scope}
 \draw[fill=sea!8,draw=sea,thick] (0,0) rectangle (3,2.8);
 \fill[white] (.8,.8)rectangle(2.2,2);
 \draw[sea,thick](.8,.8)rectangle(2.2,2);
 \draw[sea,dashed](.8,0)--(.8,2.8) (2.2,0)--(2.2,2.8) (0,.8)--(3,.8) (0,2)--(3,2);
 \foreach \a/\b in {.4/.4,1.5/.4,2.6/.4,2.6/1.4,2.6/2.4,1.5/2.4,.4/2.4,.4/1.4}{
  \fill[rust](\a,\b)circle(1.7pt);}
 \node at (1.5,-.48){\small (a) Cells and witnesses};
\end{scope}
\begin{scope}[shift={(4.7,0)}]
 \foreach \x/\xx in {.05/.75,.85/2.15,2.25/2.95}
  \foreach \y/\yy in {.05/.75,2.05/2.75}
    {\draw[sea,fill=sea!12](\x,\y)rectangle(\xx,\yy);}
 \foreach \x/\xx in {.05/.75,2.25/2.95}
   {\draw[sea,fill=sea!12](\x,.85)rectangle(\xx,1.95);}
 \foreach \x in {.8,2.2}\foreach \y in {.4,2.4}
    {\draw[ink,fill=ink!25](\x-.05,\y-.13)rectangle(\x+.05,\y+.13);}
 \foreach \x/\y in {.4/2,2.6/2,2.6/.8}
    {\draw[ink,fill=ink!25](\x-.12,\y-.05)rectangle(\x+.12,\y+.05);}
 \foreach \a/\b in {.4/.4,1.5/.4,2.6/.4,2.6/1.4,2.6/2.4,1.5/2.4,.4/2.4,.4/1.4}{
  \fill[rust](\a,\b)circle(1.7pt);}
 \node at (1.5,-.48){\small (b) A tree of bridges};
\end{scope}
\begin{scope}[shift={(9.45,0)}]
 \foreach \s in {0,.09,.18}{
  \draw[ink,thick](\s,\s)--(3-\s,\s)--(3-\s,2.8-\s)--(\s,2.8-\s)--(\s,.87+\s)--(.8-\s,.87+\s)--(.8-\s,2+\s)--(2.2+\s,2+\s)--(2.2+\s,.8-\s)--(\s,.8-\s)--cycle;}
 \node at (1.5,-.48){\small (c) Nested cycles};
\end{scope}
\end{tikzpicture}
\caption{An object with a hole can be replaced by a disk. In (b)
only seven of the eight possible connections are used. Panel (c)
illustrates nesting schematically for a disk with a slit.}
\end{figure}

\subsubsection{Nested copies of one disk}
\begin{lemma}\label{lem:copies}
For any polynomially bounded positive integers $t_i$, one can
construct $t_i$ simple polygonal cycles of owner $i$, each with
$O_k(1)$ edges, in polynomial time and bit length. Their enclosed
disks are strictly nested within each owner. The enclosed disks of
any two copies of distinct owners intersect if and only if the
originals intersect. All cycle vertices have distinct abscissae,
and no three vertices are collinear.
\end{lemma}
\begin{proof}
Preserve all the points $z_i,z_{ij}$ in the interior of every
copy of the relevant disk. Suppress straight continuations in
its boundary. Write each edge line as $a x+b y=c$ with rational
coefficients, orienting it so the local interior is on the side
$a x+b y<c$. Replace $c$ by $c-u$ for small $u>0$ and intersect
consecutive shifted lines to obtain the vertices. These are affine
functions of $u$ with rational coefficients.

Take disjoint small neighborhoods of the vertices
meeting no nonincident edges, and narrow strips along the remaining
edge interiors meeting no other boundary portions. For all sufficiently
small shifts the new boundary stays in these neighborhoods, is
simple and has the same turns. On a strip the interior condition
is one strict halfplane. Near a convex vertex it is the intersection
of the two local halfplanes, and near a reflex vertex it is their
union. In all three cases the shifted boundary for $u'>u$ lies
strictly inside the disk at $u$. The Jordan curve theorem then
puts the entire later closed disk in the earlier open interior.
The marked points stay inside by their positive distances from
the boundary. This argument uses local halfplanes and is valid
for nonconvex disks.

Use equally spaced positive rational parameters in a sufficiently
small interval. Bounds on vertex speeds, nonincident distances,
edge lengths, angles and witness margins give inverse powers of two
with polynomial exponents for the allowed scale. Equivalently one
can halve the scale until simplicity, nesting and witness retention
hold. A final small independent perturbation of each vertex keeps
all these strict relations and the separations between disjoint
owners. Choose vertices successively in rational boxes avoiding
the previous abscissae and lines through pairs of earlier vertices.
A grid of polynomial size suffices. This preserves the witnesses
even when different owners' boundary cycles do not cross.
\end{proof}

\subsection{The comparison packing}\label{sec:poly-unit}

Until we restore the object identities in Section~\ref{sec:holes},
$n$ counts cycles, $r$ bounds their number in a solution, and
$d$ bounds the number of edges of each cycle. Thus $d$ is a
constant depending only on the original complexity bound.
Every cycle is a simple polygonal boundary trace. Two nested traces are
compatible. Vertices have distinct abscissae across all cycles and no three
are collinear. A corner shared by two successive edges counts once. Each cycle has reward one and a nonnegative rational
cost used only in the dynamic program.

\begin{proposition}[Packing boundary curves]\label{prop:unit}
Given integers $1\le q\le r\le n$, one can construct a table
of packings of at most $r$ cycles in time
$n^{O_d(q)}\operatorname{poly}(\mathcal L)$. For every packing $I$
of at most $r$ cycles, an entry has cost at most that of $I$ and
size at least $|I|\exp(-O_d((\log\log(4r)+\log q)/q))$.
\end{proposition}

We compare the table to a fixed packing $I$, unknown to the
algorithm. There are two stages in the analysis. First we divide
a frame containing $I$ repeatedly. When a division is unavailable
we learn more about the cycles by a straight test segment, called
a gate. This changes a probability distribution attached to each
cycle met by the gate. Second, we cut along some of the old gates,
subdividing the regions of this first tree into components.
It suffices to name one component and its immediate subdivision at
a time. We prove that such descriptions exist. The algorithm
enumerates bit strings and checks the resulting drawings.

The choice between a division and a test is illustrated in
Figure~\ref{fig:trial}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,scale=.95,line join=round]
\foreach \dx in {0,7.15}{
\begin{scope}[xshift=\dx cm]
\draw[ink] (0,0) rectangle (6,2.85);
\foreach \a/\b/\c in {.84/.51/18,1.85/1.58/15,1.02/2.29/-10,
2.36/.52/-20,3.29/2.37/4,4.78/1.58/-20,5.13/.43/16,5.12/2.45/6}{
\begin{scope}[shift={(\a,\b)},rotate=\c]
\draw[sea,thick,fill=pale] (-.61,-.12)--(.59,-.19)--(.37,.13)--(-.52,.19)--cycle;
\end{scope}}
\end{scope}}
\draw[rust,very thick] (3.25,0)--(3.62,1.11)--(2.74,1.82)--(2.38,2.85);
\foreach \p in {(3.62,1.11),(2.74,1.82)}\fill[rust]\p circle(1.6pt);
\draw[rust,very thick] (7.30,.405)--(13.04,.58)node[right]{$g$};
\node at (3,-.37) {(a) Divide the packing};
\node at (10.15,-.37) {(b) Update the distributions};
\end{tikzpicture}
\caption{The two outcomes of a trial, illustrated on one packing.
The broken line in (a) separates four cycles from the other four
without a loss. In (b) a gate crosses several cycles. The test updates
their distributions and leaves the region intact.}
\label{fig:trial}
\end{figure}

The analysis of the two trees has three steps.
\begin{enumerate}
\item Proposition~\ref{prop:alternative} gives either a useful test
or a division whose cost is small in the current distribution.
Lemma~\ref{lem:short-disk} is the geometric step in its proof.
\item Lemmas~\ref{lem:leaves} and~\ref{lem:good-paths} bound the
loss over the entire comparison and justify cutting along old
gates after a delay. This second subdivision limits how many
earlier tests one needs to describe a single component.
\item Lemma~\ref{lem:encoding} bounds the number of bits needed
to name a transition, including the information needed to recover
the distributions. The table in Section~\ref{sec:table} works
directly with the decoded drawings.
\end{enumerate}

\subsubsection{Parameters and trial regions}

To see how the parameters arise, suppose $r=n$ and $q$ is fixed. We can afford
$O(q\log n)$ bits per transition. If we divide this budget among
about $q\log n/\log\log n$ runs, we can spend about $\log\log n$
bits per run on average. A few runs may still use an absolute
index of $\Theta(\log n)$ bits. This is why we give lines
different prices.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\hline
& Meaning & Scale for $r=n$, fixed $q$\\
\hline
$L$ & Depth up to a constant factor & $\log n$\\
$h$ & Bits per unit of price & $\log\log n$\\
$b$ & Price of an absolute index & $\log n/\log\log n$\\
$D$ & Number of recent generations & $\log\log n$\\
$M$ & Budget for a division & $q\log n/\log\log n$\\
$hM$ & Bits per transition up to a constant factor & $q\log n$\\
\hline
\end{tabular}
\end{center}

When $r<n$, the depth depends on $r$ but a line still has to be
specified among lines of the full input. We therefore use two
logarithms, $L$ for depth and $L_n$ for encoding.

Write $\lceil x\rceil_2$ for rounding $x\ge1$ up to a power of two.
Put
\begin{align*}
 L&=\lceil\log(2r)\rceil,& L_n&=\lceil\log(2n)\rceil,&
 Y&=qL,& Z&=\lceil\log(2Y)\rceil,\\
 h_0&=2\lceil c_h Z\rceil,& h&=2\lceil h_0L_n/(2L)\rceil,&
 b&=\lceil\max\{1,L/h_0\}\rceil_2,& D&=\lceil c_d Z\rceil,\\
 J&=b\lceil q\rceil_2,& M&=KJ.
\end{align*}
Here $c_h,c_d,K$ are sufficiently large constants depending only on
$d$. We can assume $Y$ exceeds any fixed constant by enumerating
all sets up to size $r$ otherwise. We use dyadic prices from $1$
to $J$. A price $j<b$ pays for $O_d(hj)$ bits relative to some
distributions. Price $b$ pays for an absolute index in a
polynomial-size list. The larger price $J$ limits the number of
uses of earlier boundary lines. In particular
\[
 b=\Theta_d(L/Z),\quad h=\Theta_d(ZL_n/L),\quad
 hb=\Theta_d(L_n),\quad M=\Theta_d(qL/Z),\quad hM=\Theta_d(qL_n).
\]
Here $Z=O(L)$ as $q\le r$, and $h$ dominates both $\log(2Y)$ and
$\log(2L_n)$. The budget for describing one subdivision is $O_d(hM)$.

The depth $v$ counts divisions on a branch. A region $U$ is bounded,
open and connected. Its complement on the sphere consists of at
most $H$ disjoint closed polygonal disks. Their boundary contours
are split at genuine turns into at most $F$ fragments altogether,
each a path or an entire contour with $O_{H,d}(M)$ sides.
The initial rectangular frame strictly encloses every input cycle.
Fix the outer dictionary boxes before the small inward movements in
Section~\ref{sec:disk-inherit}. Initially $U$ is the interior of this
frame after movement, with one fragment. We cycle through three objectives, balancing the number
of cycles, fragments and contours, respectively. A skipped objective
counts as a division. In the geometric estimates we suppress
dependence on $d$ where clear.

At a node we have a surviving comparison packing $\mathcal F$
inside $U$. Each $s\in\mathcal F$ has analysis weight $w_s$ and a
distribution $Q_s$ on all $n$ input cycles, initially one and
uniform, respectively. A gate issued at depth $v$ has generation
$v$ and price $p<b$. Let $H_s$ be the sum of the prices of all
earlier gates meeting $s$, including completed tests at this node.
Let $r_s$ be the analogous sum for generations at least $v-D$,
capped at $b$. We maintain $H_s\le C_Hb$ for $C_H=O_d(q)$.
Provisionally assume at most $Y^8$ tests along a branch. We use
the local notation
\[
 m=|\mathcal F|,\qquad \kappa=\sum_s w_s,\qquad
 a=\frac{1}{\kappa}\sum_s w_s(1+r_s),\qquad t=\frac{\kappa a}{M^2}.
\]
Thus $\kappa$ in the comparison argument denotes total analysis weight.
We only call the geometric procedure with a nonempty family and
$w_s\le\eta t$ for all $s$, where $d\eta\le10^{-4}$.
The main procedure uses $\eta=Y^{-12}$.

\subsubsection{Counting contacts}

Let $E(s)$ denote the edges of cycle $s$.
For a closed straight segment $g$ distinguish
\[
 \begin{split}
 U(g)&=\sum_{s\in\mathcal F:\,s\cap g\ne\varnothing} w_s,\\
 V(g)&=\sum_{s\in\mathcal F} w_s
          \bigl|\{e\in E(s):e\cap g\ne\varnothing\}\bigr|.
 \end{split}
\]
Use $U$ for tests and $V$ for the length of a straight run and
the weight of a real link in the disk argument. Thus
$U(g)\le V(g)\le dU(g)$. At a successful division the total weight
of cycles discarded is at most the sum of the $V$-charges on its runs.
Figure~\ref{fig:test} shows the distinction.
A single contact at a vertex may be charged twice, once to each edge.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small,line join=round,line cap=round]
\draw[very thick,sea] (0,.08)--(.32,2.66)--(1.69,2.77)--(1.8,.99)
 --(3.55,.86)--(3.75,2.58)--(5,2.72)--(5.16,.25)--cycle;
\draw[very thick,sea] (6,.32)--(7.2,2.49)--(9.47,.45)--cycle;
\draw[very thick,sea] (9.79,1.92)--(10.72,2.8)--(11.51,1.84)--cycle;
\node[sea] at (1,2.04) {$s_1$};
\node[sea] at (7.41,.88) {$s_2$};
\node[sea] at (10.69,2.19) {$s_3$};
\draw[rust,thick](-.53,1.51)--(11.92,1.51)node[right] {$g$};
\foreach \x in {.177,1.768,3.626,5.078,6.658,8.291}{
  \fill[rust](\x,1.51)circle(2pt);}
\end{tikzpicture}
\caption{One gate meets two cycles on six edges.
It has $U(g)=w_1+w_2$ and $V(g)=4w_1+2w_2$.
The distribution attached to $s_1$ receives a single update
even though $s_1$ contributes four contacts to the geometric cost.}
\label{fig:test}
\end{figure}

Each edge intersects
a straight segment in an interval, possibly a point or empty.
The sum of weights of contact intervals containing any one point is
at most $d\eta t$, since distinct cycles are disjoint. Consequently
cutting a run in two increases its total hit charge by at most
$d\eta t$ and stopping at the first prefix of prescribed charge
overshoots by at most $d\eta t$. These assertions need not hold
with the same bounds for an arbitrary disconnected set of contacts
counted only once per cycle.

We record a subdivision rule used below. If $V(g)\le Bt j$ for
$B,j\ge1$, cut successively when a prefix of the remaining segment
first has charge at least $jt$. Each such cut removes at least
$(j-d\eta)t$ from the remaining charge, unless the segment ends.
The cut point is included in both parts. The resulting at most
$2B+2$ links all have charge at most $2jt$. This works also for
overlaps and for several edges incident at the same point.

\begin{proposition}[One trial]\label{prop:alternative}
At a region constructed with the general position and inheritance
conditions of Section~\ref{sec:disk-inherit} and passing the two
exception tests below, one can either
issue a gate of price $j<b$ with $U(g)\ge jt$ and at least half
its hit weight useful in the sense of Section~\ref{sec:prices},
or make the prescribed division losing at most
$C_0Mt=C_0\kappa a/M$ analysis weight. The cut uses
$O_{H,d}(1+\sqrt F)$ paths or loops of total line price
$O_{H,d}(M)$. Each surviving cycle belongs to one child. We can
maintain the contour and fragment bounds, with the cardinality of
each child at a cardinality division at most $(1-\gamma)m$.
The positive constants $C_0,\gamma$ are independent of $K,q,C_H$.
\end{proposition}

We first describe the information available locally and the precise
test rule. Section~\ref{sec:disk-network} proves the division
alternative when no such test is available.

\subsection{Information shared by nearby cycles}\label{sec:grid}

\subsubsection{Old gates and exceptional regions}

On one branch all gates have different supporting lines. They
avoid input vertices, cross the edges they meet transversely and
have their ends off all cycles. At entry to depth $v$ use two
lists. The old list has all tests of generations $<v-D$, and
the inclusive list also includes generation $v-D$. A list is
empty if its last permissible generation is negative. Subdivide
each list separately at its endpoints and crossings. Call these
division points and the remaining open segments pieces.

Stop a region $U$ as exceptional for a list if it contains a division
point or if three different pieces can be reached in $U$ from a
common point by paths avoiding all three until their final contacts.
Test both lists. For a fixed list and disjoint regions, a division
point costs at most one region and a triple of pieces costs at most
two. Indeed, if three regions reach the same triple, keep compact
subintervals of the pieces containing all the contacts. Inside each
region one can take a finite tree meeting the three intervals only
at its leaves, by using polygonal paths in their open complement
and three short terminal arms. Contracting the cores of the trees
and the intervals gives a planar drawing of $K_{3,3}$, a
contradiction. Thus there are at most $Y^{O(1)}$ exceptions per
fixed list. The old list is fixed among descendants of the same
ancestor at depth $v-D-1$, and the inclusive list is fixed at
depth $v-D$, whenever defined. This delay makes the exceptions
inexpensive.

In a remaining region the pieces give disjoint open chords, possibly
several per piece. Boundary movements in Section~\ref{sec:disk-shifts}
ensure that gates miss corners and division points miss boundaries.
Take one vertex per open cell and one edge across each chord,
allowing loops and parallel edges. This cell graph is connected
and has cycle rank at most $H-1$. Each inserted chord either splits
a cell or joins two components of the closed complement, by
Euler's formula. The latter event can occur at most $H-1$ times.
The side and test bounds give $Y^{O_d(1)}$ edges.

Distinguish the color of an edge, its piece, from its label, the
gate. The load of a walk or subgraph is the sum of the prices of
its distinct labels. For an open set sum the prices of the gates meeting it,
counting each gate once. The exception test has two consequences.
\begin{enumerate}
\item For connected subgraphs through one vertex, the union of
their label sets is covered by at most two of them. Otherwise a minimal
cover has three members with private labels. Paths from the root
to the first occurrences of these labels realize the forbidden
triple. Hence all rooted paths of load at most $u$ have joint
load at most $2u$.
\item If a connected subgraph avoids a set of colors, at most two
of those colors can occur on its incident edges. Three such edges
would again realize a forbidden triple.
\end{enumerate}
The paths are realized by joining chord contacts inside open cells,
so the statements are valid also for repeated pieces.

\subsubsection{Dividing the old arrangement into zones}

\begin{lemma}[Zones of bounded load]\label{lem:zones}
For $B\ge C_Hb+b$, some chords of the old list can be designated
as fences so that the open components left in $U$, called zones,
have the following properties.
\begin{enumerate}
\item Each zone has load at most $28B$ and at most $H+2$
incident fence lines.
\item For a connected open $W\subseteq U$ of load at most $B$,
at most $8H-1$ lines carry all fences incident to the zones
meeting $W$. The combined load of these zones and of all comparison
cycles meeting them is at most $60B$.
\item Each comparison cycle splits into at most $8Hd$ straight
portions in the closed zones, counting all zones together.
\end{enumerate}
\end{lemma}
\begin{proof}
Make fences of all edges outside a rooted spanning tree of the cell
graph. A connected subgraph representing $W$ breaks into at most
$H$ tree parts on deleting those edges, each of load at most $B$.

We need a grouping inside a rooted subtree. Grow a block from
the top, including all paths from its root of load at most $2B$.
Beyond each first excluded edge repeat the process. Group the initial
block alone and group together all immediate child blocks of each
block. The subtree spanning one group has load at most $10B$, by
applying the rooted bound at the parent root with path allowance
$2B+B+2B$. A connected subtree of load at most $B$ meets at most
two groups. From its highest block it can enter children, but to
pass from the root of a child block beyond its lower boundary
would already cost more than $2B$.

For the root zone collect the colors on all descending paths of
load at most $3B$ from the root. Use every edge accessible from
the root through those colors alone. The zone has load at most
$6B$ and its outgoing edges use at most two colors, absent in
the zone. Make them fences. Every path from the root through such
an edge has load greater than $3B$.

Given a zone, group the upper ends of its outgoing tree fences
by the preceding rule inside the zone. Work jointly on all fences
in one group. Collect the colors in the subtree connecting their
upper ends, on these fences, and on all paths descending from
the lower ends at load at most $3B$. The joint load is at most
$2(10B+B+3B)=28B$ by rooting at a point of the connecting subtree.
Grow a separate child zone at each lower end using all accessible
edges of the collected colors in its still unused descending subtree. Make the new outgoing edges
fences. These edges use at most two colors across the entire group,
since the connecting subtree, entering edges and new zones form a
connected subgraph avoiding those colors. As before, a path from
a child root through a new fence costs more than $3B$.

Each zone now has at most one entering and two outgoing tree-fence
colors, plus the at most $H-1$ edges outside the tree. Each tree
part of $W$ meets a highest zone and possibly some of its children.
Their entry points belong to at most two groups. Thus per tree part
there are at most three colors from the highest zone and four more
from its children. The total with the nontree edges is at most
$7H+H-1$. Starting in $W$, one can reach every cell in a zone
touching $W$ at load at most $B+28B$, and then follow a cycle
meeting the zone to any of its contacts at additional load at
most $C_Hb$. The rooted bound gives at most $60B$.

Finally, a compact connected cycle has an open connected neighborhood
in $U$ missing every old gate it misses. Apply the preceding bound
to that neighborhood. Each edge crosses each of the indicated
lines at most once. At a fence the two portions on opposite sides
share a contact and there is no isolated additional portion,
by transversality. Summing gives $8Hd$.
\end{proof}

\subsection{Naming lines at different prices}\label{sec:prices}

Fix $s$ and a grade $j<b$. In a physical box strictly containing
the frame, place the supports of all input edges, dividing each
cycle's $Q_s$-mass equally among its edges. In each of two parameter
planes, with coordinates $(\alpha,\beta)$ for
$y=\alpha x+\beta$ and $x=\alpha y+\beta$, use instead the dual
lines of all vertices, splitting mass equally among a cycle's
vertices. Use boxes containing in their interiors all parameters
of lines meeting the physical box with $|\alpha|\le1$ in that
chart. These two charts suffice for every direction.

In each of the three boxes build a dictionary as follows. Put
$\rho=2^{-hj}$. Enumerate the signs of the lines on all relatively
open faces of their arrangement, including vertices. For each
choice of at most three sign vectors form the set of lines taking
both strict signs among them. There are polynomially many such
sets. Hit all those of mass greater than $\rho$ by greedily
choosing lines. Averaging with the given distribution hits at least
a $\rho$ fraction of the remaining sets at each step, so
$O_d(L_n/\rho)$ lines suffice. Clip these lines to the box and
triangulate every face by a fan from its first vertex in lexicographic
order. Use deterministic tie breaking throughout.

A parameter belongs to a unique relatively open simplex, possibly
an edge or vertex. Call a cycle light there if one of its lines
takes both strict signs on vertices of the simplex. None of the
chosen lines can do this. The hitting property implies that the
light cycles have total $Q_s$-mass at most $d\rho$. Every other
line has constant sign, allowing zero, in the relatively open simplex.
The dictionary has $2^{O_d(hj)}$ elements. For a single parameter
shared by $Y^{O_d(1)}$ dictionaries we can specify all their light
sets together in $O_d(hj)$ bits. Use the face containing the
parameter in the overlay, whose size is at most quadratic in the
number of edges taking part. All arithmetic uses rational data of
polynomial bit length.

A test specifies a plane, a parameter in that plane, a grade $j<b$
and a gate. For each $s$ hit by the gate, multiply the numerators
of $Q_s$ on its light set by $2^{hj/2}$ and normalize. The hit
is useful if $s$ belongs to this set. A cycle is updated just once
even when the gate crosses several edges. The normalizing factor is
at most $1+d2^{-hj/2}$.

The test threshold is $U(g)\ge jt$, with at least half of $U(g)$
useful. It suffices to find a real segment with
$U(g)\ge2jt$ and at least three quarters useful for one shared
parameter. A contact can be destroyed by a sufficiently small
generic perturbation only if a vertex is on the supporting line
of $g$, or an endpoint of $g$ is on a cycle. These account for at most
four cycles, of weight at most $4\eta t$ in total. Disjoint pairs
stay disjoint. Subdivide the two parameter boxes by the duals of all input
vertices and of all intersections of edge supports, and also at
directions parallel to any edge. Take rational lines in open cells.
Along a generic line all edge crossings occur in fixed
order in a chart cell. Choosing the two ends in gaps therefore
realizes the required pattern of cycle contacts. To avoid reusing a gate support
on a branch it suffices to use $Y^8+1$ distinct supports per cell, realized on
a rational grid inside a small open triangle. The list of gates,
including all choices of gaps and outer gaps, has polynomial size.
The parameter determining the light sets stays unchanged when the
gate is perturbed. A gate need not lie in $U$.

\subsubsection{Local grids and proxies}

Suppose no test is available. In each open zone at grade $j<b$
use the dictionaries of all eligible comparison cycles, those
meeting the zone with $r_s\le j$. In the physical box take the
full lines of all their triangulation edges, the incident fence
lines and box sides. Retain the lines of smaller grades. Add
verticals through all intersections, including box contacts. At
grades $j\ge b$ insert all input edge supports as well before
adding verticals. This gives nested subdivisions $P_j$ into
trapezoids or triangles with at most four corners, including all
relatively open edges and vertices as cells. A closed cell is a
cell closure in the box before clipping to the zone.
In each parameter chart use the common refinements of the eligible
dictionaries through the current grade. At $j\ge b$ include every
vertex sign line. At these grades every cycle meeting the zone is
eligible.

At most twelve comparison edges that meet a closed two-dimensional
cell have support missing its interior. Such an edge contains a
corner or lies on a side line. There are at most two edges at each
corner by disjointness and simplicity, and at most one per side
line. Every remaining edge has support crossing the interior.
If its cycle is eligible for the zone, the cycle is light for the
same physical test point anywhere in the interior, since the cell
refines its dictionary. For a lower-dimensional cell choose a single
incident two-dimensional cell for the entire test.
At an exact grade $j\ge b$ only the twelve exceptions can occur.

We can also replace a line meeting two closed cells by a proxy
meeting both.
In a chart for the original line preserve its relatively open
simplices in the current parameter dictionaries and its signs at
all corners of the two cells. At exact grades preserve all input
vertex signs. These requirements are affine equalities and strict
inequalities with box bounds. For an open edge impose its line
equality and strict bounds on a nonconstant coordinate. For a
vertex impose both coordinate equalities. With a fixed rational normalization
of each defining form, maximize a common slack in $[0,1]$ on the
strict inequalities and take a vertex of the optimal face. The
slack is positive. Three independent tight constraints suffice
to specify the result. Interpolate in the feasible parameter set
to move the old line to its proxy. A contact at a zero corner
can stay there, and a contact on a side with opposite corner signs
varies continuously along that side. Slide the initial contact
along the original line inside the cell if needed. Each endpoint
thus follows at most two straight portions, also for coinciding
cells or lower-dimensional cells.

If an edge meets the final joining segment and misses both the
original one and the endpoint motions, one of its vertex signs must
have changed or become zero, unless a sign was zero initially.
Indeed with fixed strict signs the intersection with the line
is either absent or a continuous proper crossing that cannot
enter through an end. This argument applies edge by edge, even if
a different edge of the same cycle met the original segment. At
most two vertices lie on the original line. Apart from those
exceptions a new eligible contact is light at the original line
parameter. At an exact grade a zero sign fixes the vertex on
the line, and two zeros fix the line itself. A new contact in
either case requires an endpoint motion. Thus the exact version
has no exceptions.

Use all proxy bases and all grid lines on their portions in the
closed zone at price $j$. On a fence use price one and provide
its line separately. At $j<b$ a line uses $O_d(1)$ distributions
with $r_s\le j$ and $O_d(hj)$ bits besides their histories and
the incident fences. To see this, a dictionary vertex is an
intersection of two original lines or box sides. A grid vertical
needs only one intersection of nonvertical lines since a vertical
creates no new abscissa. Each proxy basis uses a bounded number
of these data and simplex constraints. We can reconstruct it
from the defining equations without knowing the whole system.
All formulas have bounded depth, and the input lines, vertex
duals, gate list and boxes are polynomial-size lists. Hence even
over all possible distributions there are polynomial-size absolute
lists of possible lines, used at $j\ge b$. None of these formulas
uses an earlier boundary support of $U$. We account separately
for alignment with that boundary.

\section{Finding a short balanced division}\label{sec:disk-network}

Assume that no test in Proposition~\ref{prop:alternative} is
available. We must find a balanced division cheap enough to
describe and meeting little of the packing. A single cost accounts
for both requirements. A run of price $j$ along $g$ costs
$j+V(g)/t$. Thus a total cost of $O(M)$ pays for the desired
line names and bounds the discarded weight by $O(Mt)$.

Throughout this section assume $w_s\le\eta t$ with $d\eta\le10^{-4}$. Constants in the
geometric estimates may depend on $H,d$. The length bound must be
uniform in $F,K$ and in the exposure limit. We take $K\ge F\ge H$.
Write
\[
                         T=M/\sqrt F\ge J.
\]

Our aim is to bound the cost $\Lambda$ of a cheapest balanced
cycle $C$ in a planar map. We map the heavier disk bounded by
$C$ to a square of perimeter $\Lambda$, using cost to parametrize
the boundary. By minimality of $C$, a short path across the disk
cannot join points far apart on the perimeter. This gives the area
estimate
\begin{equation}\label{eq:area}
 \frac{\Lambda^2}{16}\le O_{H,d}\left(
 \Lambda T+(F+H)T^2+\frac{\kappa}{t}
 +\frac1t\sum_{j<b}j\sum_{s:r_s>j}w_s\right).
\end{equation}
The first two terms pay for a strip along the perimeter and
neighborhoods of the contracted boundary pieces and cap centers.
The third pays for the last, unit scale. In the last term a
cycle $s$ pays only at dyadic prices below its recent price $r_s$.
Thus the last two terms together are at most
\[
 \frac1t\sum_s w_s(1+2r_s)\le 2M^2.
\]
Since $T=M/\sqrt F$ and $F\ge H$, \eqref{eq:area} gives
$\Lambda^2=O_{H,d}(\Lambda M+M^2)$, as required.

Claim~\ref{cl:exists} gives balance without regard to cost.
Claim~\ref{cl:shortcut} explains how the minimality of $C$ controls
the map on the disk. The main work is the passage from one scale
to the next in Section~\ref{sec:disk-grades}, which gives the
area estimate in Claim~\ref{cl:area}. Claim~\ref{cl:return} then
converts the cycle into a division with the required bounds on
the inherited boundary.

\subsection{A planar map and its cheapest balanced cycle}

Draw the lines available in any zone as full lines clipped to $U$.
They may be used anywhere in $U$ at price $J$, preserving each cheaper
local price in its own zone up to the zone boundary. A fence costs one
on the fence itself. Include all input edge supports, verticals through
all input vertices and the supports of all fences. Also draw the full
supports of the old sides. Put vertical columns at all intersections of
nonvertical lines, including the old supports, and retain the abscissae
of the old verticals. These old extensions and alignment columns cost
$J$ unless a cheaper name already applies. They do not participate in
forming further proxy lines. Merge coincidences and subdivide at
intersections.

Between consecutive columns, the nonvertical lines occur in a fixed
order. Consequently the cells are triangles or trapezoids. No vertex
can split the relative interior of a vertical end of such a cell,
since any nonvertical line reaching that interior would already have
entered the open strip between its two bounding lines. This description
works up to $\partial U$ because all old supports were included before
clipping.

Contract each boundary fragment to an old vertex, reserving a short
connector along the contour between consecutive contractions. At a
junction give any drawing contact there to the preceding fragment
and reserve an initial interval of the next side free of further
contacts. On a contour consisting of one fragment reserve an interval
in the interior of a side away from all contacts. Thus we contract
disjoint closed arcs. Each contraction preserves the sphere, as can
be seen by mapping a nested sequence of thin disk neighborhoods of
the arc to disks of radii tending to zero, matching the intervening
annuli. Cap each complementary disk by drawing a center with radial
edges to its old vertices in cyclic order. The connectors are the
rim edges of the cap. The resulting plane map $\Gamma$ on the
sphere permits loops and parallel edges. It is connected, since the
arrangement inside the region subdivides it into bounded convex cells
whose closures meet along the drawing, and the caps attach to the rim. Each face is an open
disk of degree at most $d_0=64$, counting edge occurrences. Indeed
an original side of a cell can gain at most two connector ends,
since fragment junctions are turns, and contracting arcs can only
decrease degree. Cap triangles include the case of a single rim loop
where the radial edge occurs twice.

Use the following costs for walks. Charge $T$ per visit to an old
vertex or cap center, counting both ends for a path and each cyclic
visit once on a cycle. Also charge $T$ per connector or radial edge.
Elsewhere partition a walk into monotone straight runs, ending a run
at every old boundary contact. A run with trace $g$ pays one
available name for its entire interval and an additional $V(g)/t$.
One may split runs at vertices. Minimize over these descriptions.
Concatenation is subadditive. Restriction of a run never increases
its cost, and cutting one run in two adds at most $J+d\eta$ by the
contact-interval bound. An elementary physical edge has hit charge
at most $3d\eta$ in these units. All noncoincident crossings occur
at vertices and at most one input edge has a given support. The
verticals at input vertices ensure this description also applies
at the ends of input edges.

Give mass to faces for the prescribed objective. For cardinality,
mark one interior point of one edge of each comparison cycle, avoiding
drawing vertices, and assign one unit to an incident face. No elementary
edge carries two marks. For fragments give one unit to each cap
triangle, and for contours to one triangle per cap. Skip a boundary
objective of size one. Write $\mu$ for total mass. Every face has
mass at most $\mu/2$ in a nontrivial division. For cardinality this
uses the degree bound and the small-atom assumption, which implies
$m\ge M^2/(\eta(1+b))$ since $r_s\le b$.

\begin{lemma}[Short balanced cycle]\label{lem:short-disk}
For $\gamma=1/(2d_0)$ there exists a simple cycle in $\Gamma$
with at most $(1-\gamma)\mu$ on either side and cost $O_{H,d}(M)$.
\end{lemma}

\begin{claim}[Balance]\label{cl:exists}
There is a simple cycle satisfying the two mass bounds of
Lemma~\ref{lem:short-disk}.
\end{claim}

\begin{proof}
In the dual take the tree
formed by the edges complementary to a primal spanning tree. At a
weighted centroid each branch has mass at most $\mu/2$. Together the
at most $d_0$ branches carry at least $\mu/2$. The fundamental primal
cycle corresponding to a branch of mass at least $\gamma\mu$ gives
the balance, also for a loop or digon.
\end{proof}

\subsubsection{Boundary values and shortcuts}

Choose a cheapest balanced simple cycle $C$, with a minimum-cost
description of length $\Lambda$, and take the heavier closed disk
$\mathcal D$ it bounds. All choices are from finite lists. Map the
boundary vertices in order around the perimeter of a square of side
$\Lambda/4$. Spread each line price over the run, locate each input
edge's hit charge anywhere on its contact interval, distribute cap
and connector costs over their edges and put the vertex tolls at
their vertices. Use cumulative length with a consistent convention
for atoms. An elementary step advances $O(T)$ along the perimeter.
Following any boundary subarc between vertices costs at most its
assigned length plus $O(T)$. Only the two cut runs can require
additional names, and hit charges misplaced by restriction have
contact intervals containing a cut point, of total weight at most
$2d\eta t$ for those runs. Endpoint tolls also cost $O(T)$.

\begin{claim}[Shortcut inequality]\label{cl:shortcut}
Let $P$ be a walk in $\mathcal D$ with boundary ends $p,q$ and
interior otherwise. Write $f(p),f(q)$ for the assigned boundary
values and $d_\partial$ for distance along the square perimeter.
Then
\[
 \operatorname{cost}(P)\ge d_\partial(f(p),f(q))-O(T).
\]
\end{claim}
\begin{proof}
For equal ends the assertion is immediate. Otherwise erase loops to get a
simple arc. This does not increase cost, since it keeps at most a
prefix and suffix of different runs at an erasure. The sole possible
return within one monotone run is identification of its two ends
at contraction, in which case that run can be deleted. The arc splits
$\mathcal D$ into disks. The heavier has mass at least $\mu/4$ and
at most $(1-\gamma)\mu$. Its boundary is therefore a competitor
for $C$. If $a$ is the assigned length of its arc on $C$, the
subarc bound gives
\[
 \Lambda\le\operatorname{cost}(P)+a+O(T).
\]
The complementary arc has length $\Lambda-a\ge d_\partial(f(p),f(q))$.
See Figure~\ref{fig:diskmap}.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=.9,font=\small, line join=round]
\coordinate (p) at (0,1.2);
\coordinate (q) at (4.9,2.1);
\def\toparc{(p)--(.45,2.64)--(1.9,3.38)--(3,3.2)--(4.36,2.92)--(q)}
\def\bottomarc{(q)--(4.1,.56)--(2.73,.04)--(1.3,.17)--(p)}
\def\inside{(p)--(.89,1.62)--(1.65,1.25)--(2.85,1.29)--(3.61,1.85)--(q)}
\fill[ink!5] \bottomarc --(.89,1.62)--(1.65,1.25)--(2.85,1.29)--(3.61,1.85)--cycle;
\fill[pale] \toparc --(3.61,1.85)--(2.85,1.29)--(1.65,1.25)--(.89,1.62)--cycle;
\draw[ink,thick] \bottomarc;
\draw[sea,very thick] \toparc;
\draw[rust,very thick] \inside;
\foreach \x/\y in {.89/1.62,1.65/1.25,2.85/1.29,3.61/1.85}
  \fill[rust] (\x,\y) circle (1.4pt);
\fill[ink] (p) circle (1.8pt) node[left] {$p$};
\fill[ink] (q) circle (1.8pt) node[right] {$q$};
\node[sea] at (2.26,2.39) {mass $\ge\mu/4$};
\node[ink] at (2.47,.64) {$\mathcal D$};
\node[rust,above] at (2.25,1.29) {$P$};
\draw[-{Stealth[length=2.3mm]},thick,ink] (5.8,1.65)--node[above]{$f$}(7.2,1.65);
\begin{scope}[shift={(8,0)}]
\fill[ink!13] (0,0) rectangle (3.4,3.4);
\fill[white] (.25,.25) rectangle (3.15,3.15);
\draw[ink,thick] (0,1.07)--(0,0)--(3.4,0)--(3.4,2.62);
\draw[sea,very thick] (0,1.07)--(0,3.4)--(3.4,3.4)--(3.4,2.62);
\fill[ink] (0,1.07) circle (1.8pt) node[left] {$f(p)$};
\fill[ink] (3.4,2.62) circle (1.8pt) node[right] {$f(q)$};
\fill[ink!13] (.51,1.92) rectangle (1.51,2.92);
\fill[ink] (1.01,2.42) circle (1.6pt);
\foreach \x/\y/\s in {1.9/1.38/1.1,1.08/.69/.9,.62/1.5/.49,1.6/2.48/.47,2.46/.78/.45,2.17/2.76/.29,2.84/2.46/.22}
  \draw[draw=rust,fill=rust!7,dashed] (\x,\y) rectangle ++(\s,\s);
\node[ink,above] at (1.7,3.42) {$\Lambda/4$};
\end{scope}
\end{tikzpicture}
\caption{A path $P$ and the upper arc of $C$ bound the heavier
piece of $\mathcal D$ on the left. This gives a competing balanced
cycle. On the right the boundary is parametrized by cost.
Shading marks the perimeter strip and a neighborhood of one
exceptional vertex. The dashed squares illustrate some of the
additional charges at different scales.}
\label{fig:diskmap}
\end{figure}

To extend the map to an interior vertex $x$, set each coordinate
to the infimum of $f_i(y)+\operatorname{cost}(P)$
over walks $P$ to a first boundary vertex $y$, clamped to the square.
By concatenation, values at interior vertices differ in maximum norm
by at most the cost of any interior walk between them. For a walk
ending at a first boundary contact the same holds with an extra
$O(T)$. The upper bound follows from the definition and the lower
one by concatenating the reverse walk with a candidate for the
infimum and using the shortcut inequality. In this way no error
is charged repeatedly for other boundary contacts.

Interpolate linearly over elementary edges and extend to each face
within the convex hull of its vertex values, by coning its boundary
walk. The boundary interpolation is homotopic to the perimeter
traversal within an $O(T)$ strip, by the elementary step bound.
Unless $\Lambda=O(T)$ already, winding number forces the image to
cover the rest of the square. This remains true after changing
interior vertex values and extending again. Initially every face has
image diameter $O(T)$, and diameter $O(J)$ if it avoids $C$, old
vertices and cap centers, by the degree and elementary edge bounds.
Pull the map back in the physical part, giving each contracted
interval the value of its vertex.

\subsubsection{Using the original map}

Let $\Omega$ be the part of $U$ in the open disk bounded by $C$ on
the chosen side. A contact with $C$ or $\partial U$ is forbidden.
All walks below start in $\Omega$ and are considered only up to
a possible first forbidden contact. We never move through a contracted
interval. In the square let $E^0$ comprise a strip of width $A_0 T$
around the perimeter and squares of radius $A_0 T$ around $f$ at
each old vertex and cap center in $\mathcal D$. We use maximum
norm throughout.

\begin{claim}[Walks away from the boundary]\label{cl:central-run}
Start at a network point whose $f$-value is at distance greater
than $A_0 T/2$ from the perimeter and the indicated centers.
For any fixed bounds on the number of named runs and their combined
cost in units of $j$, $1\le j\le J$, take $A_0$ sufficiently large.
Then a first forbidden contact cannot occur along such runs, and
the change of $f$ is $O(j)$ with constant depending only on the
fixed bounds and $d$.
\end{claim}
\begin{proof}
For endpoints in elementary edges extend along the run to their
bracketing vertices. This keeps the same name, since zone boundaries
are in the drawing. Each extension adds at most $3d\eta$ hit cost.
Apply the interior bound to the pairs of bracketing vertices and
interpolate. For a run of price $p$ the resulting bound is
$p+V(g)/t+6d\eta$, also for two points of the same edge.
If a bracketing vertex on $C$ or on the old boundary is first
encountered, the corresponding edge lies within $O(T)$ of the
perimeter or an indicated center. Use the preceding estimate up
to that edge, allowing a final $O(T)$ for the boundary error and
a possible toll. A first actual contact likewise occurs at a
drawing vertex or the beginning of an overlap, with old contacts
assigned to old vertices since connector interiors avoid the
drawing. Either event would put the start within a fixed multiple
of $T$ of the excluded values, impossible for the stated choice
of $A_0$.
\end{proof}

\subsection{Changing resolution in the disk}\label{sec:disk-grades}

Claim~\ref{cl:central-run} controls runs on named lines. We need a
similar estimate for an arbitrary segment meeting little of the
packing. The obstacle is that replacing the segment by a named
proxy may introduce new contacts. At the top grade we know
all vertex signs. At lower grades we will show that too many
new contacts would give the test we assumed unavailable.

A real link may have arbitrary direction and position. Work in the
closure of a single zone, up to a first forbidden contact. For a
point $x$ let $R_j(x)$ be the closure of its relatively open physical
grid cell at grade $j$ in this zone's grid, without clipping to $U$.
Choose $p_j(x)$ to be its lexicographically first corner. On an
actual fence set $p_j(x)=x$ in all incident zones. These choices are
fixed independently of the links. We will verify accessibility before
using a representative.

Split a real link at the full lines of the incident fences into
at most $H+3$ pieces, using a fence support itself for a coincident
piece. For each piece its two endpoint cells lie on the same closed
side of each such line, since the lines are in the grid. Until
a forbidden contact, motion in an endpoint cell and travel along
a proxy joining these cells stay in the closure of the zone.
Indeed neither can cross an incident fence to the opposite side,
and travel along a fence cannot pass its end inside $U$. At a
start on a fence use the side of the original piece. A point on a fence support has its cell contained in
that line, even beyond the fence. On the fence itself the price
is one. Elsewhere on the support use its grid price, at most $j$. Contacts with
a two-dimensional cell can be chosen on its boundary by the proxy
construction. Movement on the cell boundary from such a contact
to a corner needs at most four named runs. For a segment or point
use the entire cell.

\subsubsection{The invariant and the top grade}

Starting with $f^0=f$, construct auxiliary values $f_j$ on
$\Omega$ and on mesh vertices for $j=J,J/2,\ldots,1$. Keep
boundary, old and cap values fixed. Auxiliary values need not be
continuous. Write $\widetilde f_j$ for the continuous map obtained by
interpolating the values of $f_j$ at mesh vertices and coning
each face as before. Only $\widetilde f_j$ is used for winding,
whereas the estimates on real links use $f_j$. We maintain enlarging exclusions
$E_j$ in the square, consisting of squares and a perimeter strip.
For $x\in\Omega$ with $f_j(x)\notin E_j$ require
\begin{enumerate}
\item $p_j(x)$ is accessible in $\Omega$ and $f_j(x)=f(p_j(x))$,
\item no real link $g$ from $x$ in a closed zone with $V(g)\le jt$
can reach a forbidden contact, and for its end $y$,
$\|f_j(x)-f_j(y)\|_\infty\le C_1j$.
\end{enumerate}
The charge bound also holds for each sublink by monotonicity
of $V$. At a fence the requirements hold in every incident zone. We will
obtain $C_1$ from named walks at the current grade.

At grade $J$ every chord of a closed cell has charge at most
$12\eta t$ by the exact cell bound. Suppose $f^0(x)\notin E^0$.
If $x$ lies inside an elementary face, an incident vertex is in
$R_J(x)$ with value within $O(J)$ of $f^0(x)$, since the mesh
refines this grid and the face avoids the exceptional incidences.
For $x$ on an elementary edge use an end in the cell, or start
at $x$ itself. From a mesh vertex in the cell follow a full
arrangement line to the cell boundary if necessary and traverse
the boundary. For a lower dimensional cell use its own support.
Claim~\ref{cl:central-run} excludes forbidden contacts and bounds
the change by $O(J)$. The argument also works on arriving at a
network point of the cell with sufficiently central original value.

In fact the entire cell so reached lies in $\Omega$. Otherwise,
if the forbidden graph consisting of $\partial U$ and the closed
physical traces of $C$ entered its interior while avoiding its
boundary, it would have a component wholly inside. Such a component
contains either a whole old contour or an interior cycle of $C$.
In either case it contains a genuine turn. The alignment vertical
there leads from the cell boundary to a first forbidden contact,
contrary to the claim. By connecting mesh vertices back to the
cell boundary along arrangement lines and using the face estimates,
all original values in the cell are within $O(J)$ of the
representative value. These arguments still work with a fixed
fraction of the initial buffer if $A_0$ is large enough.

For $f^0(x)$ outside $E^0$ set $f_J(x)=f(p_J(x))$, leaving other
values fixed. The change is $O(J)$. Start a real link of charge
at most $Jt$ a further sufficiently large constant times $J$
away from $E^0$, stopping at a possible first forbidden contact.
Use the splitting above. For each piece the exact proxy joining
its two endpoint cells has charge at most that of the piece plus
$O_d(\eta t)$, even before accessibility of the target cell is known.
Indeed every new edge contact must meet an endpoint motion by
preservation of all vertex signs, and the motions use at most four
cell chords. Go around the first cell to the proxy and follow it
to the second. Claim~\ref{cl:central-run} applies and gives a
central network point in the second cell, hence access to its entire
closure. This excludes a forbidden end of the original piece. In
total $O_{H,d}(1)$ runs suffice and the change in $f$ is
$O_{H,d}(J)$. With the additional margin the final original value
lies outside $E^0$ too. Enlarging $E^0$ by a fixed multiple of $J$
therefore gives $E_J$ satisfying the invariant. The enlargement
covers both the change from $f^0$ to $f_J$ at the start and the
corresponding change at the terminal point.

We now descend through the dyadic prices. At
price $j$ we can afford fewer bits for a line than at $2j$, so
the physical cells may get larger. In the image square, however,
the desired bound on the change along a link drops from $2C_1j$
to $C_1j$. Figure~\ref{fig:grades} illustrates the loss we allow
in making this improvement.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \a/\b/\c/\lab in {0/.52/.13/{2j},4.55/.67/.18/{j},9.1/.745/.205/{j/2}}{
\begin{scope}[xshift=\a cm]
\fill[ink!12] (0,0) rectangle (3.35,3.35);
\fill[white] (\c,\c) rectangle (3.35-\c,3.35-\c);
\draw[ink] (0,0) rectangle (3.35,3.35);
\fill[sea!19] (1.08-\b,2.18-\b) rectangle (1.08+\b,2.18+\b);
\draw[sea] (.56,1.66) rectangle (1.6,2.70);
\fill[sea] (1.08,2.18) circle (1.45pt);
\node[below] at (1.675,-.06) {Grade $\lab$};
\end{scope}}
\foreach \a/\b in {4.55/.26,9.1/.335}{
\begin{scope}[xshift=\a cm]
\foreach \x/\y in {2.34/1.65,1.45/.87}{
\fill[rust!17] (\x-\b,\y-\b) rectangle (\x+\b,\y+\b);
\draw[rust] (\x-.26,\y-.26) rectangle (\x+.26,\y+.26);
\fill[rust] (\x,\y) circle (1.3pt);}
\end{scope}}
\begin{scope}[xshift=9.1cm]
\foreach \x/\y in {2.69/2.56,.63/.71,2.02/.42}{
\draw[ink,fill=ink!14] (\x-.13,\y-.13) rectangle (\x+.13,\y+.13);
\fill[ink] (\x,\y) circle (1.1pt);}
\end{scope}
\end{tikzpicture}
\caption{Three successive exclusion sets in the image square,
schematically. At each descent we enlarge the old exclusions
and surround newly selected bad values by smaller squares.
An outline records the size at creation. Later increases in radius
sum to a constant times the original radius.}
\label{fig:grades}
\end{figure}

\subsubsection{Probes at lower grades}

Assume the invariant at $2j$. Put
\[
 A=20d,\qquad B_1=1000d^2,\qquad P=10(B_1+1),
 \qquad R>10(P+2)C_1 .
\]
A probe is a walk in one closed zone of at most $P$ real links of
charge at most $2jt$ each. A segment of charge at most $Bjt$,
$B\ge1$, needs at most $2B+2$ such links. Cut at first attainment
of $jt$ in the remainder. The overshoot and duplicated charge are
each at most $d\eta t$, so each nonfinal cut removes at least
$(j-d\eta)t$.

If $f_{2j}(x)$ is at distance greater than $Rj$ from $E_{2j}$,
the invariant at $2j$ applies throughout a probe from $x$ and
one further link. No first forbidden contact is possible. Call
such $x$ bad in its zone if a probe there meets distinct cycles
with $r_s>j$ of total weight at least $jt$. This requires $j<b$.
In each zone separately choose a maximal collection of bad points
with $f_{2j}$-values pairwise more than $Rj$ apart. It is finite
by boundedness. Fix witnessing probes. For each charged cycle
choose a contact on one of its straight edge portions in the closed
zone. At a contact on a fence we charge the portion in the
closure of the probe's own zone. Such a portion exists by
transversality and avoidance of cycle vertices. If two chosen
probes charge the same portion, join the
contacts along it. This link has charge at most $d\eta t$ by
disjointness and cannot reach a first forbidden contact. Applying
the higher grade along the probes and that link puts their starting
values within $(4P+2)C_1j$, a contradiction. Thus squares of
radius $Rj$ about the selected values cover all bad values, and
their number over all zones is at most
\begin{equation}\label{eq:cycle-bad-count}
                \frac{8Hd}{jt}\sum_{s:r_s>j} w_s .
\end{equation}
Here we used the $8Hd$ straight portions from Lemma~\ref{lem:zones}.
We never have to follow an entire cycle through its turns.

\subsubsection{Recovering the estimate at the finer scale}

Call $x$ regular if it has the stated margin and is bad in none
of its incident zones. Take a real link from $x$ of charge at most
$jt$. The higher grade ensures it stays in $\Omega$. Work in the
zone of this link, splitting as above. In counting probe links
we can use the entire original prefix as one real link, even
when it crosses several fence supports.

First consider motion within a cell. From either end of a piece
take a segment into its grade-$j$ cell. Stop at its end,
a first forbidden contact or first attainment
of charge $Ajt$. The prefix has charge at most $(A+1)jt$, hence
forms part of a probe from $x$ by taking the original partial link
and subdividing the prefix. This excludes the forbidden contact,
including a tie. At attainment the distinct-cycle weight is at
least $Ajt/d=20jt$. Less than $jt$ is ineligible by regularity,
and at most $12\eta t$ comes from the cell exceptions. A cycle
met on a fence also meets the open zone, by transversality, avoidance
of vertices and exclusion of gate ends inside $U$. Every remaining
cycle is therefore useful for the same physical parameter, by the
cell property. This gives a prohibited test below $b$, while at
exact grades only the exceptions are possible. Thus the whole cell
is accessible. Repeat from any point just reached to get the same
strict bound $Ajt$ on every cell chord. The preceding cell chord,
subdivided as well, fits in the probe budget.

For the cell of $x$ this argument also works without a nontrivial
original link. The previous representative lies in the new cell
by refinement. Unless both representatives equal $x$ on a fence,
use a finer grid line from the old corner to the coarser cell
boundary if needed, then follow that boundary to $p_j(x)$.
The runs have price at most $2j$ and charge less than $Ajt$.
Claim~\ref{cl:central-run} gives
\[
                \|f(p_j(x))-f_{2j}(x)\|_\infty\le C_2j.
\]
Only the representative assertion at $2j$ entered this bound.

To pass between cells, follow each piece's proxy from the new
contact in the first cell towards the other contact, stopping
also at a first forbidden
contact or first attainment of charge $B_1jt$. The initial partial
link from $x$, a subdivided cell chord and the subdivided proxy
prefix of charge at most $(B_1+1)jt$ use fewer than $P$ links.
Again a forbidden contact is impossible. At attainment the prefix
has distinct-cycle weight at least $1000djt$. Remove the ineligible
cycles, those meeting the original piece or the at most four
straight endpoint motions, and those with a vertex on the original
line. Their combined weight is at most
\[
                   (2+4A+2\eta)jt < (1000d/4)jt.
\]
All remaining cycles are useful for the same line parameter by
the proxy property applied to a newly hit edge. This contradicts
absence of a test or, at exact grades, preservation of signs.
Hence the proxy reaches its other end with charge below $B_1jt$.

Connect the representatives to the proxy along cell boundaries,
using at most eight further runs per piece. For a coincident piece
on a fence line use the line directly. Intermediate representatives
agree for successive pieces. There are at most $H+3$ pieces,
each using at most nine runs of total cost at most
$[8(A+1)+B_1+1]j$. The starting value is central by the
$C_2$ bound. By Claim~\ref{cl:central-run}, $N_*$ runs of total
cost at most $L_*j$ change $f$ by at most
$(L_*+6N_*d\eta)j$. Thus a single $C_1$ works at every grade.
The estimate at $2j$ was needed to exclude forbidden contacts,
but its constant does not enter this new cost bound.
Choose $C_1,C_2$ first, then $R$, and take $A_0$ sufficiently
large for the fixed walk bounds and buffers.

At regular points set $f_j(x)=f(p_j(x))$ and elsewhere keep the
previous value. On fences the value stays $f(x)$. Each change
is at most $C_2j$. Enlarge $E_{2j}$ by $Rj$ and add the squares
of~\eqref{eq:cycle-bad-count}. This covers all unchanged values of
nonregular points in $\Omega$. Enlarge the union further by
$(2C_1+2C_2+2)j$ to make $E_j$. If $f_j(x)$ lies outside, then
$x$ is regular. For the other end $y$ of an allowed link,
\[
 \|f_{2j}(y)-f_j(x)\|_\infty\le (2C_1+C_2)j
\]
by the preceding grade and the change at $x$. If $y$ were
nonregular, its old value would belong to the union before the
final enlargement, a contradiction. Thus the representative
bound applies to both ends and proves the invariant.

\subsubsection{Covering the image}\label{sec:coverimage}

\begin{claim}[Area bound]\label{cl:area}
The square of perimeter $\Lambda$ satisfies \eqref{eq:area}.
\end{claim}
\begin{proof}

For winding we need to cover convex hulls of vertex values on
faces. At grade $J$ a face incident to $C$, a cap or an old vertex
has its whole hull inside $E^0$ and its vertices unchanged, by
the original diameter estimate. Other faces have diameter
$O_{H,d}(J)$. Each is a physical cell in a single closed zone,
with every chord of charge at most $12\eta t<t$ by the presence
of all input supports.

Use a separate copy of the exclusions for covering, allowing
larger radii there. At each grade every face has its hull covered
or its vertex diameter at most $C_3j$ for a fixed sufficiently
large $C_3\ge2C_1$. Indeed a covered hull moves at most $C_2j$
under a descent step, by using the same convex coefficients.
For a previously small face the new diameter is at most
$(2C_3+2C_2)j$. If some vertex lies outside $E_j$, use the
invariant from it to all others. Otherwise enlarge the covering
exclusions by $(2C_3+2C_2)j$ to cover the hull. The total subsequent
enlargement of any square created at grade $j$ is $O_{H,d}(j)$
by geometric summation.

At grade one a vertex whose value has distance greater than
$16C_1$ from $E_1$ can start a ray in its zone to a fence or a
forbidden contact. On meeting a fence, continue along it toward
$\partial U$, also stopping on $C$. If already on a fence, start
along it. Since $U$ is bounded, some link reaches charge $t$,
or the invariant used at most twice would forbid the final
contact. Stop at first attainment on that link. Its prefix has
charge at most $(1+d\eta)t$ and splits at threshold $t/2$ into
at most three links of charge at most $t$. Including any initial
link to a fence gives at most four. The prefix meets distinct
cycles of weight at least $t/d$. In each zone select a maximal
set of these starting values separated by more than $16C_1$.
Using the same convention at a fence, two selected probes
cannot charge the same straight portion,
since one more link would put the values within $9C_1$. Thus
$O_{H,d}(\kappa/t)$ additional squares of radius $16C_1$ suffice.
Enlarge them by $C_3$ and the covering exclusions by $16C_1+C_3$
to include all remaining small faces.

A square first charged at grade $j$ has final area $O_{H,d}(j^2)$
including all subsequent enlargements. Multiplying by
\eqref{eq:cycle-bad-count} and summing gives the last term of
\eqref{eq:area}. The unit-scale probes give the third. The strip
and the $O(F+H)$ initial squares grow by only $O_{H,d}(J)=O_{H,d}(T)$
in width, giving the first two. The image of $\widetilde f_1$
covers the square outside the strip by winding, proving the claim.
\end{proof}

The calculation following \eqref{eq:area} now proves
Lemma~\ref{lem:short-disk}.

\subsection{From the cycle to child regions}\label{sec:disk-inherit}

\begin{claim}[Returning to the plane]\label{cl:return}
Under the hypotheses of Proposition~\ref{prop:alternative},
the cycle of Lemma~\ref{lem:short-disk} gives the prescribed
division, including the bounds on discarded weight, fragments
and contours.
\end{claim}
\begin{proof}
Read the cycle back in $U$. A visit to a contracted vertex costs
$T$, so there are $O_{H,d}(\sqrt F)$ such visits. The physical
traces are simple arcs with disjoint interiors ending on $\partial U$,
a single interior loop, or empty for a cycle in a cap. At most
two ends occur at any one physical contact because the contracted
vertex is visited only once. Retain the run list for pricing, but
suppress straight continuations when treating a trace as a polygonal
path. Discard the comparison cycles meeting any trace. Their total
weight is at most
\[
                  t\Lambda\le C_0 Mt
\]
for a constant depending only on $H,d$. We will move the traces
slightly to separate their ends. Every surviving cycle is compact,
connected and disjoint from the traces and old boundary, so sufficiently
small movements preserve it inside its single open component.

\subsubsection{Proper contacts}

Call the fixed lists of lines before alignment primitive. Include
frame, input and gate supports, verticals at input and gate endpoints,
and verticals at intersections of primitive nonvertical lines. We
use distinct supporting lines for distinct sides of the old contours.
The following general position is maintained in a region.
\begin{itemize}
\item Old nonvertical supports differ from all primitives. Among
all nonvertical supports, old and primitive, each pair intersection
involving an old line has abscissa different from every other pair
intersection and every primitive vertical abscissa. Identify repeated
primitives and ignore parallel pairs.
\item Old verticals have distinct abscissae avoiding all primitive
verticals and all nonvertical pair intersections. Old sides avoid
gate ends and gate intersections, and old corners avoid gate lines.
\end{itemize}
Begin with independent small inward moves of the four sides of
the original frame, fixed for the entire enumeration and leaving all
input cycles strictly inside. The implementation below gives these
properties inductively.

Translate each straight trace side parallel to itself, using the
intersections of consecutive translated lines as the new turns.
At an end intersect with an incident old side. We arrange distinct
contacts in side interiors respecting the original local order.
\begin{enumerate}
\item At an old corner only extensions of incident lines and the
alignment vertical can arrive, by general position. In the sector
of $U$ of angle $\phi$, measure the angle $0<\theta<\phi$ of
an arriving ray directed away from the corner. Shift it to hit
the first bounding ray if $\theta\le\phi/2$ and the second otherwise.
Its angle from the chosen boundary is less than $\pi$, so the
required sign exists. If two use the same boundary, move the
one closer in angle to it by a larger order of magnitude. Taking
this boundary as the positive horizontal ray, the shifted rays
have coordinates $x=a_i+y\cot\theta_i$ in the local orientation.
The smaller angle has larger $a_i>0$, so the rays stay ordered.
Rays assigned different boundaries stay in disjoint angular sectors
between the respective bounding and original rays.
\item At a shared contact inside an old side, the side is nonvertical
and the two arrivals consist of a nonvertical line and the alignment
vertical at its intersection with that side. Every other possibility
violates general position. Give the vertical a displacement of
larger magnitude order, with sign placing the two contacts in the
order of the rays.
\item A single contact in a side interior is transverse and persists
under all sufficiently small translations.
\end{enumerate}

These priorities are consistent across ends. A vertical from the
second case has only one incidence requiring a choice, by uniqueness
of the abscissa. A column through two old corners must join them
by an old vertical side, so an interior trace side cannot run between
them on it. Similarly an extension of an old nonvertical side can
reach no other corner except the ends of that side and cannot join
those ends inside $U$. Nonvertical arrivals in the second case
have no sign constraint there. Thus first give the shared-contact
verticals the largest shifts, then respect the corner priorities,
and finally choose the other shifts, all at distinct orders. Turns
in $U$ involve nonparallel lines, and away from the contact
neighborhoods disjointness persists.

To check sides, expand every visited contracted vertex into a thin
band along its boundary fragment, keeping the cyclic order of
incident rays. This order is preserved even when two ends had
one contact. In the band on the cap side join the two occurrences
of the cycle, continuing along the cap drawing as needed and
pushing any used connector slightly into the cap. There is only
one pair to join per visited vertex. The bands can be disjoint,
with the continuations disjoint by the embedding of the cap.
An end at a fragment junction may move a little along the adjacent
connector, using an interval free of other contacts. This yields
a simple closed curve agreeing in side assignments with the original
one away from the changed neighborhoods. Cap markers can be kept
inside their triangles away from the changes. A cycle entirely in
one cap or in $U$ needs no such joins.

Consequently the two sectors in $U$ at a proper end of an arc
are on opposite sides of this completed curve. The boundary of
one resulting component joins one old interval to the arc there,
and cannot revisit the point through the other sector. The same
opposite-side property holds along an arc. Thus each component
has individually simple disjoint contours, with no nonseparating
slits. Different children may share boundary portions.

\subsubsection{Inheritance and balance}

Inherit the remaining connected subpaths of each old fragment,
with a cut whole contour opened at its cuts. Each new arc or loop
forms one fragment on each side. Remove auxiliary connectors,
keeping no artificial straight junctions. In each child separately
move the inherited terminal side occurrences touched by a cut a
little inward, using smaller shifts than all trace movements.
Translate a one-side subpath only once. Two separated terminal
intervals on one original line receive distinct shifts even on
a subpath passing around the rest of a contour. Recompute turns
by line intersection. The child shrinks locally, since moving an
interior halfplane inward shrinks the local intersection at a
convex corner or union at a reflex corner. All proper contacts
make angles below $\pi$ on each side. Incidences and surviving
cycles persist for sufficiently small shifts. This makes the lines
of split side occurrences distinct. Each corrected side remains
terminal on any future subpath containing it. In particular every
internal inherited side still has precisely its displacement at
birth.

Write $f_*,q_*$ for the incoming fragment and contour counts,
$z$ for the number of old vertices visited, $u$ for the number of
arcs, and $e\in\{0,1\}$ for the number of interior loops. Counting
ends gives $u\le z\le\Lambda/T$. Across all children there are
at most $f_*+2u$ inherited subpaths, $2(u+e)$ new fragments,
and at most $4u$ translated inherited occurrences. In a fragment
division an inherited fragment away from the visited vertices
and their immediate neighbors can be charged to its connector
marker on the same side. Indeed one can reach that connector from
the marker in its cap triangle, then the fragment, without meeting
the completed curve. Traversal of the connector or disturbance
of one of its ends is already among the exceptions. At most $3z$
original fragments are exceptional, hence at most $7z+2$ exceptions
including splits and new fragments. Thus in any child
\[
 f_*'\le
 \begin{cases}
 (1-\gamma)f_*+C_4(1+\sqrt F)&\text{in a fragment division},\\
 f_*+C_4(1+\sqrt F)&\text{otherwise},
 \end{cases}
 \qquad C_4=O_{H,d}(1).
\]

The completed curve, its opposite side and all old complementary
disks touching the curve are connected in the complement of the
chosen child. Any other complementary component contains a whole
old disk on the chosen side. Indeed another open piece of $U$
cut by the curve has boundary on the curve or on old disks and
cannot contribute a separate component on its own. Each untouched
disk has its marker on the same side. Consequently $q_*'\le1+q_*$
always and $q_*'\le1+(1-\gamma)q_*$ in a contour division.
The subsequent inward movements preserve these counts. For
cardinality each retained cycle lies on the side of its assigned
face, since the mark can be placed arbitrarily close to the
chosen interior edge point away from the cuts. Hence each child
has at most $(1-\gamma)m$ members in a cardinality division.

Choose $H$ with $\gamma H\ge3$, then $F\ge H$ with
$3C_4(1+\sqrt F)\le\gamma F$, enlarging constants to cover the
initial steps. The bounds hold also for skipped objectives of
size one. Each objective occurs once in three divisions, so
these recurrences preserve $H,F$ starting from one contour and
one fragment. Each fragment has birth price $O_{H,d}(M)$ and
retains at most two corrected terminal sides. The number of
children is bounded since inserting one arc or loop creates at
most one extra component. Together these estimates give the
division and inheritance in Proposition~\ref{prop:alternative}.
\end{proof}

\subsection{Rational implementation and lists of individual lines}
\label{sec:disk-shifts}

By cardinality balance the depth is at most $C_5 L$ for a fixed
$C_5$. Use changes of intercept for nonvertical lines and changes
of abscissa for verticals. A shift is a signed power of one small
dyadic $\delta$. Allocate disjoint blocks of positive integer
exponents to successive generations, reserving a preliminary
block for the frame. Later exponents are always larger. In each
block keep separate ranges for the magnitude priorities above
and for the still smaller terminal corrections.
\begin{itemize}
\item A primitive start needs one of $O_{H,d}(M+1)$ positions,
since the sum of name prices is $O_{H,d}(M)$. Its generation,
position and sign cost $O_d(\log(2Y))$ bits.
\item Extensions of old supports and alignment verticals requiring
old supports cost $J$ each. There are $O_{H,d}(M/J)=O_{H,d}(K)$
of them, including the shared-contact and corner verticals requiring
priority. The number of corrected terminal sides is bounded too.
Reserve constantly many positions for these choices in each
relevant range, separately from primitive starts.
\end{itemize}
Take all new exponents distinct on a branch in a generation. Two
copies of the same cut in different children can agree. No moved
line uses a line shifted in the same generation as an ingredient.
In particular a terminal correction starts from the old support,
with endpoints recomputed afterwards.

Every nonvertical line thus starts from a primitive and has only
constantly many choices in each later generation, including no
shift. A vertical starts from a primitive abscissa or the
intersection of two nonvertical lines on those lists. An old
vertical used again keeps its original start. There are polynomially
many individual lines, since a constant number of choices over
$O(L)$ generations and the polynomially many starts yield polynomial
lists. A vertical can require two nonvertical histories and its
own shifts, still $O_d(\log(2n))$ bits in absolute form.

Here are precision details. Slopes stay fixed. Offsets, intersection
coordinates and the comparisons ordering intersections along a
line or against fixed endpoints are affine in the powers of $\delta$,
with rational coefficients of polynomial bit length. In any equality being avoided with a nonzero coefficient
on the offset of an old support, take the latest displacement
of a support with a nonzero coefficient. Its
power cannot occur in the other participating offsets, by the
separate exponent choices and the prohibition on same-generation
dependencies. If a support has split, distinct later shifts were
assigned to its surviving pieces, with at most one unchanged.
Thus no nontrivial such relation can hold formally. In particular
two different pair intersections involving an old line cannot
have the same abscissa. If the common old intercept cancels in
that comparison, the other two lines are parallel and equality
would make them identical. The same argument covers an old
vertical with its own last shift, and avoidance of fixed gate
features. These are exactly the required general-position conditions.

Take a polynomial bound $\tau$ on the bit sizes of the primitive
data, slopes, inverse nonzero slope differences and coefficients
of the indicated comparisons, enlarged to dominate the number
of available exponents. Such a bound follows from constant-size
rational formulas for primitives and the additive shifts, with
only one intersection of nonvertical histories needed to start
a dependent vertical. A first nonzero coefficient has magnitude
at least $2^{-O(\tau)}$ and all others at most $2^{O(\tau)}$.
For example $\delta=2^{-(\tau+10)^4}$ with sufficiently enlarged
$\tau$ makes the first nonzero term decisive. This ensures that
all future movements together preserve earlier strict orders.
For geometric clearance one compares disjoint projections by
endpoint abscissae and overlapping projections by heights at
endpoints and intervening crossings, treating verticals by their
abscissae and endpoint heights. Moving a line intersection amplifies
a displacement by at most $2^{O(\tau)}$ from the slope bounds.
Thus even these cumulative movements, summed geometrically over
later exponents, are smaller than any earlier strict separation,
including separations from input edges and gate features. The
local sector rules resolve initial equalities. All final data
have polynomial bit length.

\section{From dissections to a packing algorithm}\label{sec:retention}

We now prove Theorem~\ref{thm:poly}. The first tree, built with
Proposition~\ref{prop:alternative}, retains enough cycles at its
leaves. Activating a selection of earlier gates gives a second tree
in which a single transition has a short description. The dynamic
program uses these descriptions to construct the table of
Proposition~\ref{prop:unit}. We then add the containment checks
and restore the original weights.

\subsection{Accounting for losses in the comparison tree}

Start with a comparison
packing of $N\le r$ cycles in the frame. Each test updates a cycle
at most once, regardless of how many times the gate crosses its
edges. Let $T_s$ count the total price of useful tests on $s$,
whereas $H_s$ counts the total price of all tests meeting $s$.
A useful test increases our information about $s$, so we
can afford to raise its analysis weight. Every hit, useful or
otherwise, exposes $s$ to the risk that a later cut will discard
it. We compensate for this risk by lowering the weight at each
hit. Finally the survivors of a division receive credit to pay
for the cycles it discarded. Put
\[
 \theta=\frac{Z}{200q},\qquad C_H=20+\frac{120Z}{\theta},
 \qquad \lambda=4(C_0+1).
\]
In particular $C_Hb=O(J)$. For every surviving cycle use analysis
weight
\begin{equation}\label{eq:tree-credit}
 w_s=\exp\left(\frac{\theta}{b}(6T_s-2H_s)
       +\frac{\lambda}{M}\sum_{\sigma\text{ passed by }s}
                       (1+r_s(\sigma))\right),
\end{equation}
where the sum runs over divisions and $r_s(\sigma)$ is the recent
price immediately before the division. One exposure affects the
first term permanently but contributes to the second at most
$D+1$ times.

\subsubsection{Building the comparison tree}

Apply the following rules in order.
\begin{enumerate}
\item At entry abandon a region exceptional for either the old
or the inclusive list.
\item Before each trial stop on an empty family. Abandon the
current family if $\kappa<mY^{-10}$. Otherwise, if some $w_s>Y^{-12}t$,
stop and retain the family as a leaf.
\item Apply Proposition~\ref{prop:alternative}. After a test,
update the weights, delete every cycle with $H_s>C_H b$, and
start another trial. At a division retain the prescribed survivors,
apply the credit in~\eqref{eq:tree-credit} and recurse in the
children. A skipped objective counts as a division with that
credit and no loss.
\end{enumerate}
We take $Y$ sufficiently large in terms of $d$ and the fixed
constants, so $dY^{-12}\le10^{-4}$. Smaller $Y$ allows exhaustive
search since then $r$ is bounded.

\begin{lemma}[Weight retained at the leaves]\label{lem:leaves}
For suitable constants there are at most $C_5 L$ divisions and
$Y^8$ tests on each branch. Each retained leaf has at most $Y^{26}$
cycles. Their total analysis weight over all retained leaves is
at least $(1-2Y^{-10})N$.
\end{lemma}
\begin{proof}
Cardinality balance every third division gives the depth bound.

Consider first a prefix with at most $Y^8$ tests. The
sum of the base-two logarithms of all normalization factors of a
given distribution is at most $dY^8 2^{-h/2}/\ln 2\le1$ for large
enough $c_h$. Its mass at its own cycle started at $1/n$ and never
exceeds one. Thus $hT_s/2\le L_n+1$ and $T_s\le3b$ by $hb\ge L_n$.

Take $K$ sufficiently large that
\[
 \lambda C_5L/M\le\theta,\qquad \lambda(D+1)/M\le\theta/b .
\]
This is possible since $L/b\le h_0=O(Z)$, $D=O(Z)$ and
$M\ge Kqb$. The sum of recent prices in the credits is at most
$(D+1)H_s$. Hence at every step, including just after a test,
\begin{equation}\label{eq:tree-upper}
                   w_s\le\exp(19\theta-\theta H_s/b)\le Y .
\end{equation}
For $H_s>C_Hb$ this gives $w_s<Y^{-100}$. At a retained leaf the
failed small-atom inequality gives $t<Y^{13}$. Since
$\kappa\le M^2t$ and $M=O_d(Y)$, we obtain
$m\le Y^{10}\kappa\le Y^{23}M^2\le Y^{26}$.

We next bound the number of tests. For a test of price $p$ let
$u=U(g)\ge pt$ be its distinct-cycle
hit weight. At least $u/2$ receives the useful boost. The inequality
$\exp(x)\ge1+x$ gives a gain before deletions of at least
\[
    \frac{\theta}{b}(6pu/2-2pu)=\frac{\theta pu}{b}
              \ge\frac{\theta \kappa}{bM^2}.
\]
Truncation costs at most $mY^{-100}\le \kappa Y^{-90}$, so each test
multiplies total weight by at least $1+\theta/(2bM^2)$.
If a node with $m_0$ entering cycles makes any tests, its starting
weight is at least $m_0Y^{-10}$ and its weight never exceeds
$m_0Y$. Thus it makes $O(bM^2Z/\theta)$ tests, even on a
provisional prefix. Over the branch this is $O_d(Y^5)$ since
$Z/\theta=200q$ and $b,M,L,q=O_d(Y)$. A first prefix of $Y^8$
tests is therefore impossible for large $Y$.

A division discards weight at most $C_0 Mt$. Before the credit
the surviving sum of $w_s(1+r_s)$ is at least
\[
                     M^2t-(1+b)C_0Mt\ge M^2t/2
\]
for sufficiently large $K$. The credit adds at least $\lambda Mt/2$
to total weight, paying for that division.

It remains to bound losses at stopped regions. Families abandoned
for low total weight cost at most $NY^{-10}$
in all, since a cycle can stop only once. For either exceptional
list at depth $v$, the list is fixed at the corresponding ancestor
of depth $v-D-1$ or $v-D$ whenever nonempty. Among descendants
at depth $v$ of this ancestor, at most $Y^{c_6}$ are exceptional
for that list, with a fixed $c_6$. Indeed there are $O(Y^{16})$
division points and pieces, each point can occur in at most one
region, and each triple of pieces witnesses at most two exceptional
regions. Every such descendant has size at most
$(1-\gamma)^{\lfloor D/3\rfloor}$ times the ancestor size.
The sum of the entering sizes at any one depth is at most $N$.
By~\eqref{eq:tree-upper}, the total weight lost to both kinds
of exceptional stops is at most
\[
       2(1+C_5L)N Y^{1+c_6}(1-\gamma)^{\lfloor D/3\rfloor}
          \le NY^{-10}
\]
by choosing the multiplier in $D$ large enough before fixing $K$.
Since initial weight is $N$ and all other operations pay for their
losses, this proves the assertion.
\end{proof}

\subsection{Activating gates after a delay}

Fix the entire comparison tree. Independently for each test of
price $p$, activate its gate with probability $1-\exp(-\theta p/b)$,
making a single choice for all its descendants. At entry to depth
$v$ process the gates of generation $v-D$ one at a time, removing
each activated closed gate from the current open components.
At a division intersect each child with the current component
and take connected components. By nesting, the components at entry
to a node are precisely those of its region after removal of all
earlier activated gates already processed on the branch. Only
activations reached before stopping can discard cycles.

At depth $v$ two lists play different roles. The load counts
only distinct gates of generations \textit{strictly before} $v-D$
that meet a component, each with its price. The cell graph and the
boundary also include the generation $v-D$ now being processed.
This distinction lets us bound the load even in the middle of a
sequence of activations (Figure~\ref{fig:delay}).

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \a in {0,4.7,9.4}{
\begin{scope}[xshift=\a cm]
\fill[pale] (0,0) rectangle (3.62,2.4);
\ifdim\a pt>4pt
\fill[ink!7] (0,0)--(.96,0)--(1.33,2.4)--(0,2.4)--cycle;
\fi
\ifdim\a pt>9pt
\fill[rust!9] (2.87,0)--(3.62,0)--(3.62,2.4)--(2.46,2.4)--cycle;
\fi
\draw[ink] (0,0) rectangle (3.62,2.4);
\draw[ink!70,densely dotted,thick] (1.85,0)--(2.03,2.4);
\draw[rust,dashed,thick] (.96,0)--(1.33,2.4) (2.87,0)--(2.46,2.4);
\ifdim\a pt>4pt
\draw[rust,very thick] (.96,0)--(1.33,2.4);
\fi
\ifdim\a pt>9pt
\draw[rust,very thick] (2.87,0)--(2.46,2.4);
\fi
\end{scope}}
\foreach \x in {4.16,8.86}
\draw[ink,thick,-{Stealth}] (\x-.34,1.2)--(\x+.34,1.2);
\node at (1.81,-.41) {Before activation};
\node at (6.51,-.41) {First cut};
\node at (11.21,-.41) {Second cut};
\node[above,rust] at (1.33,2.4) {$g_1$};
\node[above,rust] at (2.46,2.4) {$g_2$};
\node[above,ink] at (2.03,2.4) {$h$};
\end{tikzpicture}
\caption{Processing two activated gates $g_1,g_2$ of generation
$v-D$ at depth $v$. They enter the boundary one at a time.
The older gate $h$ escaped activation. It contributes to the load
of the component that contains it but does not cut that component.}
\label{fig:delay}
\end{figure}

\begin{lemma}[Load during activation]\label{lem:loads}
At any fixed nonexceptional node, with probability at least
$1-Y^{-12}$, every component before, during and after the due
activations has old-list load at most
\[
                          B_0=C_7 bZ/\theta.
\]
Regardless of this bound, inside $U$ the boundary of each such
component lies on at most two deleted pieces of the inclusive list.
\end{lemma}
\begin{proof}
Use the cell graph of the inclusive list. Deleting every edge
labeled by a removed gate gives the desired components. In a
remaining component the incident deleted edges have at most two
colors by the three-piece exclusion, giving the boundary assertion.

For any component choose a spanning tree and set aside the at most
$H-1$ remaining edges. Inside the tree take an inclusion-minimal
subtree containing all the tree's edge colors, taking a single
vertex when necessary. Every leaf edge has a private color.
If there were three leaves with private colors, the connected
subtree left after removing those leaf edges and their leaves
would give access to the three corresponding pieces without earlier
contact with them. This violates the exclusion. The subtree is
therefore a simple path. All labels on surviving edges of this component
occur on the path or on the set-aside edges.

The full graph has polynomially many vertices and edges in $Y$.
For fixed path endpoints, symmetric difference with one fixed
path belongs to the binary cycle space, of dimension at most $H-1$.
If the graph has $a$ vertices and $e$ edges, the number of
choices of a path and at most $H-1$ additional edges is at most
\[
          a^2 2^{H-1}\sum_{i=0}^{H-1}\binom ei=Y^{O_d(1)}.
\]
Here we allow a single vertex as a path. This count covers all
intermediate components and all activation outcomes at once.
For any such choice let $P$ be the total
price of its distinct old labels, those of generation strictly
below $v-D$. All must have escaped activation for this choice
to occur, an event of probability $\exp(-\theta P/b)$. A union
bound over choices with $P>B_0$, each of probability at most
$\exp(-C_7Z)$, proves the claim for large
enough $C_7$, without enumerating subsets of the gates due now.
\end{proof}

The zone budget used from the outset can now be specified as
\[
                       B=4(B_0+C_Hb+b)=O(J).
\]
There is no dependence on an activation outcome. To see the order
of constants, take $d_0,\gamma,C_5$ and then $H$ first. The
geometric estimates give $C_0,C_4$ uniformly for $F\ge H$ and
$K\ge F$. Fix $F$ for the fragment recurrence, then the multipliers
in $h_0$ and $D$, then $K$ for all the required inequalities.
The path count in Lemma~\ref{lem:loads} depends on the side and
test bounds, with no dependence on the multiplier in $B$. This
fixes $C_7$ and hence $B$. Take the lower threshold for $Y$ last.

Call a path good if the simultaneous load assertion of
Lemma~\ref{lem:loads} holds at each node on it.
\begin{lemma}[Survival after activation]\label{lem:good-paths}
Some activation outcome leaves at least $N\exp(-20\theta)$
comparison cycles in retained leaves on good paths, missing all
activated gates processed on their paths.
\end{lemma}
\begin{proof}
By~\eqref{eq:tree-upper} the probability that a retained cycle
$s$ avoids all relevant activations is at least
\[
                    \exp(-\theta H_s/b)\ge e^{-19\theta}w_s .
\]
The probability that its fixed path fails
the load assertion anywhere is at most $(1+C_5L)Y^{-12}$.
Subtract this unconditional probability, without assuming independence
from survival. By Lemma~\ref{lem:leaves} and disjointness of the
leaf lists, the expected surviving count on good paths is at least
\[
 N\left[e^{-19\theta}(1-2Y^{-10})-(1+C_5L)Y^{-12}\right]
       \ge Ne^{-20\theta}.
\]
The last inequality uses $e^{19\theta}\le Y$ and
$1-e^{-\theta}\ge\min\{\theta,1\}/2\ge1/(400Y)$ for large $Y$.
\end{proof}
This refinement is used only to prove existence. The algorithm
never computes the analysis weights or samples any activations.

\subsection{Encoding one transition}\label{sec:encoding}

Only the input, parameters and fixed lists are available to the
decoder. We describe how it can recover the drawings it needs
without knowing the comparison packing or the activation outcome.

\begin{lemma}[Describing one transition]\label{lem:encoding}
For a component $W$ on a good path, including intermediate stages
of activation, each of the following drawings has a description
of length $O_d(hM+M\log(2Y))=O_d(qL_n)$.
\begin{enumerate}
\item The boundary of $W$, with $W$ distinguished.
\item This boundary together with the next gate to be inserted.
\item At a division, this boundary together with all immediate
child contours clipped to $W$.
\end{enumerate}
Include the frame in every case. Decoding takes time
$2^{O_d(hM)}\operatorname{poly}(\mathcal L)$.
\end{lemma}

\subsubsection{Bounding the histories needed for the lines}

Consider just the old sides incident to $W$ along an open interval
and the child sides having an open interval inside $W$. There are
$O_d(1)$ fragments even including all the children. Supply at most
two corrected terminal sides per fragment by their absolute names,
which include their displacement sequences. Use absolute names
also for the frame, old extensions and dependent alignments. The
last two kinds cost $J$ at birth, so only $O_{H,d}(M/J)$ of them
occur at any single birth. Every other needed side still has its
birth displacement even if shortened. All its collinear runs
determine the same unshifted line. It suffices to give the name
from one run responsible for an interval we need, together with
the birth displacement. The run endpoints are unnecessary for
recovering the line. At a birth the names used can be charged
to a list of runs of total price $O_{H,d}(M)$, with bounded
multiplicity since the fragments are bounded in number. There
are only $O_d(1)$ contributing births.

Fix a contributing birth in region $A$. Let $W_A$ be the
component containing $W$ just after processing all gates due at $A$
and just before the division. By nesting $W\subseteq
W_A$, and $W_A$ has load at most $B_0$ for the gates old at that
birth. In the old cell graph take the cells and chords met by
$W_A$, together with their one-edge neighbors and the joining
chords. From one fixed cell of $W_A$ these are reached at load
at most $B_0+b$. By the rooted union property the combined load
is at most $2(B_0+b)\le B$. This subgraph is realized by a
connected open set in $A$ of that load, taking the open cells and
small neighborhoods across the chosen chord interiors.

We claim that all required local names from this birth can use
zones meeting this open set. To account for the displacements,
subdivide the original trace at changes of name, bends and old
chord contacts, treating an overlap by its ends. Use small disks
at the subdivision points and thin bands along the intervening
open edges outside those disks. In each neighborhood the local
part of $A$ is connected, allowing a sector at an old corner.
At most one old chord is present. Indeed the old gates have no
ends or mutual intersections in $A$ by nonexceptionality or on
$\partial A$ by general position. At a corner even one gate
contact is excluded.

Choose these neighborhoods before moving the trace. Take their
widths below the clearance to every nonincident closed portion
of an old chord, including its ends at the boundary. The rational
separation bounds in Section~\ref{sec:disk-shifts} allow the birth
displacements to be made smaller still. A required
interval projects back to the corresponding birth subpath, with
possible overruns at the ends bounded by the cumulative endpoint
movements. To see this, shortening restricts the preceding
interval, and translating its supporting lines moves each endpoint
by at most a slope-dependent multiple of the shifts. The geometric
sum of these errors is below the birth clearances by
Section~\ref{sec:disk-shifts}. Thus a point of the interval lies
in a band of a responsible original run or a disk at its end.
Take a point of $W$ arbitrarily near it on the appropriate side.
This point belongs to $W_A$. Within the neighborhood the run's
zone therefore touches a cell reached by $W_A$ or a one-edge
neighbor, including either side of a run on a fence. This proves
the claim.

Lemma~\ref{lem:zones} now supplies only $O_{H,d}(1)$ incident
fence lines, which we send absolutely. All cycles defining local
names in these zones together have old test histories of distinct
total price $O_{H,d}(B)$. A name at grade $j<b$ uses $O_d(1)$
distributions, each for a cycle with $r_s\le j$ at birth. The
cap $b$ was therefore inactive and the entire recent history,
including tests at the birth node, has price at most $j$ for
each such request. Even summing the recent prices with multiplicity
over the names costs $O_d(M)$. Grades at least $b$ use absolute
names. As $B=O(J)$ and the number of births is bounded, the
union of required histories has total distinct price $O_d(M)$.
The cycles used as references can have disappeared long before
the current component was reached.

\subsubsection{Recovering the distributions}

\begin{claim}[Encoding incidences]\label{cl:cycle-incidence}
Given the lengths of two lists comprising $u$ entries in total,
one of polygonal cycles and the other of gates, their incidence
matrix admits an $O_d(u\log(2u))$-bit code decodable in
$2^{O_d(u\log(2u))}$ bit operations for $u\ge1$.
\end{claim}
\begin{proof}
Send the edge counts of the cycles and replace each cycle row
by one row per edge, ordering the edges consecutively. There
are $v\le du$ straight segments in all. The signs of $O(v^2)$
orientation determinants and coordinate differences in $4v$
endpoint variables determine all segment incidences, including
zeros and overlaps. They have degree at most two and bounded
integer coefficients. Apply the sign enumeration algorithm of
Basu, Pollack and Roy~\cite[Theorem 13.38]{bpr} on the variety
$y=0$ with one extra variable ignored by these polynomials.
Its dimension is $4v$. The list of realizable sign conditions
takes $(O(v^2))^{4v+1}2^{O(v)}$ ring operations with integers of
bit length $2^{O(v)}$. Thus even elementary integer arithmetic
fits the claimed time. Take the logical union of the edge rows
of each cycle, sort the resulting matrices lexicographically and
send a list index. Allowing independent endpoints only enlarges
the list and preserves every required matrix.
\end{proof}

The decoder only needs to reconstruct the distributions.
For this purpose we send neither the input indices of their
cycles nor the coordinates of the gates. The incidence matrix
specifies which rows to update, and a single cell index per
column specifies how to update all those rows.

Use one row per requested distribution at its naming time,
allowing repeated cycles, and one column per distinct test in
the requested histories. Both counts are $O_d(M)$. All births
lie on one ancestor chain. Give the columns in chronological
order, with their prices and test planes, and send for each row
the cutoff at its naming time. Decode the incidence matrix by
Claim~\ref{cl:cycle-incidence} and mask out every entry past
the row's cutoff. Empty matrices need no incidence data. Since
a requested cycle was present throughout the preceding part
of this chain, each unmasked hit really updated that row.
No omitted test could have updated it by the choice of the
column union.

Start all rows with the uniform distribution. At each column of
price $j$ take the overlay of the dictionaries in the
specified plane for the rows to update. Give one common overlay
cell index, costing $O_d(hj)$ bits, and apply the corresponding
boost once to each such distribution. The original parameter
belongs to a relatively open cell of this overlay, even in lower
dimensions. Induction over columns reconstructs all requested
distributions using no locations for the replayed gates. Integer
probability numerators need $O_d(1+hM)$ bits, and summation over
the input adds $O(L_n)$ bits.

This replay uses $O_d(hM)$ bits in addition to
$O_d(M\log(2Y))$ for incidences, prices and indices. Indeed
$\log(2M)=O_d(\log(2Y))=O_d(h)$. Each remaining line formula
of grade $j<b$ now takes $O_d(hj)$ bits using the recovered
dictionaries and the supplied fences. Each absolute name takes
$O_d(L_n)$ bits, covered by price $b$ since $hb\ge L_n$, or by
the bounded number of special records. Birth positions, signs
and pointers need $O_d(\log(2Y))$ bits per record.

\subsubsection{Clipping the drawings}\label{sec:clip}

Supply absolute gates for the at most two deleted pieces bounding
$W$ inside $U$, by Lemma~\ref{lem:loads}. Their chords have
$O_d(M)$ endpoints after intersection with the parent contours.
Each of the $O_d(M)$ child sides can also be clipped at the two
lines, with only constantly many cuts per side. A child lies in
$U$ and its closure in $\overline U$, so no child side crosses
a parent side transversely in both relative interiors. Each
isolated contact or end of a collinear overlap is a vertex of at
least one of the two contour systems. Each vertex contributes
only constantly many incidences for a fixed child, by simplicity
and disjointness within each system. There are boundedly many
children. Thus all the clipping points together number $O_d(M)$.

List segments by giving their ends as intersections of supplied
lines. On $\partial W$ there are no free chord tips, since gate
ends and intersections are excluded in $U$, and gates avoid old
corners. Every turn uses two available nonparallel lines. For
a child contour add the closures of its portions inside $W$,
suppressing straight continuations and omitting intervals already
on $\partial W$. At a turn inside $W$ both incident sides are
present. At a clipped end on $\partial W$ there must be a
nonparallel incident boundary line. Otherwise the boundary,
having no free tips, would contain a neighborhood of the end
along the clipped line, contrary to the interval being inside $W$.
For an activation send the single additional gate directly with
its endpoints. Designate the desired open face by an index.

This finishes the proof of Lemma~\ref{lem:encoding}. Indeed all
endpoints use $O_d(M)$ pairs of line indices. Counts and pointers
can be fixed-width, followed by fields of prescribed length for
each price, with $O_d(M)$ records and $\log(2hM)=O_d(h)$ bits
sufficient for each delimiter. Check sizes, price totals, formula
depths, shifts and indices when decoding, rejecting malformed
descriptions. The decoder need not certify the existence of a
comparison packing. With these bounds, sign enumeration takes
$2^{O_d(hM)}$ time and all remaining operations fit the stated
bit complexity.

\subsection{The unit-reward algorithm}\label{sec:table}

For now disjointness refers to the closed cycle traces, so that
nested cycles are allowed. Each input cycle has unit reward and
an auxiliary nonnegative rational cost.
We now prove Proposition~\ref{prop:unit}.

\subsubsection{Table entries and transitions}

Enumerate the bounded descriptions of Lemma~\ref{lem:encoding}.
Each drawing contains the fixed frame. Include every open face
inside the frame as a state, as well as the open frame itself.
For each state $V$ and each $0\le j\le r$, let $A_i(V,j)$ be the
least cost obtained so far for exactly $j$ disjoint cycles wholly
in $V$, keeping a witness. Use $+\infty$ if unavailable and zero
for $j=0$. We specify the initialization $A_0$ below.

Let $\mathcal Q(P,V)$ be all open faces of drawing $P$ contained
in $V$. For arrays through count $r$ use convolution
\[
 (A\star B)(j)=\min_{0\le l\le j}\bigl(A(l)+B(j-l)\bigr).
\]
Keeping the previous entry allows the branches of a solution
to have different depths. The update is the pointwise minimum
\begin{equation}\label{eq:dp}
 A_{i+1}(V,\cdot)=\min\left\{A_i(V,\cdot),\
 \min_P\ \mathop{\star}\limits_{Q\in\mathcal Q(P,V)} A_i(Q,\cdot)\right\}.
\end{equation}
Here the iterated convolution, denoted by a star with a subscript, combines
one face at a time, with only count zero available for an empty
collection. Different open faces are disjoint, so every resulting
union is feasible even for a drawing intended for another state.
At most $n$ input costs occur in any finite sum, giving polynomial
bit length.

For the geometric operations, subdivide segments at endpoints and
crossings, merge overlapping elementary pieces and retain isolated
points. Between consecutive vertex columns take the open vertical
intervals between the drawn edges and join adjacent slabs through
the unblocked intervals on the separating column. This computes
the open faces including those with slits. To check inclusion of
two open faces overlay their drawings and test the relatively
open cells of every dimension, so even a missing point or slit
is detected. A cycle is wholly in a face if each of its edges
avoids the boundary and one of its points belongs to the face,
by connectedness. These operations are polynomial in the drawing
sizes and bit lengths.

For a required component $W$, its own boundary has $W$ as a
face. Adding a gate gives precisely the components after that
activation inside $W$. At a division use the clipped contours of
all the children simultaneously. A component of a child intersected
with $W$ is an open face, since leaving the child within $W$ requires
meeting its contour, and no other child contour enters its interior.
Extra faces, including any that we ignore in the comparison, can
contribute count zero. Thus we have every required transition
along the good paths, even if branches below it are abandoned.
Use $Y^{12}$ iterations, enough for all divisions and activations
on a path by Lemma~\ref{lem:leaves}. List construction, decoding,
and all these transitions take $2^{O_d(hM)}\operatorname{poly}
(\mathcal L)=n^{O_d(q)}\operatorname{poly}(\mathcal L)$ time.
It remains to initialize against comparisons of size at most
$Y^{26}$, even in states with as many as $n$ candidates.

The outer table handles comparisons through size $r$. At size
$Y^{26}$ we can afford to specify every new line by its absolute
name because only $O_d(Z)$ further levels are needed. We use this
simpler dissection until the size drops to $10^4dM_0^2$, with
$M_0=K\lceil q\rceil_2$. This last bound is $O_d(q^2)$, so an
exact algorithm taking $n^{O_d(\sqrt{a_0})}$ time at size $a_0$
still fits the $n^{O_d(q)}$ budget. In all three cases the size
bound applies to the solution being compared with the table.

\subsubsection{Using only absolute names}\label{sec:absolute}

For any sublist start again in a fresh frame. Here $n$ is still the
size of the full cycle list, even for a shorter sublist. Take a dyadic
$1\le J_0\le2n$, put $M_0=KJ_0$, and use $b=1$, one zone, no
tests, $w_s=1$ and $r_s=0$. Use all input edge supports and vertex
signs at every grade. Give the elementary lines price one,
retaining price $J_0$ for extensions of old supports and the
associated alignment columns. At comparison size $m\ge10^4dM_0^2$
we have $t=m/M_0^2$ and $d/t\le10^{-4}$. The geometric proof of
Proposition~\ref{prop:alternative} applies at this atom bound.
There are no bad probes from recent exposures, the exact cell
and sign bounds apply throughout, and the final probes still
charge all cycles. Thus the same balances hold with loss in
count at most $C_0m/M_0$.

Over $O(L_n)$ levels there are polynomially many possibilities
for a single line by Section~\ref{sec:disk-shifts}. The birth
position has $O_d(M_0+1)$ choices. Keeping the higher price for
extensions and dependent alignments bounds their number at each
division by $O_{H,d}(M_0/J_0)=O_{H,d}(K)$, giving only a constant
number of further choices per generation on any one support.
A drawing of $O_d(M_0)$ absolute lines and the associated endpoint
indices therefore costs $O_d(M_0L_n)$ bits. Enumerating all such
drawings takes $n^{O_d(M_0)}\operatorname{poly}(\mathcal L)$ time.

\subsubsection{Exact small tables}\label{sec:tiny-exact}

Given a sublist and a bound $1\le a_0\le n$, we can find a
least-cost packing at each cardinality through $a_0$ in time
$n^{O_d(\sqrt{a_0})}\operatorname{poly}(\mathcal L)$. For each
target $\ell\le a_0$ use exhaustive search for bounded $\ell$.
For larger $\ell$ let $J_0$ be the largest power of two at most
$\sqrt\ell/(100\sqrt d K)$. Then $M_0=\Theta_d(\sqrt\ell)$
and $\ell\ge10^4dM_0^2$. Use only the first, cardinality-balancing
division with these absolute names. For any comparison of size
$\ell$ this division discards at most $O_d(\sqrt\ell)$ cycles,
leaving at most $(1-\gamma)\ell$ in each child.

Guess the drawing and a list of at most $O_d(\sqrt\ell)$ discarded
cycles. Check that the list is pairwise disjoint and delete it
and all its neighbors from the remaining candidates. Restrict
these candidates separately to the cycles wholly in each open
face. Recurse with fresh frames on those sublists through size
$\lfloor(1-\gamma)\ell\rfloor$, reducing the bound to the number
of candidates when smaller. Convolve the resulting arrays with
the fixed guessed list and read count $\ell$. The zero bound
requires only the empty family.

Every answer is feasible. For a minimum-cost comparison the
correct drawing and discarded list occur, so induction gives
exactness. The time for sibling calls adds, and both the number
of guesses and the work per level excluding recursion are bounded
by $n^{O_d(\sqrt{a_0})}$ up to a common polynomial bit factor.
The successive square roots of the target bounds along a branch
sum to $O(\sqrt{a_0})$, proving the time bound.

\subsubsection{Initializing the outer table}

For each state $V$ restrict to cycles wholly in $V$ and use
the absolute-name procedure on this sublist with
$J_0=\lceil q\rceil_2$. Initialize each of its own states
by the exact subroutine through $\min\{r,10^4d M_0^2\}$, again
reducing to the available number of candidates. Iterate
\eqref{eq:dp} on the absolute drawings for $O_d(Z)$ rounds.
A comparison of size at most $Y^{26}$ reaches the exact regime
within this depth by cardinality balance every third division.
Take $K$ large enough for $C_0/M_0\le1/2$. Each level retains
at least a $1-C_0/M_0$ fraction of the total count, carrying
already stopped families along unchanged. Deletions do not
increase cost. By convolution the frame table therefore captures
at least
\[
              (1-C_0/M_0)^{O_d(Z)}\ge\exp(-O_d(Z/q))
\]
of any such comparison at no greater cost. Use this table as
$A_0(V,\cdot)$. The entire initialization, including the exact
subroutines and repetition over outer states, fits in
$n^{O_d(q)}\operatorname{poly}(\mathcal L)$ time.

\begin{proof}[Proof of Proposition~\ref{prop:unit}]
For a packing $I$ take the refinement of Lemma~\ref{lem:good-paths}
with $N=|I|$. At each retained leaf component use its surviving
cycles as the comparison for initialization, valid by
Lemma~\ref{lem:leaves}. Their total count is at least
$|I|\exp(-20\theta)$ and their total cost is at most that of $I$.
Every required union occurs in~\eqref{eq:dp}. Induction gives
at the root the product of the two retention factors at no
greater cost, as desired since $\theta=Z/(200q)$.
\end{proof}

\subsection{Checking containment when combining faces}\label{sec:holes}
We now reinstate the original objects. Say that a family of copies
is admissible if the cycle traces are pairwise disjoint and the
distinct owners represented in the family form a packing of the
original objects. Copies of the same owner may all be used.
We prove the unit-reward guarantee of Sections~\ref{sec:pack}--\ref{sec:retention}
with admissibility required of both the comparison family and
the output.

For two disjoint Jordan curves their closed disks are disjoint
or one lies in the open interior of the other. Hence by
Lemma~\ref{lem:copies} the only possible conflict between distinct
owners in disjoint open faces is strict nesting of their cycles.
The geometry of the comparison proof is unaffected by imposing
admissibility, since every surviving comparison family is a subset.
The issue concerns the substitution of computed answers for those
families.

\subsubsection{The information at a face}
Work on the sphere with a distinguished point at infinity.
For a bounded connected open face $V$ a hole is a component of
$\mathbb S^2\setminus V$ other than the component containing
infinity. This convention includes a slit or an isolated point
if it is a separate component of the complement. A cycle wholly
in $V$ encloses either all or none of each hole, by connectedness.
It cannot enclose the component containing infinity.
For an admissible family in $V$, every hole that is enclosed
has a unique enclosing owner. Indeed the disks of two owners
enclosing that hole meet.

A table for a face $V$ has the following additional indices.
\begin{itemize}
\item A label $\lambda(K)$ on each hole $K$, either $0$ or an owner.
Label $0$ forbids enclosing $K$. A positive label permits only cycles
of that owner to enclose $K$. It permits no enclosure as well.
The exterior component always has label $0$.
\item An owner restriction, either unrestricted or a single owner
to which every chosen cycle must belong. The empty family is
permitted in either case.
\end{itemize}
Thus all extra conditions are inherited by subsets. For a specific
family use the actual enclosing owner at each enclosed hole and
zero elsewhere. We call these its actual labels.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round,scale=.96]
\begin{scope}
 \fill[sea!9](0,0)rectangle(5,3.2);
 \draw[ink,thick](0,0)rectangle(5,3.2);
 \filldraw[white,draw=ink,thick](1.4,1.0)rectangle(3.6,2.2);
 \draw[sea,very thick](.78,.55)rectangle(4.22,2.65);
 \draw[rust,very thick](1.95,1.24)--(3.12,1.6)--(2.25,2)--cycle;
 \node[sea] at (.36,1.62){$V$};
 \node[sea] at (2.5,2.88){\small owner $i$};
 \node[rust] at (2.57,1.61){$j$};
 \node at (2.5,-.45){\small (a) A forbidden combination, $i\ne j$};
\end{scope}
\begin{scope}[shift={(7,0)}]
 \fill[sea!9](0,0)rectangle(5,3.2);
 \draw[ink,thick](0,0)rectangle(5,3.2);
 \filldraw[white,draw=ink,thick](1.4,1.0)rectangle(3.6,2.2);
 \draw[sea,very thick](.78,.55)rectangle(4.22,2.65);
 \draw[sea,very thick](1.7,1.2)rectangle(3.3,2.0);
 \node[sea] at (.36,1.62){$V$};
 \node[sea] at (2.5,2.88){\small owner $i$};
 \node[sea] at (2.5,1.61){$i$};
 \node at (2.5,-.45){\small (b) Two copies of the same owner};
\end{scope}
\end{tikzpicture}
\caption{The shaded face surrounds a hole containing another face.
The outer cycle forces the owner restriction $i$ on every answer
in the hole. Boundary disjointness alone would allow both pictures.}
\end{figure}

\begin{lemma}[Combining faces]\label{lem:glue}
Suppose a transition in a bounded face $V$ uses pairwise disjoint
connected open subfaces $V_1,\ldots,V_l$. Given a choice of labels
for the subfaces, the owner restrictions needed on them can be
computed in polynomial time. With these restrictions, arbitrary
allowed admissible answers combine into an admissible answer for
the parent, provided the labels pass the parent check below.
Conversely the actual labels from any allowed admissible family
distributed among these subfaces pass the check and preserve that
family.
\end{lemma}
\begin{proof}
First check the parent labels. For a hole $K$ of $V$ and a child
$V_i$, the whole of $K$ is in a unique complementary component
$K_i$ of $V_i$. If $\lambda_i(K_i)$ is positive require that it
equal $\lambda(K)$. If $\lambda_i(K_i)=0$ impose no check.
This suffices because any child cycle enclosing $K$ encloses
$K_i$. Use the parent owner restriction on every subface as well.

For every ordered pair $i\ne j$, the face $V_j$ lies in a unique
complementary component $K_{ij}$ of $V_i$. If
$\lambda_i(K_{ij})$ is positive, restrict the answer in $V_j$ to
that owner. Intersect all restrictions on each $V_j$. The result is
unrestricted, a single owner, or the empty answer only.
Whenever a cycle of the answer in $V_i$ encloses a cycle in $V_j$,
it encloses $K_{ij}$. Thus both cycles have the same owner.
Since the traces are in disjoint faces, this excludes every
possible conflict between the answers.

Conversely, given a legal family, take the actual labels.
A positive label imposed on $V_j$ arises from some enclosing
cycle in $V_i$. Every chosen cycle in $V_j$ then has the
enclosing owner by admissibility. The parent check follows
likewise. All component tests can be performed by planar overlays
and point location. A representative point of a complementary
component suffices when testing enclosure by a disjoint cycle.
\end{proof}

\subsubsection{How many labels are needed in a transition?}
A transition may have many subfaces. We need a bound on their
total number of holes, since the labels are guessed
simultaneously.
\begin{lemma}[Holes in one transition]\label{lem:holes}
There is a constant $c_{\rm hole}$ such that all transitions needed for the
comparison argument of Sections~\ref{sec:pack}--\ref{sec:retention} have parent
hole count at most $c_{\rm hole}$ and sum of child hole counts at most $c_{\rm hole}$.
This holds also during individual gate insertions.
\end{lemma}
\begin{proof}
We use a fact about a finite nonempty planar drawing $G$ after
subdivision at crossings, endpoints and overlap endpoints. Merge coincident elementary edges and keep isolated points as vertices. If it has $c$ connected components,
the sum over the faces on the sphere of the number of complementary
components of the face minus one is $c-1$. One way to see this is
to thicken each component into a small connected regular neighborhood.
Its boundary has $2-v_i+e_i$ circles for a component with $v_i$
vertices and $e_i$ edges, by Euler's formula for a genus-zero
surface with boundary. Each complementary face has one boundary
circle per complementary component of the original face.
Indeed the boundary walks follow the two sides of edges, including
both sides of a slit. For one connected component each incident
face has one such walk. Adding a disjoint component in that face
introduces one additional walk in the surrounding face and one
walk for each newly created face. Existing walks can be redistributed
among these faces, with their total count unchanged. Hence the asserted count also
follows directly by induction over the components. Summing the
circle counts and subtracting the number of faces gives
$2c-|V(G)|+|E(G)|-(1+c-|V(G)|+|E(G)|)=c-1$.
This argument also shows that the boundary of a face has at most
one connected part for each complementary component.

At a nonexceptional first-tree region $U$ there are at most $H$
old boundary contours. In $U$, all activated gates under
consideration consist of complete chords with ends on $\partial U$.
This follows from the exclusion of gate endpoints and intersections
for the inclusive list in Section~\ref{sec:grid}. The old contours
and all these chords together have at most $H$ connected
components. Therefore every component $W$ under consideration has
at most $H-1$ holes and its boundary has at most $H$ connected
components. This holds for the intermediate components during
activation too.

Use just $\partial W$, the frame and the transition pieces from
Section~\ref{sec:clip}. Adding one gate introduces at most one new
drawing component. For a division there are $O_{H,F}(1)$ child
contours before clipping. Every connected portion clipped to $W$
attaches to $\partial W$ after taking its closure, unless the
whole contour is inside $W$. Thus even when clipping produces
many pieces, there are only $O_{H,F}(1)$ extra components.
The drawing fact bounds the sum of the hole counts. The absolute
divisions and the first division in the exact recursion satisfy
the same bound without activation. All constants are independent
of the sizes and the test histories.
\end{proof}

\subsubsection{The modified tables}
For a fixed interval of allowed counts, store a cheapest witness
for each attained count, face, label vector and owner restriction.
Enumerate the drawings of Lemma~\ref{lem:encoding}. Before
building any label table or invoking any initialization, discard
every state with more than $c_{\rm hole}$ holes. Count components after
subdividing the drawing, so this test takes polynomial time.
Use the same restriction within fresh-frame calls. Ignore a
transition exceeding the bounds of Lemma~\ref{lem:holes}, retaining
the drawings needed by the comparison proof. Enumerate the child
labels, compute the restrictions in Lemma~\ref{lem:glue}, and
convolve the resulting cost tables one face at a time. The number
of simultaneous label choices is at most $(n+1)^{c_{\rm hole}}$, where
$n$ may here denote the number of copies. No separate guess of a
restriction on every child is needed. A child forced to be empty
uses only the zero-count entry.

At the two changes of frame in Section~\ref{sec:table}, carrying
arbitrary lists of ancestors would invalidate the time bound.

To initialize a fresh frame for a face $V$, take the sublist of
cycles wholly in $V$ satisfying its owner and hole restrictions.
These restrictions are individual predicates on cycles. Every
subset of the sublist respects them. Consequently the fresh frame
needs no memory of the old labels. It uses the same modified
tables for its own faces. Its answer can be installed directly
in the original entry. A filter inherited from an earlier frame
remains in force because each recursive input is a sublist of the
filtered list.

In the exact recursion for target $\ell$, check that the guessed
discarded cycles form an admissible family. Delete them and every
candidate incompatible with any of them, using both the trace
and the owner tests. Enumerate the actual hole labels of the
remaining comparison families in the faces of the guessed drawing.
More precisely, try all labels and apply Lemma~\ref{lem:glue}.
Filter each face's list by the resulting restrictions before
recursing with a fresh frame. At the base of the recursion check
admissibility explicitly. The correct guesses for a minimum-cost
family occur, and induction and the gluing lemma give exactness.
The additional factor $n^{O_d(1)}$ at each step is absorbed in
$n^{O_d(\sqrt\ell)}$ for that step. Summing the square roots
along a branch gives the same bound as before.

\begin{proposition}[Packing with containment checks]\label{prop:owned}
For any upper count bound $r'$ and $1\le q\le r'\le n'$ the unit
procedure with these additional indices returns admissible
families. For every admissible comparison family $I$ of size at
most $r'$, some answer has no greater cost and size at least
\[
       |I|\exp\left(-O_d\left(
               \frac{\log\log(4r')+\log q}{q}\right)\right).
\]
The running time on $n'$ copies is
$(n')^{O_d(q)}\operatorname{poly}(\mathcal L')$, with $\mathcal L'$
the input length of the copy instance.
\end{proposition}
\begin{proof}
Use the same comparison tree and refinement on the cycle traces
as in Sections~\ref{sec:pack}--\ref{sec:retention}. The members surviving any set of
deletions are still admissible. Label their subfamilies by the
actual labels in each transition. Lemma~\ref{lem:glue} permits
any computed answers obeying those restrictions to be substituted.
Equivalently, starting with the comparison that remains at the
leaves, take its unions up the tree to define the labels. Thus
no guessed enclosure of a discarded copy is required. Induction
over the transitions, with the two initializations just described,
gives the same retained count at no greater cost.
Lemma~\ref{lem:holes} bounds the additional enumeration.
\end{proof}

\subsection{Recovering the original weights}\label{sec:weights}
\begin{proof}[Proof of Theorem~\ref{thm:poly}]
Use the disk representation of Lemma~\ref{lem:disks}.
Let $w^*=\max_i w_i$. If $w^*=0$ return the empty packing.
Otherwise put
\[
        Q=8rq,\qquad t_i=\lfloor Q w_i/w^*\rfloor,\qquad
        n'=\sum_i t_i,\qquad r'=\min\{n',rQ\}.
\]
Use Lemma~\ref{lem:copies} for the positive counts and omit
the remaining owners. Give a copy of owner $i$ cost $1/t_i$.
One heaviest owner supplies $Q$ copies, so $q\le r'$.
All copies of an optimal packing form an admissible comparison
family of cost at most $r$ and size at most $r'$. Its size is at
least
\[
          Q\OPT_r/w^* - r
           \ \ge\ \left(1-\frac{1}{8q}\right)Q\OPT_r/w^* .
\]
The last step uses $\OPT_r\ge w^*$.

Apply Proposition~\ref{prop:owned} and take the largest count $u$
of cost at most $r$. If $u_i$ of the copies are of owner $i$,
write $a_i=u_i/t_i$ for $t_i>0$, and $a_i=0$ otherwise.
All represented owners form a feasible packing. Moreover
\[
    0\le a_i\le1,\qquad \sum_i a_i\le r,\qquad
    \sum_i a_i w_i\ge u w^*/Q.
\]
Choose the $r$ heaviest represented owners, or all if fewer.
Their total weight is at least $\sum_i a_iw_i$, as is seen by
transferring fractional mass to the heaviest entries first.
Thus the floor operation loses only the factor $1-1/(8q)$.
Since $n'\le8n^3$ and $r'\le8r^3$, the claimed ratio and running
time follow.
\end{proof}

\subsection{A consequence for coloring}\label{sec:color}

As in Fox and Pach~\cite[Theorem~1.4]{fp}, we repeatedly remove
a large independent set. Varying the cardinality cap in
Theorem~\ref{thm:packing} gives a bound in terms of the average
size of a color class.

\begin{corollary}\label{thm:color}
Let $G$ be the intersection graph of the objects in
Theorem~\ref{thm:packing}. For every fixed $0<\nu\le1$, a
deterministic algorithm finds a proper coloring with at most
\[
 O_{k,\nu}\!\left(\chi(G)\bigl(\log(2n/\chi(G))\bigr)^{1+\nu}\right)
\]
colors in time $n^{O_k(1/\nu)}\poly(\mathcal L)$. The same coloring
satisfies this bound with $\chi(G)$ replaced by the fractional
chromatic number $\chi_f(G)$ or by the Hall ratio
$\rho(G)=\max_{\varnothing\ne X\subseteq V(G)}|X|/\alpha(G[X])$.
\end{corollary}

\begin{proof}
On the current set $X$ of uncolored vertices, run
Theorem~\ref{thm:packing} with unit weights for each power of two
$r\le |X|$. Give the largest returned set a fresh color and
remove it. The trial $r=1$ guarantees progress.

Take any $1\le K\le n$ such that $\alpha(G[X])\ge |X|/K$ for
all nonempty $X$. Each of the three parameters satisfies this
condition. For $\chi_f$ this follows by summing the covering
inequalities for a fractional coloring $(\lambda_S)_S$ over $X$,
giving $|X|\le\sum_S\lambda_S|S\cap X|\le\chi_f(G)\alpha(G[X])$.

Whenever $2^jK< |X|\le 2^{j+1}K$ for $j\ge0$, the cap $2^j$ gives
at least $2^j/(C_{k,\nu}(j+1)^\nu)$ vertices. All but the last
iteration in this range remove at most $2^jK$ vertices in total.
Hence the range costs at most $1+C_{k,\nu}K(j+1)^\nu$ colors.
Summing over $0\le j<\lceil\log(n/K)\rceil$ and using at most
$K$ further colors gives $O_{k,\nu}(K(\log(2n/K))^{1+\nu})$.
There are at most $n(1+\lfloor\log n\rfloor)$ calls in all.
\end{proof}

\section{Approximating maximum clique by line transversals}\label{sec:convex}

We prove Theorem~\ref{thm:clique}. A pairwise intersecting family
of convex objects has a line transversal in every direction. The difficulty is to choose
the lines independently in many intervals of directions without
losing compatibility between the polygons chosen in different
subproblems. We first show how to summarize the restriction imposed
by one affine piece of a polygon's support function. We describe
an explicit algorithm for a fixed accuracy exponent first. For
Theorem~\ref{thm:clique}, the candidates for sibling subproblems
share one window, defined in Section~\ref{sec:dict}.

\subsection{A finite set of directions}
First take the Minkowski sum of each object with a sufficiently
small common rational axis-parallel square centered at zero. Every
pair that met now has intersecting interiors and disjoint pairs stay
disjoint. For example, halve the square's side length until all
formerly disjoint pairs stay disjoint. This needs polynomially many
steps since the minimum positive distance between two input objects
is bounded below by an inverse exponential in the bit length, as is
seen by checking distances from vertices to edges. The resulting
polygons have at most $p=k+4$ sides. Indeed, a segment gives at
most six sides, and a point gives four. Apply a rational shear avoiding
vertical sides. For a point $v$ write
$g_v(x)=v_y-xv_x$, and for a polygon $P$ write
\[
 l_P(x)=\min_{v\in V(P)}g_v(x),\qquad
 u_P(x)=\max_{v\in V(P)}g_v(x),
\]
where $V(P)$ is its set of vertices. These are respectively concave
and convex polygonal functions. All their bends belong to the
ordered set $T$ of input side slopes after preprocessing.
On the real line each function has at most $p$ affine pieces.
All polygons and the preprocessing coordinates are rational.

Two polygons meet if and only if the closed intervals
$[l_P(x),u_P(x)]$ and $[l_Q(x),u_Q(x)]$ overlap for every $x\in T$.
Indeed, a separating direction can be taken normal to a side of
one polygon, by testing whether the origin lies in $P-Q$.
Thus for a comparison clique $S$ we can choose numbers $X(x)$
for $x\in T$ with
\[
               l_P(x)\le X(x)\le u_P(x)\qquad(P\in S).       \tag{C1}
\]
The line $y=xz+X(x)$ in primal coordinates $(z,y)$ then hits all
members. If $|T|$ is constant, enumerate the choices taking
$X(x)=\max_{P\in S}l_P(x)$ for each $x$. Each such height is one
of at most $n$ input values, and all polygons meeting every chosen
line form a clique.

For unbounded $|T|$, we use an affine bridge between two
ranges of slopes. Suppose $J$ and $D$ are
nonempty disjoint consecutive ranges in an ordered finite set of real
arguments, with all of one range preceding all of the other. Let
$F$ assign a real height to each argument in these ranges.
There is an affine $h_{JD}$ lying weakly below $F$ on both ranges
and attaining equality somewhere in each. Take the edge between
the ranges on the lower convex hull of the two point sets, allowing
collinearities. If an affine $g$ satisfies $g\le F$ on both ranges
and the minimum of $F-g$ over their union is attained in $J$, then
\[
                         g\le h_{JD}\quad\hbox{on }D.         \tag{C2}
\]
Indeed, shift $g$ up by that minimum to get $g'$ touching $F$
in $J$. There $g'\ge h_{JD}$ at the contact of $g'$.
At the contact of $h_{JD}$ in $J$ we have $g'\le h_{JD}$,
and at its contact in $D$ we also have $g'\le h_{JD}$.
When $J$ precedes $D$, comparison at the contact of
$g'$ in $J$ and the contact of $h_{JD}$ in $D$ gives
$\operatorname{slope}(g')\le\operatorname{slope}(h_{JD})$.
Comparison at the contact of $h_{JD}$ in $J$ now proves (C2)
throughout $D$. The reversed order follows by reflection.
There is a symmetric upper bridge for $g\ge F$. See Figure~\ref{fig:bridge}(a).

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small,line join=round,line cap=round]
\begin{scope}
\fill[sea!7](0,0) rectangle (2.45,2.9);
\fill[ink!7](3,0) rectangle (5.6,2.9);
\draw[ink!65,->](0,0)--(5.93,0);
\node[sea] at (1.2,2.65) {$J$};
\node[ink] at (4.3,2.65) {$D$};
\draw[sea,thick] (0,.5)--(5.6,1.9);
\draw[rust,thick](0,.7)--(5.6,.42);
\draw[rust,dashed](0,1.05)--(5.6,.77);
\foreach \x/\y in {.36/1.8,1/1,1.38/1.52,2/1,2.2/2,3.32/1.9,4/1.5,4.5/2.17,5.19/1.87}
 {\fill[ink](\x,\y)circle(1.8pt);}
\draw[sea] (2,1)circle(3.6pt) (4,1.5)circle(3.6pt);
\node[rust,below] at (4.9,.48) {$g$};
\node[rust,above] at (4.92,.8) {$g'$};
\node[sea,above] at (2.83,1.26) {$h_{JD}$};
\node at (2.8,-.47) {(a) A lower bridge};
\end{scope}
\begin{scope}[shift={(7.1,0)}]
\fill[sea!7](0,0)rectangle(.94,2.9);
\fill[sea!7](4.66,0)rectangle(5.6,2.9);
\draw[ink!65,->](0,0)--(5.93,0);
\draw[ink!35,dashed](.94,0)--(.94,2.88) (4.66,0)--(4.66,2.88);
\draw[ink,thick](0,.12)--(5.6,2.84) (0,2.84)--(5.6,.12);
\draw[sea,very thick](.94,1.04)--(4.66,1.04);
\draw[sea,thick,dashed](0,1.04)--(.94,1.04) (4.66,1.04)--(5.6,1.04);
\foreach \x in {.94,4.66} {\fill[sea](\x,1.04)circle(2pt);}
\draw[rust,very thick](1.894,1.04)--(2.8,1.48)--(3.706,1.04);
\node[rust,above,fill=white,inner sep=1pt] at (2.8,1.92) {$l_P>Y$};
\node[sea,below] at (2.8,1.04) {$Y$};
\node[below] at (.94,0) {$a$};
\node[below] at (4.66,0) {$b$};
\node at (2.8,-.47) {(b) A failed gap};
\end{scope}
\end{tikzpicture}
\caption{In (a) the dots are the values of $F$. Raising $g$ to its
first contact in $J$ gives $g'$, which stays below the bridge on
$D$. In (b) the two affine functions of vertices change order in
the gap. Their values bracket the extension of $Y$ on both shaded
half-lines.}
\label{fig:bridge}
\end{figure}

\subsection{States and inherited restrictions}
An \emph{ordinary restriction} specifies an admissible set of
candidates by the following data.
Fix a numbering of the sides of each polygon, padding to $p$ by
repetition as necessary. Each side number may have a restriction
that its slope belong to an interval of $T$. In addition impose
\[
                  l_P(x)\le F(x),\qquad u_P(x)\ge G(x)
                         \quad(x\in T),                        \tag{C3}
\]
where $F,G$ are each affine on the parts of a common partition
of $T$ into at most $H$ consecutive nonempty ranges. They need
not be continuous across the parts or ordered relative to each
other. An unrestricted initial choice is a sufficiently large
constant for $F$ and its negative for $G$. We call the number of parts the size of the
restriction. In our first algorithm $H$ is a constant depending
only on $p,\eps$. In the second it will grow with the input.
We allow an empty side interval to specify no candidates.

All candidate sets of this type can be enumerated in
$(np)^{O(H+p)}$ time up to polynomial bit costs. In fact the truth
values of all weak comparisons of an affine function $ax+b$ with
$g_v(x)$, over every input vertex and $x\in T$, are given by the
faces of an arrangement of $O((np)^2)$ lines in the $(a,b)$-plane.
Use one rational representative in every face, including edges
and vertices, and enumerate the ranges separately. Consequently
any affine functions used in an existence proof may be replaced,
after the entire candidate set has been defined, by these
representatives. There is no growth in the precision required from
one generation to the next. If $n<p$, exhaustive search suffices.

To bound the length of an inherited list, suppose (C3) uses
$R$ parts and holds for a comparison family $A$. For $b=512p$,
we can strengthen (C3) while retaining at least $c_p|A|$ members
of $A$ and using at most
\[
                         R/16+C_b                             \tag{C4}
\]
parts, where $c_p=2^{-O(p)}$ and $C_b$ is polynomial in $b$.
Here and below strengthening means inclusion of the admissible
candidate sets on the given input.

If $R<b$ simply keep the list. Otherwise group the $R$ parts
consecutively into $b$ bins with at most $\lceil R/b\rceil$ parts
per bin. For a polygon $P$ mark as exceptional any bin on whose
closed argument span $l_P$ or $u_P$ is not affine. There are at most
$2p$ such bins. For each affine piece of $l_P$, among all bins
whose spans lie wholly in its domain, mark one bin attaining the
minimum of $F-l_P$ on their argument sets, if there is such a bin.
Make the corresponding marks for $u_P-G$ on the pieces of $u_P$.
A singleton at a bend is eligible for both incident affine
pieces. Each piece still chooses at most one minimum. There are at most $4p$ marks per polygon in total.

Choose uniformly a set of $\lfloor b/32\rfloor$ bins to be kept
literally, with $b\ge512p$. The probability that all marks of a
fixed polygon are kept is at least $64^{-4p}$.
Hence a choice exists preserving at least $64^{-4p}|A|$ members.
The algorithm will not need to know the marked bins, since it
enumerates the resulting candidate sets.
For every other bin $D$, replace $F$ there by the maximum over
$J\ne D$ of all lower bridges $h_{JD}$ for $F$, and replace $G$
by the minimum of all upper bridges for $G$.
This strengthens (C3). Each surviving polygon has an affine piece
on $D$ with its minimum slack marked in a different bin in the
same piece, so (C2) proves feasibility. The new two functions
have a common subdivision into $O(b^2)$ parts per replaced bin,
for example by cutting at every intersection of their defining
lines within each envelope. The kept bins cost at most
$(b/32)\lceil R/b\rceil\le R/16$ parts. This proves (C4).

\subsection{Finding a gap for each polygon}

Consider a comparison clique $S$ of size $m$ in one state.
Take $m\ge B$, for a large integer $B$ fixed later. Include the
extreme slopes of $T$ in a sample, and take order statistics at
strides $\lceil pm/B\rceil$ in the sorted list of all side slopes
of $S$. Coalesce equal slopes. There are at most $B+2$ sampled
arguments and each open gap contains at most $2pm/B$ side
occurrences. At each sampled argument $x$ choose the smallest
common height $X(x)$ in (C1). It is a vertex value, so we can
enumerate all such samples in $(np)^{O(B)}$ time. Fix common
heights on the other arguments too, for the analysis alone.
Write $Y$ for the piecewise affine interpolation of the sampled
heights.

Consider only candidates whose projection intervals at sampled
arguments contain the sampled heights. Say a polygon fails a gap
$(a,b)$ from above if $l_P(x)>Y(x)$ for some $x\in T\cap(a,b)$.
Failure from below means $u_P(x)<Y(x)$ at such an argument.
A failed gap contains a side slope of $P$ strictly between its
ends, since otherwise both support functions are affine throughout
the gap. In particular at most $2pm/B$ comparison polygons fail
any one gap.

\begin{lemma}[Two failures in one gap]\label{lem:failed}
If two candidates fail the same gap from the same side, their
projection intervals overlap everywhere outside the open gap.
\end{lemma}
\begin{proof}
Consider failures from above, as in Figure~\ref{fig:bridge}(b). Extend the affine piece of $Y$ on
$[a,b]$ to the entire line. For each of the two polygons take a
vertex whose function is at most $Y$ at $a$, and another whose
function is at most $Y$ at $b$. The first function must be
strictly above $Y$ at $b$, and the second strictly above $Y$ at
$a$, since at some interior argument all vertex functions are
strictly above $Y$. On the entire half-line to the left of $a$
the first function stays below or on $Y$ and the second stays above
it. The opposite holds to the right of $b$. Thus both projection
intervals contain the extended affine function there.
Reflection proves the other case.
\end{proof}

There are two types of exceptional cliques to enumerate in a state.
Candidates passing every argument of $Y$ form one clique.
For any two different gaps and one choice of failure side in
each, all candidates with these two failures form a clique by
Lemma~\ref{lem:failed}. These $O(B^2)$ cliques cover all comparison
polygons except those failing exactly one gap. Call that gap the
polygon's own gap. This reduction uses only the two extreme
vertex functions and the fact that overlapping projections in all
directions of $T$ certify intersection.

For example, consider the segments $P=[(-1,0),(1,2)]$ and $Q=[(-1,-2),(1,4)]$
before thickening. For $P$ the two vertex functions are $x,2-x$.
For $Q$ they are $x-2,4-x$. At slopes $0,2,4$ the smallest
common intercept is zero, so $Y=0$. The line of slope one through
the origin misses $P$, and the line of slope three through the
origin misses $Q$. Thus the two segments have different failed gaps
(Figure~\ref{fig:gaps}). They meet at $(0,1)$, so $X=1$ would
certify both throughout. In general the common intercept can
depend on the slope, and we must convey enough of this information
to the two children.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1.31cm,y=.52cm,font=\small,line join=round]
\foreach \a/\c/\s/\z/\l in {0/sea/1/0/P,7.15/rust/3/2/Q}{
\begin{scope}[xshift=\a cm]
\fill[\c!10] (0,-\z)--(\s,1)--(0,2+\z)--cycle
(\s,1)--(4,4-\z)--(4,\z-2)--cycle;
\foreach \i in {0,2,4}
 \draw[ink!42,dotted] (\i,-2.15)--(\i,4.1);
\draw[thick,\c] (0,-\z)--(4,4-\z) (0,2+\z)--(4,\z-2);
\draw[ink,dashed] (0,1)--(4,1);
\draw[ink] (0,0)--(4.36,0) node[right] {$Y$};
\draw[\c,ultra thick] (\z,0)--(\z+2,0);
\foreach \i in {0,2,4} \fill[ink] (\i,0) circle(1.8pt);
\foreach \i in {0,1,...,4} \node[below] at (\i,-2.03){$\i$};
\draw[\c,thick,{Stealth[length=1.35mm]}-{Stealth[length=1.35mm]}]
(\s,.08)--(\s,.93);
\node[above,\c] at (2,3.56) {Segment $\l$};
\end{scope}}
\end{tikzpicture}
\caption{The shaded region gives the possible intercepts at
each slope. The bold intervals on $Y=0$ mark failures in $(0,2)$
and $(2,4)$, respectively. The dashed line at height one stays
in both shaded regions.}
\label{fig:gaps}
\end{figure}

Let $S_0$ consist of the members left after removing the
$B^{O(1)}$ exceptional classes. If
$|S_0|<m/2$, one exceptional clique contains at least
$m/B^{O(1)}$ members. Otherwise we construct child states.
By choosing a common side number $d$ and retaining only polygons
whose $d$-th side slope lies in their own gap, keep at least
$|S_0|/p$ members. This single choice will make the candidate sets
of distinct children disjoint.

Regard the nonempty open gaps as bins, with their argument sets
given by $T$ strictly between the corresponding consecutive
sampled slopes. Mark bins separately for each remaining polygon
as in the proof of (C4), this time with $F=G=X$ on the union of
the bins. There are again at most $4p$ marks. Activate each bin
independently with probability $1/2$. Keep a polygon if its own
bin is active and all its marks other than the own bin are
inactive. Each polygon survives with probability at least
$2^{-4p-1}$. Fix one outcome keeping at least the expected number.
For each active bin $D$ put
\[
 M_D=\max_{J\ne D}h_{JD},\qquad
 N_D=\min_{J\ne D}\widehat h_{JD},
\]
where $h_{JD},\widehat h_{JD}$ are the lower and upper bridges
of $X$ on the two bins. The other bins $J$ here may be inactive.
We take the maximum of an empty family to be a sufficiently
small constant and the minimum of an empty family to be a
sufficiently large constant. On $D$ we have
$M_D\le X\le N_D$. Every survivor whose own bin is different
from $D$ satisfies
\[
                     l_P\le M_D,\qquad u_P\ge N_D
                              \quad\hbox{on } D.               \tag{C5}
\]
Indeed, since $D$ is active it is not a marked bin of this
polygon. On $D$ the lower support uses an affine piece whose
minimum slack, over all bins contained in the piece, is
attained in a different bin. Equation (C2) applies. The upper
support argument is symmetric. This argument does not require
the same vertex of $P$ to realize its support in two different
active bins.

For each active bin $I$ with surviving comparison members,
intersect the old restriction on the $d$-th side slope with $I$.
In addition to (C3), require the new candidates to satisfy
the following bounds.
\begin{itemize}
\item On the sampled slopes and inactive bins, impose
$l_P\le Y\le u_P$.
\item On every other active bin $D\ne I$, impose (C5).
\item On $I$, impose $l_P\le N_I$ and $u_P\ge M_I$.
\end{itemize}
Every survivor with own bin $I$ satisfies these tests. They
guarantee that any two new candidates in distinct children
intersect. In fact at sampled or inactive arguments both
projection intervals contain $Y$. At an active argument in
$D$, candidates from other bins contain $[M_D,N_D]$, and any
candidate from $D$ has an interval meeting $[M_D,N_D]$.
At least one of the two candidates is from another bin.
This proves overlap in all directions of $T$.

These new conditions have the form (C3) on at most $C B^3$ parts for
an absolute $C$, by cutting at the relevant line intersections
in each bin. To conjoin them with the inherited list take the
pointwise minimum of the bounds on $l_P$ and the pointwise
maximum of the bounds on $u_P$. In the common refinement each
of these operations introduces at most one new cut per part.
Hence the combined list has at most $3(H+CB^3)$ parts. Use
(C4) separately in each child. This returns to at most $H$
parts if $H$ is a sufficiently large constant multiple of
$B^3+C_b$. The strengthened child sets remain subsets of the
parent set, are pairwise disjoint by the common side number
restriction, and remain completely adjacent to each other.
Let $m_I$ count the comparison polygons assigned to $I$ and
retained after compression. Other candidates in the child are
irrelevant to this count. We have
\[
          \sum_I m_I\ge \gamma_p m,\qquad
          m_I\le 2pm/B,\qquad
          \gamma_p=\frac{2^{-4p-1}64^{-4p}}{2p}.               \tag{C6}
\]
Empty children can be dropped.

\subsection{The algorithm for a fixed exponent}\label{sec:fixedclique}

\begin{proposition}\label{prop:expclique}
For $0<\eps<1$ one can find a clique of size at least
$\omega^{1-\eps}$ on the inputs of Theorem~\ref{thm:clique}
in time $n^{2^{O(k/\eps^2)}}\poly(\mathcal L)$. Allowing a
constant depending on $k,\eps$ in the approximation factor
reduces the time to $n^{2^{O(k/\eps)}}\poly(\mathcal L)$.
\end{proposition}
\begin{proof}
Choose $B=2^{O(p/\eps)}$ large enough that
$\gamma_p(B/(2p))^\eps\ge1$ and $B>2p$.
Let $E_B=16(B+2)^2$ be an upper bound on twice the
number of exceptional classes. Let
$L_0=\max(B,\lceil E_B^{1/\eps}\rceil)$.
We address the dependence of the running time on this
threshold below.

Enumerate the candidate sets described above. In each state
take the best of the following choices.
\begin{enumerate}
\item A largest clique of size at most $L_0$, by enumeration.
\item Any exceptional clique, enumerating the samples of slopes
and heights by the finite lists described above.
\item The union of answers on at most $B+1$ states whose candidate
sets are proper subsets of the current set, pairwise disjoint and
completely adjacent across sets. Check these conditions directly in
the input graph.
\end{enumerate}
Process states in increasing order of their candidate set sizes.
All answers are cliques. If the construction in (C6) produces
only one child, the inequality $\gamma_p(B/(2p))^\eps\ge1$
and $0<\eps<1$ would contradict (C6). Thus at least two
children are nonempty and proper in the case where we use them.

For every comparison clique of size $m$ in a state, induction
on the state size gives an answer of size at least $m^{1-\eps}$.
The cases $m\le L_0$ and $m=0$ are immediate. If an exceptional
class contains at least $m/E_B$ members, the claim follows from
$m> L_0$. Otherwise (C6) and the induction hypothesis give at least
\[
      \sum_I m_I^{1-\eps}
       \ \ge\ (B/(2pm))^\eps\sum_I m_I
       \ \ge\ m^{1-\eps}.
\]
The initial state contains all polygons. This proves the size
guarantee.

For the running time, we can take $H$ and $B$ to be $2^{O(p/\eps)}$. The state
enumeration and the enumeration of tuples of child states take
$n^{2^{O(p/\eps)}}$ time up to polynomial bit costs.
The samples and exceptional cliques fit in the same bound.
The threshold $L_0$ is $2^{O(p/\eps^2)}$, giving the first
running time in the statement. For the second bound, replace
$L_0$ by $B$ and use the weaker induction guarantee
$m^{1-\eps}/E_B$. An exceptional clique of size $m/E_B$
always meets this guarantee, and the factor $1/E_B$ passes
unchanged through the sum for the child states. This proves both
claims.
\end{proof}

For an approximation factor expressed in terms of $n$ alone,
the faster algorithm can also achieve the literal factor $n^\eps$
in time $f(k,\eps)n^{2^{O(k/\eps)}}\operatorname{poly}(\mathcal L)$.
Use its guarantee with exponent $\eps/2$ when the corresponding
$E_B$ is at most $n^{\eps/2}$, and solve the instance exhaustively
otherwise. In the latter case $n$ is bounded by a function of
$k,\eps$ alone.

\subsection{A division within a subset of the input}\label{sec:unres}

We now let $B$ grow. We cannot list all the states or sample
heights of the preceding algorithm in polynomial time in this
regime. We use them only to prove existence. All tests still use
the original set $T$, even inside a subset $W$ of the input.

\begin{lemma}[Division]\label{lem:division}
Put $H=B^4$ and fix a constant $C\ge1$. Within any input
subset $W$ let the candidates be specified by an ordinary
restriction of size at most $CH$. Let $S$ be a clique of $m\ge B$
candidates. For all sufficiently large integers $B$, one of the
following holds with a constant $\gamma>0$ depending only on $p,C$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A subset of the candidates defined in $W$ by an ordinary
restriction of size at most $H$ is a clique containing at least
$\gamma m/B^2$ members of $S$.
\item There are at most $B+1$ pairwise disjoint subsets of the
candidates, each defined in $W$ by an ordinary restriction of
size at most $H$, and completely adjacent across subsets.
They contain designated subsets $S_i$ of $S$ with
\[
       \sum_i |S_i|\ge\gamma m,\qquad |S_i|\le 2pm/B .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Repeat the sampling and the choice of $Y$ above. If at least
$m/2$ members are exceptional, a single exceptional class contains
$\Omega(m/B^2)$ members. For the class with no failures, impose
$F=G=Y$. For two prescribed failed gaps, extend the interpolating
line of the first gap to the whole line. Use this extension
outside the first gap and the corresponding extension of the
second gap inside the first. The proof of Lemma~\ref{lem:failed}
shows that both extensions work on their respective sets,
irrespective of the sides of failure. Setting $F=G$ equal to
the resulting function yields a clique containing the class.
This uses $O(B)$ parts. Otherwise perform the construction of
(C5) and (C6), which adds $O(B^3)$ parts per child before
compression.

In each case conjoin the new test with the inherited restriction
by intersecting side ranges and refining the two bounds. There
are at most $3(CH+O(B^3))$ parts. Apply (C4) to each resulting
restriction, retaining a constant fraction of the designated
members each time, until at most $H$ parts remain. Since
$H=B^4$, the number of applications is bounded in terms of
$p,C$ for large $B$. Strengthening preserves inclusion, disjointness
and the required intersections. Absorb these constant losses
into $\gamma$.
\end{proof}

\subsection{Windows and local dictionaries}\label{sec:dict}

Number the vertices as well as the sides, padding each list to
length $p$ by repetitions. In this part of the proof we use $t$
for an argument of a support function and $Q$ for a polygon.
For each polygon $Q$ use a point $z_Q\in\mathbb R^{4p}$ listing its $p$
vertices and, for each numbered side, the slope $\xi$ and intercept
$\zeta$ of its supporting line. If one of $l_Q,u_Q$
bends at $\xi$, its value there is the intercept of the corresponding side.
Repeated input points are counted with multiplicity.

Let $d=4p$. A \emph{window} is the set $W$ of input indices captured by
at most $d+1$ closed halfspaces in this space. Include the full input.
The possible memberships can be listed in $n^{O_p(1)}$ time up to polynomial
bit costs. For one halfspace, use the arrangement of the input evaluation
hyperplanes in the space of its coefficients, including equality faces.
Then take intersections of at most $d+1$ lists. Equivalently one can extend
sign vectors one input at a time, testing feasibility by fixed-dimensional
linear programming. There are polynomially many faces in fixed dimension,
as follows by inserting hyperplanes successively and restricting to each
new hyperplane. All tests and representatives can use rational numbers of
polynomial bit length.

\begin{lemma}\label{lem:smallwindow}
Inside a window $W$, the inputs satisfying a constant number of strict
or weak affine inequalities on $z_Q$ can be covered by $O_p(1)$ windows
contained in that set of inputs. The constant can also depend on the
number of inequalities.
\end{lemma}
\begin{proof}
Clip a representing polyhedron to a box containing the inputs, and move
strict faces inward by sufficiently small positive amounts to preserve
the finite membership. The intersection is a polytope with a bounded
number of vertices. Triangulate in its affine hull. Each simplex is a window
on the finite input. In lower dimension one can extend the simplex to
a full-dimensional one by adding vertices arbitrarily close to it,
successively outside its current affine hull. All excluded inputs have
positive distance from the closed simplex. Only membership matters.
\end{proof}

Fix an integer $P\ge1$ and put $\tau=2^{-P}$. For a window of $N$
inputs we use plane subdivisions in which few records change sign.
We spell out the construction because the shape of each exceptional
set will be needed.

\begin{lemma}[Plane dictionaries]\label{lem:cut}
Suppose each input in $W$ contributes $O_p(1)$ indexed lines in a
plane. In a rational box there is a subdivision into relatively open
simplices, including edges and points, with
$2^{O_p(P+\log\log(4n))}$ simplices. For each simplex at most $\tau N$
inputs have a line taking both strict signs at its vertices.
Construction is deterministic in polynomial time in $n,2^P$ and the bit
length. If evaluation at a fixed point of the plane is affine in $z_Q$
for each indexed line, the exceptional inputs of any simplex are covered
by $O_p(1)$ windows of size at most $\tau N$ inside $W$.
\end{lemma}
\begin{proof}
List all sign vectors in the line arrangement. For every tuple of at most
three sign vectors form the set of inputs having a line with opposite strict
signs in that tuple. There are polynomially many sets. Greedily hit all sets
of size greater than $\tau N$. As long as some remain, averaging shows that
one input hits at least a $\tau$ fraction of them. Thus $O_p(2^P\log(2n))$
inputs suffice. Draw their lines in the box and triangulate the cells.
No drawn line changes strict sign among vertices of a closed simplex,
so the exceptional count follows. For each indexed line and ordered pair
of corners, opposite signs are two affine inequalities. Apply
Lemma~\ref{lem:smallwindow} separately to these constantly many choices.
\end{proof}

We repeatedly use the following consequence. Suppose an affine test is
nonnegative at a point in the relative interior of a simplex. Unless it
takes both strict signs at the corners, it is nonnegative at every corner.
This follows by expressing the point as a convex combination with all
coefficients positive. It includes equality at the query point.

\subsection{Rounding a restriction}\label{sec:round}

\begin{lemma}[Coding]\label{lem:round}
For every nonempty window $W$ of size $N$ there is an enumerable family
$\code(W)$ of subsets of $W$, including $W$, of size at most
\begin{equation}\label{eq:codelength}
       2^{O_p(H(P+\log\log(4n)))} .
\end{equation}
Each is defined in $W$ by an ordinary restriction of size at most $C_p H$
for a fixed constant $C_p$. For any ordinary restriction of size at most
$H$, let $A$ be the set it defines in $W$. There is a $D\in\code(W)$
such that
\[
 D\subseteq A,\qquad
 A\setminus D\subseteq \bigcup_{j=1}^{O_p(H)} W_j,\qquad
 W_j\subseteq W,\quad |W_j|\le 2^{-P}N .
\]
The $W_j$ are windows. They need not be contained in $A$.
The enumeration takes time bounded by~\eqref{eq:codelength} times a
polynomial in $n$ and the input length.
\end{lemma}

\begin{proof}
We may assume every affine piece of a restriction lies on a line from
a fixed polynomial-size list. Indeed the comparisons
$s t+b\lesseqgtr g_v(t)$ for all input vertices and all $t\in T$
form a line arrangement in $(s,b)$, and replacing each pair of
coefficients by its face representative preserves all membership tests
on $T$. This observation lets us fix finite rational boxes for the
coefficients and for all the graph points used below. Fix deterministic tie breaking in all dictionaries. The code
never stores the full indices of these representatives.

\blk{Slabs}
Partition $T$ into consecutive slabs. Give an argument weight equal to
the number of occurrences there of side slopes in $W$. Any argument of
weight greater than $\tau N$ forms a singleton slab. Between such
arguments group greedily into maximal consecutive slabs of weight at
most $\tau N$. There are $O_p(2^P)$ slabs, since the total weight is
$pN$ and consecutive greedy groups within a run have combined weight
greater than $\tau N$. This count includes arguments of weight zero.

Round an allowed interval for a numbered side inward to the union of whole
slabs that it contains, possibly empty. The only losses involve at most
two partially included slabs, necessarily nonsingletons. For any light
slab the inputs having a given side slope there are described by two
weak linear inequalities and number at most $\tau N$. They are covered
by $O_p(1)$ small windows by Lemma~\ref{lem:smallwindow}.

Mark every slab containing the first or last argument of any part of the
restriction. There are at most $2H$. There are at most $2H+1$ maximal
runs of consecutive unmarked slabs. Each run belongs to a single part.
We describe the rounding for $l_Q\le F$ in detail. The rounding for
$u_Q\ge G$ is its reflection.

\blk{An unmarked run}
Its least and greatest arguments $a,b$ are known from the slab indices.
For $F(t)=s t+e$ each $Q$ contributes the lines below in the coefficient
plane $(s,e)$.
\[
  sa+e=g_v(a),\quad sb+e=g_v(b)\quad(v\in V(Q)),\qquad
  s\xi+e=\zeta\quad\text{for each side }(\xi,\zeta).
\]
Build the dictionary of Lemma~\ref{lem:cut} for the run. A code gives the
simplex containing $(s,e)$ in its relative interior. Replace $F$ on the
run by the minimum of the at most three lines given by its corners.
This strengthens the test. For a nonexceptional $Q$ originally passing,
the corner inequalities hold at $a,b$ by using a vertex attaining $l_Q$
at each. They also hold at every bend of $l_Q$ in between, by the
corresponding side test. These arguments all belong to the run. Between
them $l_Q$ is affine, so $Q$ still passes. All line evaluations in this
dictionary are affine in the lifted features when the corner is fixed.
The losses are therefore covered by $O_p(1)$ small windows per run.

\blk{A marked slab}
If it has more than one argument, count all polygons of $W$ with a side
slope in it as exceptional. These are covered by $O_p(1)$ small windows.
Every remaining polygon has $l_Q$ affine on the span of the slab.
For a singleton this conclusion holds on the one point without any
exception, regardless of its weight.

Intersect each part with the slab. For every nonempty intersection, record
the first and last graph points of $F$ on it, allowing a single point twice.
The record of $(t,F(t))$ is the simplex containing it in the plane
dictionary for the lines $y=g_v(x)$ of the polygons in $W$. Use a box
whose horizontal extent is exactly the closed span of the slab, so every
corner lies over the slab. For a singleton use the induced subdivision of
a vertical interval. If $Q$ passes at the recorded point and is
nonexceptional for its simplex, a vertex attaining $l_Q(t)$ gives
\[
       l_Q(x)\le g_v(x)\le y
           \qquad\text{at every recorded corner }(x,y).
\]
The sign test is again affine in $z_Q$ for fixed $(x,y)$.

Take the lower boundary of the convex hull of all recorded corners on
this slab as the new $F$. For a singleton take the lowest height.
The hull contains both graph endpoints of each restricted piece, hence
also the segment between them. It spans the slab and its lower boundary
is at most the old $F$ at every argument. Conversely an affine $l_Q$
below all the corners is below the entire hull. This proves preservation
outside the counted exceptions, even if arbitrarily many parts had
their endpoints in one slab. For $G$ use an upper boundary.

\par\medskip
\noindent\begin{minipage}[c]{.596\linewidth}
\centering
\begin{tikzpicture}[x=.90cm,y=.86cm, font=\small, line cap=round,line join=round]
\fill[hint!4] (0,.06) rectangle (9.4,3.16);
\draw[hint!60] (0,.06) -- (0,3.16) (9.4,.06) -- (9.4,3.16);
\draw[hint!70,->] (-.10,.06) -- (9.87,.06) node[right,inner sep=1pt]{$t$};
\draw[clay!80,fill=clay!14] (2.45,1.20) -- (1.98,1.94) -- (2.89,1.78) -- cycle;
\draw[clay!80,fill=clay!14] (3.02,2.67) -- (3.45,1.90) -- (3.99,2.65) -- cycle;
\draw[clay!80,fill=clay!14] (5.45,1.03) -- (5.00,1.70) -- (5.91,1.81) -- cycle;
\draw[clay!80,fill=clay!14] (6.25,2.02) -- (6.50,2.91) -- (7.00,2.13) -- cycle;
\draw[clay,line width=1.6pt] (0,2.25) -- (0,3.02) (9.4,1.9) -- (9.4,2.58);
\draw[ink,line width=.92pt] (0,2.65)--(2.45,1.58)
 (3.46,2.42)--(5.45,1.45) (6.56,2.42)--(9.4,2.21);
\foreach \x/\y in {0/2.65,2.45/1.58,3.46/2.42,5.45/1.45,6.56/2.42,9.4/2.21}{
 \fill[ink] (\x,\y) circle(1.55pt);}
\draw[sea,line width=1.22pt] (0,2.25)--(2.45,1.20)--(5.45,1.03)--(9.4,1.9);
\draw[hint,dashed] (0,.80)--(9.4,.39);
\node[ink] at (1.27,2.65) {$F$};
\node[sea] at (7.68,1.14) {$F_{\rm new}$};
\node[hint,fill=hint!4,inner sep=1pt] at (1.05,.76) {$l_Q$};
\end{tikzpicture}
\end{minipage}\hfill\begin{minipage}[c]{.377\linewidth}
\captionof{figure}{Rounding on a marked slab. Each endpoint belongs to a recorded simplex (orange). Their lower hull (green) strengthens all three pieces at once. Every affine $l_Q$ below all corners still passes.}
\end{minipage}\par\medskip
\blk{Counting}
The individual marked slabs and the unmarked runs partition $T$ into
at most $4H+1$ ranges, so the overlay with the original parts has at most
$5H$ parts. Thus at most $10H$ graph-point records per bound are needed on
marked slabs. Both hulls together have $O(H)$ pieces. On unmarked runs
the two envelopes have a constant number per run. Their common refinement
has $O(H)$ pieces in total.

List the marked slab indices, the rounded side ranges, and the simplex
records, grouped by slab or run with separators. The first list determines
all unmarked runs, so their endpoint dictionaries are unambiguous. Each
index costs $O_p(P+\log\log(4n))$ bits by the slab count and
Lemma~\ref{lem:cut}. Enumerate all such records within the above counts,
discarding malformed entries and hulls not spanning their slabs.
The decoded restriction can be evaluated directly on the finite input.
Include $W$ separately. All rational operations have polynomial bit length
by the fixed-dimensional arrangements and elementary line intersections.
Summing the small-window covers proves the claim.
\end{proof}

\subsection{A polynomial-time algorithm using shared windows}\label{sec:windowalgorithm}

We first describe the algorithm with a guess $r$ for the size of an
unweighted optimum. Try the integers from one through $n$ and keep the
largest answer. Set
\begin{align*}
  L&=\lceil\log(2n)\rceil,\qquad U=\lceil\log(2r)\rceil,\qquad
  h=\max\{1,\lfloor(\log U)/6\rfloor\},\\
  B&=2^h,\qquad H=B^4,\qquad P=\left\lceil Lh^2/U\right\rceil .
\end{align*}
In particular $B$ grows as a small power of $\log r$. All logarithms
used to set integer parameters here can be evaluated by bit lengths.

\blk{Table}
The states are pairs $(W,D)$ with $W$ a nonempty window and
$D\in\code(W)$ nonempty. Process them in increasing lexicographic order
of $(|W|,|D|)$. Store the largest clique obtained by the following rules.
\begin{enumerate}
\item Take a single member of $D$, or all of $D$ if it is a clique.
\item Use a single earlier answer with candidate set contained in $D$.
The window may change.
\item Take the union of answers from two to $B+1$ states in this
\emph{same window} whose candidate sets are proper subsets of $D$,
pairwise disjoint and completely adjacent across sets.
\end{enumerate}
Test the inclusions and adjacencies directly on input indices.
Every answer is a clique. Return the answer at the full input with
no restrictions.

\blk{Time}
There are $n^{O_p(1)}$ windows. The second rule can try all earlier
states. Only the third rule requires tuples, and for it the window
is fixed. By~\eqref{eq:codelength} the logarithm of the number of
tuples at a state is at most
\[
 O_p\big(B^5(P+\log(2L))\big)=O_p(L).
\]
Indeed $B^5=O(U^{5/6})$, $h=O(\log(2U))$, and
$U^{5/6}Lh^2/U=O(L)$ while $U^{5/6}\log(2L)=O(L)$.
The table is polynomial in the input length, including all guesses.
In particular, it never enumerates tuples of independently chosen
windows or tuples of unrestricted real parameters.

\subsubsection{How to change windows}
Fix the constant $C=C_p$ of Lemma~\ref{lem:round} in
Lemma~\ref{lem:division}. Apply the latter to a clique $S$ of size
$m\ge B$ in a state $(W,D)$. Round its one restriction in case (i),
or all its child restrictions in case (ii), by Lemma~\ref{lem:round}
in $W$. Count only the designated comparison members.

If the rounded sets retain at least half the designated members in
total, we have either a clique of size at least $\gamma m/(2B^2)$ or
a family of children with total retained size at least $\gamma m/2$,
each retaining at most $2pm/B$ members. In the second case at least
two children retain members for large $B$. They are disjoint nonempty
subsets of $D$, so they are proper. In the first case the clique is
either $D$ or a smaller state in the same window.

Otherwise a single ordinary restriction $A$ and a single loss window
$W_1$ for that restriction contain, in their intersection, at least
$m/B^9$ designated members for large $B$. Indeed even in case (i)
the losses exceed $\gamma m/(2B^2)$, and in both cases the number of
loss windows is $O_p((B+1)H)$. Here $A$ denotes the test on polygons
before rounding. We have $|W_1|\le 2^{-P}|W|$.

Within $W_1$ round the \emph{same} ordinary restriction $A$ again.
If it loses more than half the designated members now under consideration,
take another loss window retaining at least a $B^{-9}$ fraction of those
members in $A$, using the $O_p(H)$ cover. Continue until at least half
survive. The sizes of the nonempty windows strictly decrease, so this must
stop. After $j\ge1$ changes of window we have a coded state $(W',D')$
with
\begin{equation}\label{eq:jump}
 D'\subseteq D,\qquad |W'|\le 2^{-Pj}|W|,\qquad
 |S\cap D'|\ge m/B^{10j}.
\end{equation}
Indeed each change retains a $B^{-9}$ fraction and the final rounding
costs at most a factor two. Every new window stays inside the previous
one on the finite input. The ordinary test $A$ forces membership in
$D$ inside $W$, and the final code strengthens it. No intermediate
window or restriction needs to be recorded in the table. The second
rule tries the final state directly.

\subsubsection{Approximation guarantee}
Take $a\ge 10$ a sufficiently large constant depending only on $p$.
Write
\[
       \delta=a/h,\qquad \rho=aU/(hL).
\]
It suffices to analyze all sufficiently large $r$, so that
$\delta\le 1/2$ and the preceding estimates hold.
For a clique of size $m\ge1$ in a state with window size $N$, we claim
that the table answer has size at least
\begin{equation}\label{eq:potential}
                    \frac{m^{1-\delta}}{B^3 N^\rho}.
\end{equation}
We induct in table order. A singleton suffices when $m<B$.
The terminal clique of size $\gamma m/(2B^2)$ also suffices for
large $B$. In the division case let $s_i$ be the retained sizes after
rounding. The window stays fixed and
\[
 \sum_{i:s_i>0} s_i^{1-\delta}
 \ \ge\ (B/(2pm))^\delta\sum_i s_i
 \ \ge\ \frac{\gamma}{2}(B/(2p))^\delta m^{1-\delta}
 \ \ge\ m^{1-\delta}.
\]
The last inequality holds by the choice of $a$, since $B^\delta=2^a$.
Apply induction to the contributing children and add.

For a change of window, the ratio of the new lower bound to
\eqref{eq:potential} is at least
\[
       \left(\frac{2^{P\rho}}{B^{10(1-\delta)}}\right)^j\ge 1,
       \qquad P\rho\ge ah.
\]
This proves the induction, including changes that leave the candidate
set itself unchanged.

For the correct guess $r=\omega$ the base-two logarithm of the
approximation factor is at most
\[
    3h+\delta\log r+\rho\log n
       \ \le\ 3h+2aU/h
       \ =\ O_p\big(\log(2r)/\log\log(4r)\big).
\]
Bounded values of $r$ are absorbed into the constant by the singleton
answer. This proves the unweighted assertion.

\subsection{Weights and clique covers}
Let a smallest maximum-weight clique have $r$ members and weight $W^*$.
If the largest individual weight $w^*$ is zero the answer is immediate.
For each guess $r$ replace polygon $i$ by $\lfloor 2r w_i/w^*\rfloor$
identical copies. For the correct guess the maximum unweighted clique
size $m^*$ in the new instance satisfies
\[
    rW^*/w^*\ \le\ 2rW^*/w^*-r\ \le\ m^*
           \ \le\ 2rW^*/w^*\ \le\ 2r^2 .
\]
The lower estimate rounds the chosen optimum. The upper one applies to
the originals of any clique of copies. Identifying copies in an answer
of size $s$ gives weight at least $s w^*/(2r)$. There are at most $2nr$
copies, and the unweighted bound at $m^*\le2r^2$ proves the weighted
assertion of Theorem~\ref{thm:clique}.\hfill$\square$

\begin{corollary}\label{cor:weighted-clique}
If a minimum clique cover has size $c$, one can cover the input by at
most $c\,2^{O_k(\log(2n/c)/\log\log(4n/c))}$ cliques in polynomial time.
\end{corollary}
\begin{proof}
Let $f(x)=2^{a'\log(2x)/\log\log(4x)}$ with a sufficiently large
constant $a'$. For $x$ sufficiently large, $x/f(x)$ is increasing.
With $m$ inputs remaining, the optimum clique has size at least $m/c$.
When $m/c$ is sufficiently large, deleting an approximate clique removes
at least $(m/c)/f(m/c)$ members. On a dyadic range
$2^i\le m/c<2^{i+1}$ this takes $O(c f(2^i))$ deletions.
Finish $O_k(c)$ remaining vertices separately. The extra factor
$O(\log(2n/c))$ from summation is absorbed in the exponent.
\end{proof}

For each fixed $\eps>0$, the weighted factor is at most $r^\eps$
once $r$ is large enough. For smaller $r$ enumerate the cliques up
to the corresponding constant size. The cover bound similarly
gives the literal factor $n^\eps$ by solving the bounded instances
exactly.

\section{Hardness of approximating maximum clique}\label{sec:hardness}

We prove Theorem~\ref{thm:hard} assuming the ordered constraint
theorem (Theorem~\ref{thm:ordered}). Its proof is given in
Section~\ref{sec:expansion}. We first isolate the geometric
construction. The only information it needs about the constraints
is an ordered graph whose edges split into a bounded number of
increasing matchings, in the sense of Section~\ref{sec:orderedintro}.
Section~\ref{sec:basegap} constructs this graph from the tests and
analyzes the resulting gaps.

\subsection{Representing ordered conflicts by unit segments}\label{sec:stripreduction}

We first construct segments of horizontal span one. This allows
us to substitute one drawing into another without changing the
span. We then convert the entire drawing to unit Euclidean lengths
by a single rational transformation of the displacement vectors.

\begin{theorem}[Unit representation]\label{thm:strip}
Let $H$ be a simple graph on $n\ge1$ ordered vertices with $m$
edges, given with an orientation and a partition of its oriented
edges into $d\ge1$ increasing matchings. Empty classes are allowed.
There is a graph $G$ with triangle-free complement of maximum
degree at most three, where
\begin{equation}\label{strip:counts}
 N_0=|V(G)|=(4d+1)n+12m,\qquad
 \omega(G)=2dn+6m+\alpha(H).
\end{equation}
From any clique of size $z$ in $G$ one can recover an independent
set of size at least $z-2dn-6m$ in $H$ in polynomial time.
For each $t\ge1$, the lexicographic power $G^{\circ t}$ has a
representation by unit segments with proper crossings and with
endpoints in the disks of Theorem~\ref{thm:hard}. For fixed disk
radii, the representation is constructible in time polynomial in
$N=N_0^t$, with $O(t^2(d\log(2d)+\log(2n)))$ bits per coordinate.
\end{theorem}

\subsubsection{The disjointness graph}
Construct a graph $D$
of prescribed \emph{disjoint} pairs. For each vertex $v$ make a path
$P_0(v),\ldots,P_{4d}(v)$. An edge $(u,v)$ in matching $t$, numbered from zero,
connects $p=P_{4t}(u)$ to $q=P_{4t+2}(v)$ by the private path in Figure~\ref{fig:path}.

\begin{center}
\begin{tikzpicture}[x=1.065cm,y=1cm,lab/.style={font=\small,inner sep=1pt},dot/.style={circle,fill=ink,inner sep=1.65pt}]
\foreach \i in {0,2,4,6,8,10,12}{
 \draw[clay,densely dashed,line width=1pt] (\i,0)--(\i+1,0);}
\foreach \i in {1,3,5,7,9,11}{\draw[sea,line width=1.05pt] (\i,0)--(\i+1,0);}
\foreach \i/\name in {0/p,1/p^*,2/Q_p,3/Q_A,4/A^*,5/A,6/T,7/W,8/B,9/B^*,10/Q_B,11/Q_q,12/q^*,13/q}{
 \node[dot] at (\i,0) {};
 \node[lab,above] at (\i,.11) {$\name$};}
\foreach \i in {0,13}{\draw[ink,line width=.8pt](\i,-.22)--(\i,.22);}
\draw[clay,densely dashed,line width=1pt](2,-.57)--(2.7,-.57);
\node[anchor=west,lab] at (2.82,-.57) {parallel supports};
\draw[sea,line width=1pt](7.4,-.57)--(8.1,-.57);
\node[anchor=west,lab] at (8.22,-.57) {endpoint cut};
\end{tikzpicture}
\captionof{figure}{Each connector has thirteen edges. The four starred vertices carry the new attachment constraints. Its twelve internal vertices belong to this edge alone.}\label{fig:path}
\end{center}

No port is used twice. Thus $D$ is triangle-free and subcubic. For $G=\overline D$,
\begin{equation}\label{eq:count}
 b=2dn+6m,\qquad N_0=|V(G)|=2b+n,\qquad \omega(G)=b+\alpha(H).
\end{equation}
Indeed, a vertex path contributes at most $2d+1$ independent vertices, with equality
only for all even positions. The odd positions give $2d$ and avoid the ports. A connector
contributes at most six internal vertices, or five if both ports are chosen. These bounds
are attained. If $S$ indexes paths contributing $2d+1$, a solution of size $z$ satisfies
$z\le b+|S|-|E(H[S])|$. Deleting one endpoint per induced edge decodes an independent
set of size at least $z-b$. Conversely choose even positions on a maximum independent
set of $H$ and odd positions elsewhere, then complete each connector.

\subsection{Two auxiliary point sets}
Each auxiliary point $a=(u_a,v_a)$ will specify a supporting line. A pair of points
with equal abscissae will give parallel lines. For other pairs write
$\secant(a,b)=(v_b-v_a)/(u_b-u_a)$. We first prescribe certain unique
maximum secant slopes. They will let us exclude one crossing at a time by a right
endpoint cut.

\subsubsection{The vertex paths}
The first auxiliary set $\mathcal P$ consists of all $P_i(v)$. For $i<L=4d$, the
unique maximum secant from $P_i(v)$ must go to $P_{i+1}(v)$. Put
\[
 X_{2j}=j,\qquad X_{2j+1}=L-j,\qquad
 r=\frac1{10(L+2)},\qquad S_{-1}=0,\qquad S_i=\sum_{a=0}^i r^a.
\]
Set $Y_0=0$, $D_i=X_{i+1}-X_i$, and $Y_{i+1}=Y_i+S_iD_i$. The centers
$(X_i,Y_i)$ have the desired maxima. Indeed, for $j>i+1$ the slope from $i$ to $j$
minus $S_i$, multiplied by $X_j-X_i$, equals
\[
 \sum_{h=i+1}^{j-1} r^h(X_j-X_h).
\]
The leading term has sign opposite to $X_j-X_i$ and magnitude at least $r^{i+1}$.
The tail is bounded by $Lr^{i+2}/(1-r)<r^{i+1}/2$. Earlier centers give slopes at
most $S_{i-1}$. Thus the gap against competing centers is at least $r^L/(2L)$.
The same formula bounds all center slopes in absolute value by two.

To separate vertices within a layer, set
\[
 \Delta=\frac{r^{L+2}}{1000(L+1)^2(n+1)^2},\qquad
 b_0=0,\qquad b_{i+1}=-\frac{r^i}{2D_i}.
\]
For vertex rank $v=1,\ldots,n$ take $z=(-1)^i v\Delta$ and put
\begin{equation}\label{eq:parabolas}
 P_i(v)=\bigl(X_i+z,\ Y_i+S_{i-1}z+b_i z^2\bigr).
\end{equation}
In particular every even layer has the original order. The perturbations of either
coordinate are at most $3n\Delta$, and distinct-layer slopes change by at most
$20n\Delta$ by direct subtraction. This keeps all strict between-layer comparisons
above. Within layer $i$ the slopes are $S_{i-1}+b_i(z+z')$, also smaller than the
intended maximum.

It remains to distinguish the targets in layer $i+1$. For an offset $w$ in that
layer the secant from offset $z$ in layer $i$ is
\[
 m_i(z,w)=S_i+\frac{r^iz+b_{i+1}w^2-b_i z^2}{D_i+w-z}.
\]
The desired target has $w=-z$. Subtracting gives
\begin{equation}\label{eq:diff}
 m_i(z,-z)-m_i(z,w)=
 \frac{(w+z)\bigl[\frac12r^i(w+z)+(b_{i+1}-b_i)z^2+2b_{i+1}z(w-z)\bigr]}
 {(D_i-2z)(D_i+w-z)}.
\end{equation}
The denominator is positive. If $w\ne-z$, then $|w+z|\ge\Delta$.
Since $|b_i|\le1/2$, the two error terms in brackets have total absolute value
at most $3n^2\Delta^2<r^i\Delta/4$. This proves strict maximality. All abscissae in
$\mathcal P$ are distinct. In particular the only possible incoming designated
secant at an even port comes from an odd layer strictly to its right.

\subsubsection{The middle of a connector}
The second set $\mathcal C$ contains four points $A,B,T,W$ for each oriented edge,
with the edge index suppressed. Within a matching of size $k$ take $k$ distinct
decreasing abscissae $x=(k+1-2j)/(8(k+1))$ for $1\le j\le k$, in matching order.
Use
\[
\begin{aligned}
 T&=(x,\,2+x-x^2), &\quad A&=\left(-\frac{2+x^2}{1-2x},\,0\right),\\
 W&=(x,\,-2+x+x^2), & B&=\left(\frac{2+x^2}{1+2x},\,0\right).
\end{aligned}
\]
Translate the configuration of matching $t$ by $(20t,0)$. The points $A$ and $B$ are
the horizontal intercepts of the tangents at $T$ and $W$, respectively. Both
intercepts decrease strictly with $x$ on $(-1/8,1/8)$, so each source list has
increasing abscissae. Strict concavity puts every other upper target below the
tangent at $T$. All targets in the class lie to the right of $A$, so $T$ gives the unique maximum
slope from $A$ among targets. The reflected argument at $B$ uses strict convexity and
targets to its left. Both maximum slopes are greater than $3/4$. Sources lie on the
horizontal axis, and slopes between classes have magnitude less than $5/14$.
The only equal-abscissa pairs are $T,W$ of the same edge.

For each edge associate its first port $p$ with $A$ and its second port $q$ with $B$.
In increasing abscissa order the $2m$ participating ports and their partners in
$\mathcal C$ therefore give the \emph{same order}. In each class all first ports precede
all second ports, and both endpoint orders increase. Write $(p_i,c_i)$ for these
associations in order, $1\le i\le 2m$.

\subsubsection{Copies with freely chosen thresholds}
In each family duplicate every participating point, putting $a^*=(u_a,v_a+\delta)$
for a common small rational $\delta>0$. These are the starred vertices in
Figure~\ref{fig:path}. Every original designated maximum remains unique among finite
secants. The only possible new tie in the limit is a copy of the target. In
$\mathcal C$ no target was copied. In $\mathcal P$ the incoming source is to the
right, so raising the target's copy strictly \emph{decreases} the slope. All other
strict comparisons persist by continuity. Equal abscissae give just the indicated
parallel pairs. From now on both families include the copies.

For each unstarred point choose a rational threshold $s_a$ strictly below the
designated maximum and above every other finite incident slope within its family.
If there is no designated maximum, choose $s_a$ above every finite incident slope.
Each copy will also have a threshold above every finite incident slope, with an
additional freedom we record explicitly.

\begin{lemma}\label{lem:expose}
For copies $a_1^*,\ldots,a_{2m}^*$ in abscissa order and any prescribed
$\tau_1>\cdots>\tau_{2m}$, the thresholds can be chosen so that for every $i$ the
quantity $s_a-\tau_i u_a$ is uniquely maximized at $a_i^*$ over the entire family.
\end{lemma}
\begin{proof}
If $m=0$ there is nothing to prove. Set the first copy's threshold to zero temporarily. Choose consecutive increments
so that
\[
 \tau_{i+1}<
 \frac{s_{a_{i+1}^*}-s_{a_i^*}}{u_{a_{i+1}}-u_{a_i}}<\tau_i.
\]
At slope $\tau_i$ the values increase strictly up to $i$ and then decrease strictly.
Add one sufficiently large constant to every copy's threshold. This preserves all
comparisons among copies, beats the unstarred values, and puts each copy's threshold
above its finite incident slopes.
\end{proof}

\subsection{Realization with unit horizontal span}\label{sec:eqspan}
\begin{lemma}\label{lem:real}
For any rational $0<\eta\le1/10$ the graph $G$ has a rational segment representation
with every horizontal projection of the form $[l,1+l]$, $-\eta<l<0$. All intersections
are proper crossings. The construction takes polynomial time.
\end{lemma}
\begin{proof}
Choose distinct rational $j_i$ decreasing in $(1/4,3/4)$, for example
$j_i=3/4-i/(2(2m+1))$. Use Lemma~\ref{lem:expose} on the two lists with
\[
 \tau_i^{\mathcal P}=\frac1{1-j_i},\qquad
 \tau_i^{\mathcal C}=-\frac1{j_i}.
\]
Both lists decrease strictly. If $m=0$ we omit $\mathcal C$ and all attachments. Apply a common shear $v_a\gets v_a-Zu_a$,
$s_a\gets s_a-Z$. This subtracts $Z$ from each finite secant and from each threshold,
preserving both the cuts and the maxima. Choose $Z$ large enough that
$s_a<-2-8\max_b|u_b|$ throughout. For each $i$ put
\[
 F_i(a)=u_a-(1-j_i)s_a\quad(a\in\mathcal P),\qquad
 K_i(a)=u_a+j_i s_a\quad(a\in\mathcal C).
\]
All $F_i$ values are positive, with unique minimum at $p_i^*$.
All $K_i$ values are negative, with unique maximum at $c_i^*$.
Choose $d_i^P$ halfway between the two smallest $F_i$ values and $d_i^C$
halfway between the two largest $K_i$ values. Thus $d_i^P>0>d_i^C$.

Use a small rational $h>0$. For $a\in\mathcal P$ set $\beta_a=1$, and for
$a\in\mathcal C$ set $\beta_a=0$. Draw
\begin{equation}\label{eq:base}
 f_a(U)=(\beta_a+h u_a)U-hu_a-h^2v_a,\qquad
 h s_a\le U\le 1+h s_a.
\end{equation}
For each association draw two further segments, $Q_{p_i}$ and $Q_{c_i}$, on
\begin{equation}\label{eq:arms}
 g_i^E(U)=j_i U-hd_i^E,\qquad -Mh\le U\le1-Mh,\qquad E\in\{P,C\}.
\end{equation}
Choose $M$ larger than one, all $|s_a|$ and every
$|(d_i^E-d_k^{E'})/(j_i-j_k)|$ for $i\ne k$. Empty lists impose no conditions.
All projections then have the stated form once $Mh<\eta$.

\paragraph{Two original families.}
Within a family distinct-slope lines meet at $U=1+h\secant(a,b)$.
For small $h$ this is beyond both left endpoints. It lies strictly before both
right endpoints precisely when neither endpoint cuts this pair. Equal slopes give
distinct parallel lines. For $a\in\mathcal P$, $b\in\mathcal C$, at either left
endpoint $hs$ the difference $(f_a-f_b)(hs)/h$ tends to $s-u_a+u_b<0$.
At $U=1/2$ the difference tends to $1/2$. This gives a proper intersection.

\paragraph{The new attachments.}
At $a$'s left endpoint, the difference $(f_a-g_i^E)(hs_a)/h$ equals
\[
 d_i^E-\begin{cases}F_i(a)&a\in\mathcal P,\\ K_i(a)&a\in\mathcal C\end{cases}
 \ +\ h(u_as_a-v_a).
\]
This endpoint is inside the projection of the new segment. At $1/2$ the sign of
$f_a-g_i^E$ is that of $\beta_a-j_i$, also the sign of its derivative. The signs
at the two tests agree only for $p_i^*$ with $Q_{p_i}$ and $c_i^*$ with $Q_{c_i}$.
Those pairs are disjoint by monotonicity. Every other such pair crosses properly.
Finally the two new segments at the same index are parallel and distinct, and those
at different indices cross in the common interior by the choice of $M$ and small $h$.
These are exactly the edges and nonedges of Figure~\ref{fig:path} and the vertex paths.
The quantitative bounds below justify the choice of parameters.
\end{proof}

\subsection{Amplifying the gap by substitution}\label{sec:power}

In the lexicographic product $A\circ B$ put a copy of $B$ at
each vertex of $A$, joining two distinct copies completely if
their indices are adjacent in $A$ and leaving them anticomplete
otherwise. Projecting a clique onto its occupied copies gives
a clique of $A$, and the vertices within each copy form a clique
of $B$. Conversely take a maximum clique of $B$ in each copy
indexed by a maximum clique of $A$. Hence
\[
                     \omega(A\circ B)=\omega(A)\omega(B).
\]
Write $G^{\circ t}$ for the $t$-fold product. The narrow endpoint strips
of Theorem~\ref{thm:strip} are crucial here. Figure~\ref{fig:power}
shows how a single substitution works.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
\foreach \offset in {0,7.35}{
 \begin{scope}[shift={(\offset,0)}]
 \fill[ink!9](-2.91,-1.16)rectangle(-2.69,2.09);
 \fill[ink!9](2.69,-1.16)rectangle(2.91,2.09);
 \draw[dashed,ink!55](0,-1.17)--(0,2.12);
 \end{scope}
}
\foreach \a/\b/\c/\lab in {-.84/.84/sea/A,.84/-.84/rust/B,1.68/1.68/ink/C}{
 \draw[\c,very thick](-2.8,\a)--(2.8,\b);
 \node[left=4pt,\c] at(-2.8,\a){$\lab$};
 \begin{scope}[shift={(7.35,0)}]
   \foreach \u/\v in {-.125/.125,.125/-.125,.25/.25}{
     \draw[\c,semithick](-2.8,{\a+\u})--(2.8,{\b+\v});
   }
 \end{scope}
}
\draw[-{Stealth},thick,ink](3.18,.4)--(4.16,.4);
\node at (0,-1.53){(a) A base representation};
\node at (7.35,-1.53){(b) Its lexicographic square};
\end{tikzpicture}
\caption{Each segment in (a) is replaced by an affine copy of
the same three segments. Every member of the copy at $A$ crosses
every member of the copy at $B$, and the copy at $C$ is disjoint
from both. The dashed line meets all segments. Here all endpoints
are aligned on two vertical lines. In the reduction the endpoints
can move within the shaded strips.}
\label{fig:power}
\end{figure}

\begin{lemma}\label{lem:power}
For every integer $t\ge1$, the conclusion of Lemma~\ref{lem:real} holds for $G^{\circ t}$
in time polynomial in $N=N_0^t$ and the bit length of $\eta$, with an exponent
independent of $t$.
\end{lemma}
\begin{proof}
For $t>1$ take the representation of $G^{\circ(t-1)}$ with tolerance $\eta/2$.
Write its lines as $f_v$ over $[l_v,l_v+1]$. For each pair evaluate $f_v-f_w$ at
both ends of the common projection interval. All values are nonzero since every
intersection is proper. Their signs differ exactly for edges. Let $\mu$ be the
minimum of one and their absolute values, and let $A\ge1$ bound all absolute slopes.
Use a fresh base representation of $G$ with tolerance
\[
 \rho=\min\{\eta/2,\ \mu/(16A)\}.
\]
Let $B\ge1$ bound the absolute heights of its segments. At vertex $v$ map this
base representation by
\begin{equation}\label{eq:power}
 (x,y)\longmapsto (U,V)=\bigl(l_v+x,\ f_v(l_v+x)+\mu y/(16B)\bigr).
\end{equation}
This invertible affine map preserves the graph inside a copy. The new left endpoints
are sums of the two left endpoints, in $(-\eta,0)$, and the projected length is
still one. For segments in different copies each end of their common projection
moves by at most $\rho$ from the corresponding outer test. At either new test the
difference of the host heights changes by at most $2A\rho\le\mu/8$. The two added
vertical displacements together contribute at most $\mu/8$. Both signs are therefore
preserved. This realizes the product.
\end{proof}

\subsubsection{Exact unit lengths}
Let $\epsilon>0$ be the fixed radius of the disks.
Choose a rational $0<\eta<\min\{1/10,\epsilon/4\}$. After constructing the entire power,
compress the vertical coordinate by a rational factor $\kappa>0$. An old segment
of slope $a$ has displacement $(1,a)$ before compression. Keep the compressed
midpoint and replace its displacement by
\begin{equation}\label{eq:unit}
 \left(\frac{1-z^2}{1+z^2},\frac{2z}{1+z^2}\right),\qquad z=\frac{\kappa a}{2}.
\end{equation}
The squared length is exactly one. In the coordinates before compression, the new
displacement is $((1-z^2)/(1+z^2),a/(1+z^2))$, which converges to $(1,a)$.
All strict pair tests persist by continuity, including for disjoint parallel
segments. For sufficiently small $\kappa$, the line $U=1/2$ still crosses every
segment in its relative interior. In compressed coordinates each left endpoint
tends to $(l_v,0)$ and each right endpoint to $(1+l_v,0)$, giving the required
disks. One may take $\epsilon$ arbitrarily small. In particular the construction
allows all directions to lie in an arbitrarily short angle interval.

The order of these operations is useful. A new copy may change the Euclidean
lengths of its members. Equation~\eqref{eq:power} preserves the projection length
exactly, which is what makes the one final normalization possible.

\subsection{Precision and computation}
Write $\mathcal B=d\log(2d)+\log(2n)$, with binary logarithms. Every base coefficient
before the choice of $h$ has $O(\mathcal B)$ bits when the parameters are chosen as below.
We count the bits of a rational numerator and denominator separately, allowing a
sign bit. The following elementary observation will also be used for the powers.

\paragraph{Strict signs.}
For a polynomial of bounded degree with $O(B)$-bit integer coefficients, the
eventual sign at a small positive argument holds once that argument is below
$2^{-C(B+1)}$ for an absolute constant $C$. Factor out the lowest nonzero power
and bound the sum of the remaining terms by half the absolute constant coefficient.
A bounded number of rational operations on $B$-bit data and a parameter gives the
same conclusion by clearing denominators. The estimate works simultaneously for
any number of signs with those bounds. We can halve the parameter and check
the desired signs directly. For a maximum or minimum over a list, one of the
values in the list is selected, so the number of entries causes no increase in
the bit length of that number.

\paragraph{Auxiliary data.}
In \eqref{eq:parabolas} the center coordinates and prescribed slopes $S_i$ use a common denominator dividing
$(10(L+2))^{L}$ before the offsets. The extra factors in $\Delta$, $b_i$ and the
offsets cost $O(\mathcal B)$ bits. The data of $\mathcal C$ have $O(\log(2m+2d))$ bits.
The displacement $\delta$ of the copies can be found with $O(\mathcal B)$ bits by the
strict sign observation. For each ordinary threshold take a midpoint of the two
largest finite slopes if a cut is prescribed, and the maximum plus one otherwise.
If only one slope exists and a cut is prescribed, use that slope minus one.

One sum in Lemma~\ref{lem:expose} needs care. For consecutive copies let
$w_i=u_{a_{i+1}}-u_{a_i}$. Choose a common dyadic mesh with step smaller than
$\min_i w_i(\tau_i-\tau_{i+1})/4$ whenever there are consecutive copies.
Round each desired increment $w_i(\tau_i+\tau_{i+1})/2$ to this mesh.
Each strict inequality of the lemma persists. All inputs have $O(\mathcal B)$ bits,
so a mesh with $O(\mathcal B)$ bits suffices. The increments now have a common
denominator and summing at most $2m$ of them costs only $O(\log(2m+1))$
additional bits. A common additive constant for the copies can be chosen by taking
the largest of the required lower bounds and adding one. The shear, the separating
levels $d_i^E$ and $M$ use only extrema and a bounded number of further operations.

\paragraph{Geometry and powers.}
All tests in \eqref{eq:base}--\eqref{eq:arms} are strict signs of bounded degree
after one uses the actual endpoints of the common projection. Thus $h$ and the
base coordinates can be taken with $O(\mathcal B+\bits(\eta))$ bits. At a substitution
step with outer coordinate length $B_0$, the new tolerance, base coordinates and
output coordinates use at most $C(B_0+\mathcal B+\bits(\eta))$ bits for an absolute $C$.
The tightest tolerance in the chain of outer requests is $\eta/2^{t-1}$.
Consequently the final length is at most
\[
 C_1^t\bigl(\mathcal B+t+\bits(\eta)\bigr)
\]
for an absolute $C_1$. This is polynomial in $N$ and $\bits(\eta)$ because
$t\le\log N$ and $d,n\le N_0$. The rational normalization
\eqref{eq:unit} needs only bounded-degree sign tests once more. At fixed $d,t$ and
fixed tolerance the coordinate length is $O_{d,t}(\log N)$.
All lists and all pair checks have polynomial size. This proves the computational
claims in Lemmas~\ref{lem:real} and~\ref{lem:power}.

\subsubsection{A quadratic bound in the power}
A direct choice of scales improves the bit bound to $O(t^2\mathcal B+t\bits(\eta))$.
Write every base row, including the new attachments, as
\[
 f_{a,h}(U)=(A_a+h B_a)U-h(C_a+h D_a),\qquad U\in[hs_a,1+hs_a].
\]
The coefficients are independent of $h$. Put $S=1+\max_a |s_a|$ and let $B\ge1$
bound the absolute heights and slopes of these lines on $[-2,2]$ for $0<h\le1$.

\paragraph{Uniform separation.}
There are positive dyadic powers of two $h_1,\theta,\nu\le1/2$ such that $Sh_1<\eta/2$
and the following holds for $0<h\le h_1$. Each signed difference at a common
projection endpoint of two base rows retains its sign and has magnitude at least
$\nu h^2$ even if the test abscissa moves by at most $\theta h$.

Indeed, at each end of the overlap, $U$ equals $h\max(s_a,s_b)$ or
$1+h\min(s_a,s_b)$. The difference is a nonzero polynomial in $h$ of degree
at most two. If $A_a=A_b$, the slope difference is $O(h)$, so a sufficiently
small multiple of $h$ in horizontal movement costs only a small multiple of $h^2$.
If $A_a\ne A_b$, the right test has nonzero constant term. The left test has
nonzero linear coefficient. For the two original families this is the strict shear
inequality in Section~\ref{sec:eqspan}. For a new segment against an original it is the strict
choice of $d_i^E$. For two new segments of different slopes it follows from $M$.
Thus for different leading slopes the separation is at least a positive multiple
of $h$ and the slope difference is bounded. Shrink $h_1$ so the tail after each
leading term costs at most half that term. Then choose $\theta$ so horizontal
movement costs at most a further quarter, and $\nu$ at most one quarter of the
least absolute leading coefficient.

\paragraph{The segment of a word.}
Choose positive dyadic powers of two $\rho,\sigma\le1/2$ such that
$2S\rho\le\theta$ and $8B\sigma\le\nu$. Use
\[
 h_{i+1}=\rho h_i,\qquad w_1=1,\qquad w_{i+1}=\sigma h_i^2 w_i.
\]
For a word $a_1\cdots a_t$ put $L_0=0$ and $L_i=\sum_{j=1}^i h_j s_{a_j}$.
The line and its interval are
\begin{equation}\label{eq:words}
 F(U)=\sum_{i=1}^t w_i f_{a_i,h_i}(U-L_{i-1}),\qquad
 L_t\le U\le1+L_t.
\end{equation}
This is affine substitution with the scales specified in advance. We have $-\eta<L_t<0$. For two words first differing at position $i$,
all earlier terms cancel and the horizontal shift $L_{i-1}$ is common.
The later terms in either left endpoint have total magnitude at most
$2S\rho h_i\le\theta h_i$. Taking a maximum or minimum preserves this bound.
At both tests the $i$th contribution therefore has the desired sign and magnitude
at least $w_i\nu h_i^2$. The remaining height difference is at most
$4B w_{i+1}\le w_i\nu h_i^2/2$, since all translated arguments are in $[-2,2]$.
Thus the first differing letter decides intersection, as required.

\paragraph{Bit length.}
The coefficients and the leading-term comparisons use $O(\mathcal B)$ bits, so we may
take $\theta,\nu,\rho,\sigma$ with $O(\mathcal B)$ bits and $h_1$ with
$O(\mathcal B+\bits(\eta))$ bits. Hence $\log(1/h_i)=O(i\mathcal B+\bits(\eta))$ and
$\log(1/w_i)=O(i^2 \mathcal B+i\bits(\eta))$. In \eqref{eq:words} the dyadic factors need
just the largest power-of-two denominator. For the other factors one common
denominator is the square of the product of the coefficient denominators for all
letters in the word. Its bit length is $O(t\mathcal B)$. This proves the claimed bound,
which is preserved up to an absolute factor by the unit normalization.
For fixed $d$ and fixed tolerance it is $O((\log N)^2)$ even when $t$ grows.

Together with the decoder in~\eqref{eq:count}, this proves
Theorem~\ref{thm:strip}.\hfill$\square$

\subsection{From constraints to a constant gap}\label{sec:basegap}

\begin{corollary}\label{strip:consistency}
Suppose a binary system on an ordered variable set has $M$ tests
partitioned into $k\ge1$ increasing matchings. Let $q$ be the
alphabet size and $F$ the largest number of simultaneously
satisfiable tests. For fixed $k,q$ one can construct in polynomial
time an integer $b$ and a unit representation on $2b+n_H$
segments of clique number $b+F$, with
\[
              d_H=4k^2q^4,\qquad n_H\le q^2M,\qquad b\le 8d_Hq^2M.
\]
The construction also gives the ordered graph for
Theorem~\ref{thm:strip} when $n_H>0$.
\end{corollary}
\begin{proof}
Make a graph $H$ with one vertex for each test and each allowed
ordered pair of labels for that test. Omit any pair that assigns
two different labels to a repeated variable. Join two vertices
if the local assignments disagree on a shared variable. Distinct
vertices of one test are adjacent. An independent set specifies a
consistent partial assignment satisfying the corresponding tests.
Conversely, a full assignment gives one compatible vertex for
each satisfied test. Hence $\alpha(H)=F$.

Order the vertices first by matching class, then by test order in
that class and then by label pair. Orient each conflict forward in
this order and choose a shared variable witnessing the conflict.
Record at each end the class, label pair and position of that
variable in the test. For fixed records at both ends the edges form
an increasing matching. In fact, on either side, the variable in the
recorded position increases strictly along the distinct endpoints.
It determines its test uniquely in that class and the recorded label
pair then determines the vertex. Thus the two endpoints are matched
in the same order by the witness variable. There are at most
$(2kq^2)^2=d_H$ choices of record pairs.

Writing $n_H=|V(H)|$ and $m_H=|E(H)|$, we have $n_H\le q^2 M$
and $m_H\le d_H n_H$. For $n_H=0$ take the empty family and $b=0$.
Otherwise apply Theorem~\ref{thm:strip} with $d_H$ matchings,
padding with empty classes. The result follows on setting
$b=2d_H n_H+6m_H$.
\end{proof}

\subsubsection{The promise gap}

\begin{proposition}[Constant gap]\label{prop:basegap}
There exist absolute constants $\delta,c>0$ for which the following
promise problem is NP-hard. Given a graph $G$ of order $N_0\ge2$
from Theorem~\ref{thm:strip} and an integer $T\ge cN_0$, distinguish
\[
                 \omega(G)=T\qquad\text{from}\qquad
                 \omega(G)\le (1-\delta)T .
\]
The reduction supplies the ordered graph underlying $G$ and can
output a unit representation with any fixed positive endpoint
tolerance as in Theorem~\ref{thm:hard}.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{thm:ordered} to a circuit for satisfiability,
padding the partition with empty classes to obtain $k_*$ matchings.
Add an always-accepting repeated-variable test on a fresh variable
in its own matching, ensuring a nonempty consistency graph. Set
$q=q_*$, $k_0=k_*+1$ and $\delta_0=\min\{1,\delta_*\}/2$.
The old error is at most twice the new error. Thus error
below $\delta_0$ suffices for decoding after the addition. Write $M$ for the new test count and put
\[
                d_H=4k_0^2q^4,\qquad C_H=8d_Hq^2 .
\]
Corollary~\ref{strip:consistency} gives $N_0=2b+n_H$ and clique
number $b+F$ with $b\le C_H M$. Take
\[
      T=b+M,\qquad \delta=\frac{\delta_0}{C_H+1},\qquad
      c=\frac{1}{2C_H+q^2}.
\]
A satisfying input gives $F=M$. On a negative instance
$F\le(1-\delta_0)M$, since a better assignment would decode to a
witness. Hence $\omega(G)\le T-\delta_0M\le(1-\delta)T$. Finally
$N_0\le(2C_H+q^2)M$ gives the threshold bound.
\end{proof}

\subsubsection{Amplifying the constant gap}

The three bounds follow by taking different powers of the graph
in Proposition~\ref{prop:basegap}. For the last bound we use the
following consequence of $\NP\not\subseteq\SUBEXP$. For some
rational $0<\beta<1$, 3-SAT on $s$ variables and input length $L$
has no deterministic $2^{O(s^\beta)}L^{O(1)}$-time algorithm.
Indeed, otherwise for any language in $\NP$ with a reduction of
size $n^D$ and any $a>0$, choosing $\beta<a/D$ would give a
$2^{n^a}$ time bound.

\begin{proof}[Proof of Theorem~\ref{thm:hard}]
Use the base instance $G,T,\delta$ from
Proposition~\ref{prop:basegap}. Theorem~\ref{thm:strip} gives a
represented graph on $N=N_0^t$ vertices with the promise
\[
   \omega(G^{\circ t})=T^t
     \qquad\text{or}\qquad
   \omega(G^{\circ t})\le (1-\delta)^t T^t.
\]
Put $\lambda=\log(1/(1-\delta))>0$. If the algorithm's factor is
strictly below $2^{\lambda t}$, compare the answer to the rational
threshold $(1-\delta)^tT^t$. For fixed $C>1$ choose a constant $t$
with $\lambda t>\log C$. This is a polynomial reduction.

For 3-SAT on $s$ variables, deleting duplicate clauses gives
$N_0\le s^A$ for an absolute $A$ and all large $s$. Put
$\ell=\lceil\log s\rceil$. For a fixed endpoint tolerance,
Theorem~\ref{thm:strip} bounds the input length $L'$ of the clique
instance by $N^{O(1)}$, including all coordinates. The changes
of representation below preserve this bound.

For $0<\gamma<1$ take $t=\ell^a$ with $a$ a positive integer
satisfying $(a+1)(1-\gamma)<a$. Then $\log N\le A\ell^{a+1}$,
so $(\log N)^{1-\gamma}=o(\lambda t)$. A
$2^{(\log N)^{1-\gamma}}$-approximation in time
$2^{O((\log L')^D)}$ for fixed $D\ge1$ would decide 3-SAT in
time $2^{O(\ell^{(a+1)D})}L^{O(1)}$, giving
$\mathrm{NP}\subseteq\mathrm{QP}$.

For the third bound take $\beta$ as above and
$t=\lceil s^{\beta/2}\rceil$. Since $N_0\ge2$, we have
$\log N\le At\ell$ and $\log\log N\ge\log t\ge(\beta/2)\log s$.
Thus $c_0=\lambda\beta/(16A)$ gives
$c_0\log N/\log\log N<\lambda t/2$ for all large $s$.
The reduction and the proposed polynomial-time approximation
would decide 3-SAT in time
$2^{O(s^{\beta/2}\log s)}L^{O(1)}=2^{o(s^\beta)}L^{O(1)}$,
contradicting the choice of $\beta$.

For the fixed number of matchings $d_H$, the coordinate
bound of Theorem~\ref{thm:strip} is $O((\log N)^2)$, or
$O_C(\log N)$ for constant $t$. The vertical line of abscissa
$1/2$ meets every segment in its relative interior.

Finally, for each segment $[a,b]$ let $d=b-a$ and let $e$ be
$d$ rotated through a right angle. Replace $[a,b]$ by the triangle
with vertices $a-\tau d\pm\tau e,b+\tau d$, or by the rectangle
with vertices $a-\tau d\pm\tau e,b+\tau d\pm\tau e$.
Both contain the segment in their interiors and lie within $2\tau$
of it. Choose the same rational $\tau>0$ small enough to preserve
disjoint pairs and to keep each endpoint of a crossing pair outside
the other polygon. This is possible since crossings are proper.
The positive point-to-segment distances are at least
$2^{-\poly(L')}$, so repeated halving takes polynomial time.
Crossing pairs now have intersecting interiors and neither polygon
contains the other, so their boundaries also meet. The common
transversal still meets all interiors. Since $\|d\|=1$, the
triangles are congruent and isosceles, and the rectangles are
congruent.
\end{proof}

\section{Constant-gap ordered constraint systems}\label{sec:expansion}

We now prove Theorem~\ref{thm:ordered}. Routing puts the tests in a convenient order at the cost of
a logarithmic loss in the gap. We recover the gap by a sequence of
amplification rounds before imposing a linear order. The following
table records the loss at each step. Read it downwards for the
construction and upwards to decode an assignment of error $e$.
Each step preserves satisfiability.

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\hline
Construction & Number of variables & Decoded error\\
\hline
Routing (\S\ref{sec:routing}) & $nS$, $S=O(\log n)$ & $\le 4(\Delta+1)dS e$\\
One round (\S\ref{sec:amp}) & At most $C$ times the old size & $\le e/2$ if $e<\kappa$\\
Ordering (\S\ref{sec:monotone}) & $2^{O_B(k\log^2(k+1))}|X|$ & $\le C_{\rm ord} e$\\
\hline
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:ordered} from the three constructions]
Section~\ref{sec:routing} first constructs a system of incidence
degree at most $\Delta$ in which error below $\zeta$ suffices
for witness recovery. Both $\Delta$ and $\zeta>0$ are absolute
constants. With $n$ variables after padding, routing gives $nS$
variables on a product of groups. The tests use a list of $d$
permutations, with $d$ constant. Each permutation acts by left
multiplication in each coordinate, with the multiplier determined
by the preceding coordinates. This restriction will survive all
the amplification rounds.

Let $\kappa>0$ be the absolute threshold in~\eqref{ord:round}.
Choose the least integer $R\ge0$ for which
\[
                   4(\Delta+1)dS\kappa\,2^{-R}\le\zeta .
\]
Thus $R=O(1+\log\log n)$. Run the construction of
Section~\ref{sec:amp} for $R$ rounds. Any assignment of error
below $\kappa$ can now be decoded, one round at a time, to a
routed assignment of error below $\kappa 2^{-R}$. Undoing
the routing gives error below $\zeta$.

The amplified space $X$ has at most $nSC^R$ elements for an
absolute constant $C$. Its final coordinate is $\mathbb Z_n$.
The initial $O(1+\log\log n)$ group coordinates preceding this
one grow in number by two per round. Hence there are still only
$k=O(1+\log\log n)$ such coordinates, all of order at most an
absolute constant $B$. By Lemma~\ref{ord:convert}, ordering
multiplies the size by $2^{O_B(k\log^2(k+1))}=n^{o(1)}$.
More explicitly, the number of ordered variables is bounded by
\[
 n(\log(2n))^{O(1)}
 2^{O_B((1+\log\log(4n))(\log(2+\log\log(4n)))^2)}
 =n^{1+o(1)},
\]
where $n$ counts the padded variables in the initial
bounded-degree system.
The alphabet size stays $q_*=q$ and the number of matchings is
$k_*=a+d+1$, where $a,h$ are the expander constants of that lemma.
The decoding loss is
\[
              C_{\rm ord}=\frac{1000}{729}k_*(1+2(d+1)/h).
\]
Take any positive rational $\delta_*\le\kappa/C_{\rm ord}$.
An assignment of error below $\delta_*$ gives an amplified
assignment of error below $\kappa$ and hence a witness. All
constructions and decoding steps are deterministic and polynomial
in the explicit sizes, which are polynomial in the circuit size.
\end{proof}

We develop the ingredients in the order in which their proofs
depend on one another. The first two subsections provide the
expanding permutations and the means of reducing the number of
test types used in a round. The last three give the round itself,
the initial routed system and the final order.

\subsection{Expanding permutations on products of groups}

On an ordered product $X=G_1\times\cdots\times G_k$ of finite groups
call a map $F$ triangular if
\[
              F(x)_i=a_i(x_1,\ldots,x_{i-1})x_i
              \qquad (1\le i\le k).
\]
The multiplier acts on the left. Such maps are permutations. One
recovers the input in order, so the inverse is triangular too.
Composition preserves the form since the first $i-1$ outputs depend
only on the first $i-1$ inputs. In cyclic groups we use additive notation
and call these maps controlled cyclic shifts. Write $[m]=\{1,\ldots,m\}$
and identify $\mathbb Z_m$ with $[m]_0=\{0,\ldots,m-1\}$.

A list of permutations $F_1,\ldots,F_d$ on a finite nonempty
set $X$ specifies a directed multigraph with arcs $(x,F_j(x))$.
In a test system, the relation to be checked may depend on both
$x$ and $j$. All arcs are counted with multiplicity, including loops.
Use the uniform probability measure on each finite space. Write
$Tf=d^{-1}\sum_j f\circ F_j$ and denote the operator norm of $T$
on the mean-zero subspace of $L^2(X)$ by $\lambda(T)$, with the
value zero on a singleton. The operator need not be self-adjoint.

\subsubsection{Expanding lists of controlled cyclic shifts}

\begin{lemma}[Expanding translations]\label{ord:translations}
For $p(m)=\lceil\log_2(2m)\rceil$ and $s\ge 2048p(m)$ one can
deterministically construct $s$ translations of $\mathbb Z_m$
whose average has mean-zero norm at most $1/16$, in time polynomial
in $m+s$.
\end{lemma}
\begin{proof}
The assertion is immediate for $m=1$. For larger $m$ put $p=p(m)$
and consider independent uniform residues $a_1,\ldots,a_s$. For a
character $\chi$ write $Z_\chi=\sum_i\chi(a_i)$. The characters
are an orthonormal eigenbasis with eigenvalues $Z_\chi/s$.
It suffices to achieve
\[
                \Phi=\sum_{\chi\ne 1}|Z_\chi|^{2p}<(s/16)^{2p}.
\]
For $\chi\ne1$, every term in the expansion of
$Z_\chi^p\overline{Z_\chi}^{\,p}$ containing an index exactly once
has expectation zero. The other terms use at most $p$ indices and
have modulus one. If there are $l$ distinct indices, choose their
first positions, label these in at most $s^l$ ways and fill the rest
from at most $p$ indices. Hence
\[
 \mathbb E|Z_\chi|^{2p}\le
 \sum_{l=1}^p\binom{2p}{l}s^l p^{2p-l}\le 4^p(sp)^p,\qquad
 \frac{\mathbb E\Phi}{(s/16)^{2p}}\le m(1024p/s)^p\le 1/2.
\]

To compute conditional expectations exactly, work in
$\mathbb Q[z]/(z^m-1)$. For a processed prefix write
$U=\sum z^{a_i}$ and $V=\sum z^{-a_i}$ over its positions.
Initialize $M_{uv}=U^uV^v$ for $0\le u,v\le p$ on the fixed
prefix. For each further random position update these moments
simultaneously by
\[
 M'_{uv}=\sum_{i=0}^u\sum_{j=0}^v
  \binom ui\binom vj M_{ij}\,
  \frac1m\sum_{a=0}^{m-1}z^{a(u-i-v+j)} .
\]
This is the binomial expansion after adding a fresh residue.
Character orthogonality makes the desired conditional expectation
$m$ times the constant coefficient of the final $M_{pp}$ minus
$s^{2p}$, the trivial character's contribution. After $t$ random
positions denominators divide $m^t$ and the sum of nonnegative
coefficients of each entry is at most $s^{2p}$. Thus the arithmetic
takes polynomial time. At each fixed position try all residues and
minimize the conditional expectation.
\end{proof}

\begin{lemma}[Two steps on the seed]\label{ord:zig}
Let $B$ average $b$ permutations on a seed space $Z$, with
$\lambda(B)\le\eta$. Let $G$ average a list of permutations $G_z$
on $X$ indexed by $z\in Z$, with $\lambda(G)\le\rho$. On $Z\times X$
first apply one seed permutation, then apply the permutation of $X$
indexed by the updated seed, then apply a second seed permutation.
The uniform list of these $b^2$ maps has mean-zero norm at most
$\rho+2\eta$. For triangular input lists the output list is triangular
with the seed coordinates first.
\end{lemma}
\begin{proof}
Extend $B$ to act on the seed alone, let $\Pi$ average over that
coordinate and let $R$ be pullback by $(z,x)\mapsto(z,G_z(x))$.
Applying the hypothesis at each $x$ gives $\|B-\Pi\|\le\eta$.
Since $R$ is an isometry and $B,\Pi$ are contractions,
\[
 \|BRB-\Pi R\Pi\|\le
 \|(B-\Pi)RB\|+\|\Pi R(B-\Pi)\|\le2\eta .
\]
On a mean-zero function $f$, the function $\Pi f$ has mean zero
on $X$ and $\Pi R\Pi f=G(\Pi f)$ under this identification.
The middle step may use the entire seed, which proves triangularity.
\end{proof}

\begin{proposition}[Expanding controlled shifts]\label{ord:shifts}
Put $r=2^{18}$, $D=r^2$ and $Q=D^2$. On $Z_k=(\mathbb Z_Q)^k$
there is a list of $D$ controlled cyclic shifts of mean-zero norm
at most $1/6$ for every $k\ge0$. If $Q^k\ge2048p(n)$, the space
$Z_k\times\mathbb Z_n$ in this order has a list of $Q$ controlled
cyclic shifts of mean-zero norm at most $1/2$. Both lists can be
constructed deterministically in time polynomial in the size of
the corresponding space.
\end{proposition}
\begin{proof}
As $p(Q)=73$ and $r\ge2048\cdot73$, apply
Lemma~\ref{ord:translations} once to obtain $r$ translations
of $\mathbb Z_Q$ with norm at most $1/16$ on mean-zero functions.
Start with $D$ identities on the singleton $Z_0$. Given the list
on $Z_j$ with average $T_j$, index its $D^2=Q$ two-step
compositions by $\mathbb Z_Q$. Their average $T_j^2$ has
mean-zero norm at most $1/36$. Use Lemma~\ref{ord:zig} with
the fixed list of $r$ translations on the new leading coordinate.
This gives $D$ maps on $Z_{j+1}$ with bound $1/36+2/16<1/6$.

For the final coordinate take $Q^k$ translations on $\mathbb Z_n$
from Lemma~\ref{ord:translations}, indexed by $Z_k$. Apply
Lemma~\ref{ord:zig} with the list of $D$ maps on $Z_k$ to obtain
$Q$ maps with bound $1/16+2/6<1/2$. All lists can be tabulated
explicitly, with at most $1+\log_Q|Z_k|$ recursive stages.
\end{proof}

Number seed positions by $\sum_{i=1}^k z_iQ^{i-1}$. The cyclic
successor is triangular. It adds one to digit $i$ exactly when
all preceding digits equal $Q-1$.

\subsection{Encoding arbitrary permutations by left multiplication}

The walk test in Section~\ref{sec:amp} produces a large number of test
types. We need to reduce their number to an absolute constant
without losing a fraction that depends on the number of types.
Write $S_A$ for the symmetric group on $[A]$.

\begin{lemma}[Reducing the number of test types]\label{ord:lift}
There are absolute constants $B_s\ge1$ and $c_s>0$ with the
following property. A test on $[A]\times X$ samples $(i,x)$
uniformly and an independent index $j$ from a finite rational
distribution. Its second position is
\[
                     \bigl(\pi_j(i),F_{j,i}(x)\bigr),
\]
where $\pi_j\in S_A$ and $F_{j,i}$ is triangular on a product of
groups $X$. The predicate may depend on $j,i,x$. For any $M\ge A$
such that $M!$ is divisible by a common denominator of the
distribution, there is a system on $S_M\times S_A\times X$
with the same alphabet and a uniform list of $B_s$ triangular
permutations. Satisfiability is preserved. From an assignment
of error $\eta$ one can decode an assignment of error at most
$\eta/c_s$ for the original distribution. Construction and decoding
take polynomial time in the explicit input and output sizes.
\end{lemma}

Represent $i$ by any $g$ in the fiber $X_i=\{g\in S_A:g(1)=i\}$.
Left multiplication by $\pi_j$ implements the required change of $i$.
To enforce consistency in a fiber we first analyze a random
permutation shared among all fibers. Let $\theta$ be uniform
in $S_A$. For $A\ge3$ set $m=\max\{2,\lfloor A/2\rfloor\}$ and
$U=\{\theta(1),\ldots,\theta(m)\}$. Let $\tau$ map the $j$th
smallest element of $U$ to $\theta(j)$ for $1\le j\le m$, fixing
the complement. Conditional on the uniform $m$-subset $U$, this
is a uniform permutation supported on $U$. For $A\le2$ take
$U=\varnothing$ and $\tau$ the identity.

\begin{lemma}[Variance within a fiber]\label{ord:fiber}
Let $f$ be a Euclidean vector-valued function on $X_i$ and let
$g$ be uniform in $X_i$ independently of $\theta$. Put
\[
 \mathcal E_i(f)=\tfrac12\mathbb E_{\theta,g}
     \bigl[\mathbf1_{i\notin U}\|f(\tau g)-f(g)\|^2\bigr],
\]
where the integrand is zero when $i\in U$. Then
$\mathbb E_g\|f(g)-\mathbb E_g f(g)\|^2\le80\mathcal E_i(f)$.
\end{lemma}
\begin{proof}
For $A\le2$ the fiber is a singleton. Otherwise for distinct
$y,z\in[A]\setminus\{i\}$,
\[
 \Pr[i\notin U,\ y,z\in U]=
       \frac{(A-m)m(m-1)}{A(A-1)(A-2)}\ge\frac1{10}.
\]
The expression is $1/3$ for $A=3$, $r/(4(2r-1))$ for
$A=2r\ge4$ and $(r^2-1)/(2(4r^2-1))$ for $A=2r+1\ge5$.

Write $T_hf(g)=f(h^{-1}g)$ for $h$ fixing $i$. If $i\notin U$,
averaging $T_h$ over permutations supported on $U$ gives the
orthogonal projection $P_U$ onto their invariant subspace. Thus
$\mathcal E_i(f)=\mathbb E_U[\mathbf1_{i\notin U}\|f-P_U f\|_2^2]$.
Choose any matching $L$ on $[A]\setminus\{i\}$, identifying
edges with transpositions. The $T_e$, $e\in L$, are commuting
self-adjoint involutions. Decompose $f=\sum_{J\subseteq L}f_J$
orthogonally by their simultaneous eigenvalues, using eigenvalue
$-1$ on precisely the edges in $J$. The range of $P_U$ is fixed
by every $T_e$ with $e\subseteq U$. Hence, when $i\notin U$,
\[
           \|f-P_U f\|_2^2\ge
              \sum_{\substack{J\subseteq L\\
                           \exists e\in J\,:\,e\subseteq U}}
                      \|f_J\|_2^2 .
\]
Choosing one edge of every nonempty $J$ and using the probability
bound yields $\sum_{J\ne\varnothing}\|f_J\|_2^2\le10\mathcal E_i(f)$.
For the product $h$ of the matching's transpositions we obtain
$\|f-T_hf\|_2^2\le40\mathcal E_i(f)$.

Every permutation fixing $i$ is a product of two such involutions.
On each cycle the shift by one is the composition of the reflections
$j\mapsto-j$ and $j\mapsto1-j$, with indices taken modulo its length.
By the triangle inequality and unitarity,
$\|f-T_h f\|_2^2\le160\mathcal E_i(f)$ for every $h$ fixing $i$.
Averaging over this group gives twice the variance on the left,
since the group acts transitively on $X_i$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ord:lift}]
Kassabov's expanders~\cite{kass} give bounded generating sets
for the symmetric groups with a uniform spectral gap. One may
also pass from the alternating group to the symmetric group by
adjoining a transposition. Indeed the old gap controls the
variance within the two cosets, and the new edges form a perfect
matching between them, controlling the squared difference of their
means by Jensen's inequality. By the spectral
gap inequality for bounded-degree expanders, there are absolute
$b\ge1$ and $\gamma>0$ and lists $D_M$ of $b$ elements of $S_M$
such that
\begin{equation}\label{ord:gap}
 \tfrac12\mathbb E_{\sigma,s}\|H(s\sigma)-H(\sigma)\|^2
          \ge\gamma\mathbb E_\sigma\|H(\sigma)-\mathbb E_\sigma H\|^2 .
\end{equation}
Here $\sigma$ and $s$ are independently uniform in $S_M$ and
$D_M$, respectively. Sum the scalar inequality over coordinates
to obtain the vector version. Pad bounded lists by identities,
decreasing $\gamma$ by an absolute factor if necessary. For a
fixed rational lower bound on $\gamma$ one could even enumerate
$b$-tuples and check the associated Laplacian inequality by
exact positive semidefiniteness tests. This costs $(M!)^{O(b)}$
time, polynomial in the explicit output size.

Use a table $j(\sigma)$ assigning the required proportions of
the $M!$ seeds to the respective indices. Take the relative
order of $\sigma(1),\ldots,\sigma(A)$ as $\theta$, and compute
$U_\sigma,\tau_\sigma$ as above. This $\theta$ is uniform and
need not be independent of $j(\sigma)$. At $(\sigma,g,x)$ put
$i=g(1)$ and $j=j(\sigma)$. Use $B_s=b+2$ tests.
\begin{enumerate}
\item For each $s\in D_M$ require equality with $(s\sigma,g,x)$.
\item Compare with $(\sigma,\tau_\sigma g,x)$, requiring equality
if $i\notin U_\sigma$ and accepting unconditionally otherwise.
\item Apply the input predicate for $(j,i,x)$ using the second
position $(\sigma,\pi_j g,F_{j,i}(x))$.
\end{enumerate}
The second map uses $\tau_\sigma$ even when the test accepts
unconditionally. The third multiplier on $g$ depends just on
$\sigma$, and both $j,i$ are available before reading $X$.
All maps are triangular. Copying an answer at $(i,x)$ to all its
representatives preserves satisfiability.

Let $e_0,e_1,e_2$ be the three conditional errors in order, so
$be_0+e_1+e_2=B_s\eta$. At fixed $i,x$ represent answers by
coordinate unit vectors $H(\sigma,g)$ on $S_M\times X_i$. Write
$f(g)=\mathbb E_\sigma H(\sigma,g)$ and $R=H-f$. Denote the
conditional errors at $i,x$ by $e_j(i,x)$. By~\eqref{ord:gap},
$\|R\|_2^2\le e_0(i,x)/\gamma$. On the seeds with $i\notin U_\sigma$
the map $g\mapsto\tau_\sigma g$ permutes $X_i$. Bounding the
squared difference of $f=H-R$ by twice the sum of the two squared
differences gives
\[
 \mathcal E_i(f)\le 2e_1(i,x)+4\|R\|_2^2 .
\]
Variance decomposition and Lemma~\ref{ord:fiber} yield
\[
 \|H-\mathbb EH\|_2^2\le\|R\|_2^2+80\mathcal E_i(f)
            \le(321/\gamma)e_0(i,x)+160 e_1(i,x).
\]
For frequencies $p_a$ of the answers, the variance is
$1-\sum_a p_a^2\ge1-\max_a p_a$. Replacing each fiber at fixed
$x$ by a most frequent symbol therefore changes at most a fraction
$\rho=(321/\gamma)e_0+160e_1$ of all entries. Since the last
test is a permutation, its error increases by at most $2\rho$.
After rounding, that error is exactly the original error of the
decoded assignment, since $g(1)$ is uniform independently of the
seed. Thus we may take
\[
              c_s=\bigl[B_s(1+2(321/\gamma+160))\bigr]^{-1}.
\]
All operations use the explicit finite tables.
\end{proof}

\subsection{Amplifying a system of triangular permutations}\label{sec:amp}

\subsubsection{A test based on a walk}

\begin{lemma}[Amplification by walks]\label{ord:walk}
Suppose a binary system on $X$ has alphabet size $q$ and a uniform
list of $d$ triangular permutations with mean-zero norm at most
$3/4$. For any fixed integer $t\ge1$ there is a satisfiability-preserving
system on $X$ with a uniform list of triangular permutations, whose
alphabet size and list length are bounded in terms of $q,d,t$.
An assignment of error $e$ decodes to one of error $u$ in the
original system with
\[
                  e\ge\frac{1}{400q^4}\min\{tu,1\}.
\]
Construction and decoding take polynomial time for fixed $q,d,t$.
\end{lemma}
\begin{proof}
Adjoin inverse maps with reversed predicates. For $F^{-1}$ at
$F(x)$ the test uses the predicate of $F$ at $x$ with arguments
reversed. This preserves every assignment's error. The transition
operator $T$ of the new list is the self-adjoint part of the old
operator and has the same norm bound on mean-zero functions.

Put $L=2t+1$. Take a uniform start, a uniform length
$\ell\in[L]$ and a walk of that length with independent uniform
indices of the symmetrized list. Taking $L$ indices and ignoring
the unused suffix gives a uniform list of compositions, all
triangular. The new answer at a vertex assigns labels to all
vertices in its radius-$L$ ball. Order the vertices by first
occurrence when enumerating words of length at most $L$ and pad
the answer to a fixed length. Both endpoint answers of the walk
cover all visited vertices. Require agreement on those vertices
and satisfaction of every traversed test under the common labels.
A satisfying assignment gives consistent answers.

To decode at $v$, walk from $v$ for a uniform number of steps
in $\{0,\ldots,t\}$. Use a most frequent prediction $a(v)$ for
$v$ by the terminal answer. Its probability is at least $1/q$.
The same distribution is obtained on a reverse walk. All
probabilities can be computed by enumeration.

Write $u$ for the error of $a$. In a test walk let $Z$ count
traversed tests violated by $a$. Let $Y$ count those among them
for which the initial answer predicts $a$ at the tail of the step
and the terminal answer predicts $a$ at its head. Then $Y>0$
forces rejection. Fix $0\le i,j\le t$ and consider the step with
$i$ predecessors and $j$ successors in a walk of length $i+j+1$.
Its labeled edge is uniform by stationarity. Conditional on that
edge the past and future are independent reverse and forward walks.
Let $p_i(v)$ be the probability that after $i$ steps from $v$
the terminal answer predicts $a(v)$ at $v$. The sum of these
probabilities over $0\le i\le t$ is at least $(t+1)/q$ for
every $v$. Each $(i,j)$ specifies a distinct length and step,
and the length has probability $1/L$. Thus, with the expectation
over a uniform labeled edge $(v,w)$ and $I$ the indicator that
$a$ violates its test,
\[
 \mathbb E Y\ge\frac1L\,\mathbb E\left[
 I\left(\sum_{i=0}^t p_i(v)\right)\left(\sum_{j=0}^t p_j(w)\right)
 \right]\ge\frac{(t+1)^2u}{Lq^2}\ge\frac{tu}{2q^2}.
\]

Let $f,g$ be the respective fractions of violated outgoing and
incoming tests at a vertex. Both have mean $u$ and centered
squared norm at most $u$. Two steps at distance $r\ge1$ are
both violated with probability
$\langle g,T^{r-1}f\rangle\le u^2+u(3/4)^{r-1}$.
Extend a walk to length $L$ to upper bound its second moment.
Summing over the diagonal terms and the two orders of each
pair gives
\[
          \mathbb E Z^2\le9Lu+L^2u^2\le27tu+9t^2u^2.
\]
For $u>0$, Cauchy--Schwarz and $Y\le Z$ give
\[
 e\ge\Pr[Y>0]\ge\frac{(\mathbb E Y)^2}{\mathbb E Z^2}
 \ge \frac{tu}{4q^4(27+9tu)}
 \ge \frac{\min\{tu,1\}}{144q^4}.
\]
The case $u=0$ is immediate.
\end{proof}

\subsubsection{Reducing the alphabet}

We use Dinur's assignment tester~\cite{dinur}, with the correction
to the assignment-tester amplification proof by Goldreich and
Meir~\cite{gm}. Given a Boolean
circuit, the deterministic polynomial-time construction produces
binary constraints over a fixed alphabet $\Sigma_0$, with the input
bits as designated variables and possibly other proof variables.
Any accepting input extends to a satisfying assignment. For any
assignment, the error is at least an absolute $\rho>0$ times
the relative Hamming distance of its input string to the set of
accepting inputs. Both circuits to which we apply this theorem
have a nonempty accepting set. On bit variables project answers
to bits by a fixed surjection in every predicate.

\begin{lemma}[Alphabet reduction]\label{ord:alphabet}
Let a system on $X$ with finite nonempty alphabet $\Lambda$ use
a uniform list of $J$ triangular permutations $H_w$. There is a
satisfiability-preserving system of the input form of
Lemma~\ref{ord:lift} over $\Sigma_0$, with $A$ and the common
denominator bounded solely in terms of $J,|\Lambda|$.
From an assignment of error $e$ one can recover an assignment
of error at most $C_0 e$ in the given system for an absolute $C_0$.
The construction and decoding take polynomial time for fixed
$J,|\Lambda|$.
\end{lemma}
\begin{proof}
First use a weighted system. Its variables are $(s,x)$ with a
fixed set of roles $s$ at each $x$. Each test type selects two
roles $s,s'$ and a triangular map $F$, comparing $(s,x)$ with
$(s',F(x))$ for uniform $x$. Type probabilities are independent
of $x$, but predicates may depend on $x$.

Use binary codes for symbols and for relations on $\Lambda$,
of a common length $l$ and relative distance at least $1/2$.
For example, take truth tables of distinct linear functions on
a sufficiently large Boolean cube, separately for the two codes.
Construct one circuit accepting exactly encodings of triples
$(a,b,R)$ with $(a,b)\in R$. Use the assignment tester on this
single circuit. Thus the roles and the tested pairs can be the
same even when all input predicates differ.

At each $x$ store a master string $C_x$ of $l$ bits. For each
$w$ store there a separate tester instance with input strings
$U,V,W$ and its own proof variables. Choose uniform $x,w$ and
use each of the following tests with probability $1/4$.
\begin{enumerate}
\item Check a uniform tester constraint in that instance.
\item Check a uniform bit of $W$ against the corresponding
bit of the code for the prescribed relation $R_{x,w}$ by a
repeated-variable test.
\item Compare a uniform bit of $U$ with the corresponding bit of $C_x$.
\item Compare a uniform bit of $V$ with the corresponding bit of
$C_{H_w(x)}$.
\end{enumerate}
The first three types use the identity and the last uses $H_w$.
Encoding a satisfying assignment gives completeness.

Decode each master string to a nearest symbol. For fixed $x,w$
let $e_1,\ldots,e_4$ denote the conditional errors of the four tests.
If $e_1<\rho/48$, some accepting triple differs from the three
strings in fewer than $l/16$ places altogether. If also
$e_2,e_3,e_4<1/16$, its relation code is within $l/8$ of the
prescribed one, and its two symbol codes are within $l/8$ of the
respective master strings. By code distance the prescribed relation
and both decoded symbols agree with that triple. Thus for weighted
error $e'$ the decoded error is at most
$4e'/\min\{\rho/48,1/16\}$.

To make the starting position uniform, clear denominators to obtain
$P$ equally likely test types, including repetitions. Give each of
the $2P$ endpoint occurrences its own position in $[A]$ with
$A=2P$, recording its role. For uniform starting position and
uniform $x$ use the following mixture.
\begin{itemize}
\item With probability $1/2$, swap each type's two positions
simultaneously, applying $F$ from its first position and $F^{-1}$
from its second. On a reverse test use the original predicate at
$F^{-1}(x)$ with its arguments reversed.
\item With probability $1/2$, independently permute the positions
of each role uniformly, keeping $x$ fixed. Require equality.
\end{itemize}
The input requirements of Lemma~\ref{ord:lift} now hold. All role
counts, type multiplicities and denominators are bounded by functions
of $J,|\Lambda|$ since the tester is fixed by the universal circuit.
A satisfying role assignment extends by copying. Conversely, at
fixed $x$ round each role to a most frequent answer. For frequencies
$p_a$, the fraction changed is $1-\max_a p_a\le1-\sum_a p_a^2$,
the conditional equality error. Let $e_{\rm sw},e_{\rm eq}$ be
the two mixture errors conditioned on the respective choices.
The swap test has uniform marginals, so the rounded weighted error
is at most $e_{\rm sw}+2e_{\rm eq}\le4e$. Unused roles are
arbitrary. We may take $C_0=16/\min\{\rho/48,1/16\}$.
\end{proof}

\subsubsection{Keeping degree and expansion fixed}

We maintain a separate auxiliary list of triangular permutations
of absolute length $D_*$ and mean-zero norm at most $1/2$. We
include copies of this list in the tests with predicates that
always accept.

\begin{lemma}[Maintaining expansion]\label{ord:aux}
One can fix $D_*$ in advance as a multiple of $Q$ in
Proposition~\ref{ord:shifts}. If $X$ has the auxiliary list, one
can choose $M$ in Lemma~\ref{ord:lift} so that $S_M\times S_A\times X$
has an auxiliary list of the same length and norm bound.
\end{lemma}
\begin{proof}
Symmetrize the lists in~\eqref{ord:gap}, give probability $1/2$
to the identity and take a constant power. The lazy symmetric
operator has nonnegative spectrum and its second eigenvalue is
bounded away from one. Thus on every symmetric group there is a
uniform list of $b_0$ left multiplications of mean-zero norm at
most $1/16$, with $b_0$ absolute. Taking the two lists on $S_M,S_A$
independently gives $b_0^2$ permutations on the product with the
same bound, by tensoring the constant and mean-zero subspaces.

Choose $D_*$ a common multiple of $b_0^4$ and $Q$. Require also
that $D_*^2$ divide $M!$. Index the $D_*^2$ two-step compositions
of the old auxiliary list equally often by the seed $(\sigma,g)$
in $S_M\times S_A$. Their average has mean-zero norm at most
$1/4$. Lemma~\ref{ord:zig} gives $b_0^4$ triangular permutations
of mean-zero norm at most $1/4+2/16<1/2$. Repeat them equally
often to obtain $D_*$.
\end{proof}

Fix a common alphabet of size $q$ large enough to encode
$\Sigma_0^2$, using projections onto the required answers whenever
necessary. Choose $d_0\ge\max\{B_s,6\}$ a multiple of $D_*$.
Pad the ordinary tests to $d_0$ per start with always-accepting
identity maps. Add $d_0$ always-accepting auxiliary tests by uniform
repetition. The resulting list has length $d=2d_0$ and mean-zero
norm at most $(1+1/2)/2=3/4$. We use this rule initially and
after each round.

One round applies Lemmas~\ref{ord:walk}, \ref{ord:alphabet}
and~\ref{ord:lift}, followed by Lemma~\ref{ord:aux} and the
padding rule. For new error $e$ and decoded old error $u$,
\begin{equation}\label{ord:round}
     e\ge\kappa\min\{tu,1\},\qquad
     \kappa=\frac{B_s c_s}{2d_0 C_0\,400q^4}.
\end{equation}
Indeed the lifted tests have mass $B_s/(2d_0)$ after padding.
The order of choices is important. The constants $B_s,c_s$
in the permutation construction and $C_0$ in the alphabet
reduction are uniform in the input to those constructions.
The auxiliary list length $D_*$, the padded degree $2d_0$ and
the alphabet size $q$ can therefore all be fixed before choosing
the walk parameter $t$. Decrease $\kappa$ to a positive rational
if necessary and fix $t\ge2/\kappa$. Then $e<\kappa$ implies
$tu<1$ and hence $u\le e/2$.

The intermediate alphabets, type counts and denominators may
depend on $t$. They are now bounded by absolute constants, as are
$A$ and a sufficient $M$. Each round prepends two group coordinates
and multiplies the size of the space by at most a fixed constant.
The test predicates are tabulated explicitly after every round.
This keeps construction and decoding polynomial in the current
space size, independently of previous rounds.

\subsection{Routing a bounded-degree instance}\label{sec:routing}
\subsubsection{A bounded-degree instance with witness recovery}

Start from the verification circuit $C$ in Theorem~\ref{thm:ordered}
with $p\ge1$ witness bits, adding an unused bit if needed.
For witness recovery we apply the assignment tester to coded
inputs.

For $m=p+1$ let
$s$ be the least power of two at least $2m$. Regard the $m$ bits
as coefficients of a polynomial of degree below $m$ over $\mathbb F_s$.
Evaluate it at all $s$ field elements and encode each evaluation
by the truth table of its scalar product with all binary vectors
of length $\log_2 s$, using a binary basis. Distinct polynomials
differ on at least half the field, and distinct inner codewords
differ on half their positions. Thus the relative distance is
at least $1/4$. One can construct the field by enumerating binary
polynomials of degree $\log_2 s$ and testing irreducibility by
trial division in polynomial time in $s$.

The code corrects relative error below $1/32$. Nearest inner
decoding gives fewer than $s/8$ wrong symbols since each error
requires at least $s/4$ wrong bits. With $e=\lfloor s/8\rfloor$
and inner decodings $y_a$, solve the homogeneous linear equations
\[
 N(a)=E(a)y_a\quad(a\in\mathbb F_s),\qquad
 \deg E\le e,\qquad \deg N\le e+m-1
\]
for a nonzero solution. For a transmitted polynomial $P$, a locator
vanishing on the errors and its product with $P$ supply a solution.
Every solution satisfies $N=EP$ since they agree on at least
$s-e>e+m-1$ points. A nonzero solution thus has $E\ne0$.
Divide and check the quotient and message, reporting failure
if the required checks fail.

Construct a circuit with two strings of equal length. The first
must encode a flag and a witness by this code. The second must
repeat the flag throughout. Flag zero requires that $C$ accept the
witness, and flag one allows any witness. Decoding and re-encoding
give a polynomial-size circuit and the flag-one option ensures a
nonempty accepting set. Give equal mass to its assignment tester
and to a test pinning a uniform bit of the second string to zero.
Use repeated-variable tests for unary checks. Repeat each list
by the length of the other to get a polynomial number $m_0\ge1$
of equally weighted tests. A satisfying witness gives a satisfying
assignment. If the error is below $\min\{\rho/256,1/16\}$, the
pair of strings is within relative distance $1/128$ of an accepting
pair. The pinning error below $1/8$ excludes flag one for this pair.
The first string is within relative distance $1/64$ of the coded
message, so the decoder recovers a witness.

We use the discrete monotone expanders of Bourgain and
Yehudayoff~\cite{by} here and in Section~\ref{sec:monotone}.
For absolute constants $a\ge1$ and $h>0$, on any finite nonempty
ordered set $B$ one can construct $a$ strictly increasing partial
injections from $B$ to itself such that at least $h|S|$ arcs
leave each $S\subseteq B$ of size at most $|B|/2$. Indeed, identify
the sides of their bipartite expander by rank. Its neighborhood
bound $(1+h)|S|$ leaves at least $h|S|$ distinct neighbors outside
$S$. In the interval discretization join two cells only when the
image of the first overlaps the second in positive length. Omitting
endpoint contacts changes no measure in the neighborhood estimate
and rules out any reversal of order. Bounded derivatives above and
away from zero give bounded degree on both sides for each increasing
map. The noncrossing edges of that map can be split greedily into
a constant number of matchings to make both orders strict. The
construction is deterministic and polynomial in $|B|$.

Create distinct variables for all $2m_0$ endpoint occurrences.
For each old variable order its copies arbitrarily and add equality
tests along the expander arcs on its copies. If $W$ tests fail,
rounding all copies of each variable to a most frequent symbol
changes at most $W/h$ endpoints. Every other symbol class has
size at most half its fiber and all its outgoing arcs leaving
the class fail. The rounded assignment therefore violates at
most $(1+1/h)W$ old tests. Variables without occurrences can be
assigned arbitrarily. The new number $m_1$ of tests is between
$m_0$ and $(1+2a)m_0$, and the incidence degree is at most
$\Delta=1+2a$. Thus one can fix a positive rational
\[
  \zeta\le\frac{\min\{\rho/256,1/16\}}{(1+1/h)(1+2a)}
\]
so that error below $\zeta$ in this bounded-degree system suffices
to recover a witness. Completeness is preserved by copying.

\subsubsection{Routing the tests}

Let $n=2^b$ be the least power of two at least $2m_0$, padding
with isolated variables. Thus $n\le4m_1$ and $b\ge1$. Greedily
split the directed tests into at most $2\Delta+1$ classes having
distinct first endpoints and distinct second endpoints within each
class. Each test conflicts with at most $2\Delta$ others under
these requirements. Complete each partial bijection to a permutation
of the $n$ indices with trivial predicates on the added pairs.

Any such permutation can be routed in $2b-1$ stages. Each stage
pairs indices differing in a prescribed bit and each pair swaps
or retains its packets. To prove this, pair by the most significant
bit at both input and output. The bipartite multigraph of input
pairs and output pairs, with one edge per packet, is $2$-regular.
Color its even cycles alternately. The first and last switches
route each color through a separate half, and the two resulting
permutations are routed recursively in parallel on the lower bits.
For $b=1$ one switch suffices. The schedule of bit positions depends
only on $b$. At a stage for bit $i$, numbered from zero, a packet
moves by $0,+2^i$ or $-2^i$.

Use the space $Z_k\times\mathbb Z_n$ of
Proposition~\ref{ord:shifts}, with $k$ least such that
$S=Q^k\ge\max\{2048p(n),(2\Delta+1)2b\}$, where
$p(n)=\lceil\log_2(2n)\rceil$. Then $S=O(\log n)$ and
$k=O(1+\log\log n)$. Allocate a separate block of $2b$
consecutive seed positions to each permutation. Every variable
stores two symbols, a home symbol and a packet symbol. Use five
ordinary maps.
\begin{enumerate}
\item The identity checks equality of the two symbols at each
block start. At each block end it tests the predicate of the
arriving packet's known origin against the destination, using
the packet and home symbols respectively. Elsewhere it accepts.
\item The cyclic seed successor with unchanged index compares
the two home symbols for equality, except that it accepts
unconditionally on wraparound.
\item Three maps advance the seed and translate the index by
$0,+2^i,-2^i$ respectively at a stage for bit $i$. At each
nonfinal block position use the map followed by the scheduled
packet to compare packet symbols for equality. The other maps
accept. At unused positions and block ends choose $i=0$ and let
all three tests accept. If the two signed shifts coincide modulo
$n$, use only the indexed occurrence with the prescribed integer
sign for the packet comparison.
\end{enumerate}
All maps are triangular. The seed determines $i$, and only the
predicate needs to consult the current index to decide which
test to enforce. Apply the padding rule and use the auxiliary
list of Proposition~\ref{ord:shifts} repeated to length $D_*$.

Copying home symbols and routing packets preserves satisfiability.
Decode from the home symbols at seed position zero. With $W$
failures, at most $W$ indices have inconsistent home symbols, and
at most $\Delta W$ bounded-degree tests touch those indices.
Any other violated decoded test requires a failed initialization,
packet comparison or final check on its route. These occurrences
are disjoint for different packets, since every stage is a
permutation and different blocks are disjoint. With padded error
$e=W/(dnS)$ the decoded error is at most
\[
      \frac{(\Delta+1)W}{m_1}\le4(\Delta+1)dS e .
\]

The routed system now has exactly the form needed for
\eqref{ord:round}. Its last coordinate is $\mathbb Z_n$, and
the $k$ preceding coordinates have bounded order. Each application
of the round prepends two bounded coordinates and leaves the last
one in place.

\subsection{From group coordinates to increasing matchings}\label{sec:monotone}

We convert the triangular permutations in a single step, using
only a constant number of increasing matchings. There are two
obstacles. Left multiplication in a noncommutative group need
not preserve a chosen order, and even a cyclic translation can
wrap around. We encode group elements by words whose digits
can be shifted cyclically, then add periods to the digits to
turn the modular shifts into ordinary additions. Extra copies
indexed by a seed will allow a comparison to end at the same
word and period as an equality check.

\begin{lemma}[Ordering the product]\label{ord:convert}
Let $X=G_1\times\cdots\times G_k\times\mathbb Z_M$ with $k\ge1$,
$m_i=|G_i|\le B$ for a fixed integer $B\ge2$, and $M\ge1$ arbitrary.
Suppose a system uses a uniform list of $d\ge1$ triangular
permutations $F_j$ on $X$. Put
\[
 \ell=B\lceil\log_2(10kB)\rceil,\qquad K=k(\ell+1)+1,\qquad
 L=20K,\qquad r=200K^2.
\]
There is a satisfiability-preserving system on
\[
                  N=|X|(rL)^K\prod_{i=1}^k m_i^{\ell+1}
\]
ordered variables with the same alphabet. Its tests split into
$a+d+1$ increasing matchings, where $a,h$ are the monotone
expander constants. An assignment of error $e$ decodes to an
input assignment with error at most
\[
           \frac{1000}{729}(a+d+1)\bigl(1+2(d+1)/h\bigr)e .
\]
Construction and decoding take polynomial time in the explicit
input and output sizes, and
$\log(N/|X|)=O_B(k\log^2(k+1))$.
\end{lemma}

\begin{proof}
Write the input as $x=(x_1,\ldots,x_k,t)$. The first $k$
coordinates of $F_j(x)$ are $a_{j,i}(x_1,\ldots,x_{i-1})x_i$
and its final coordinate is
$(t+s_j(x_1,\ldots,x_k))\bmod M$. Use residues in $[M]_0$ for
the shifts. Also let $F_0$ be the identity with identity multipliers
and zero final shift.

To represent group elements by words, fix bijections
$\gamma_i:[m_i]_0\to G_i$ with $\gamma_i(0)=1_{G_i}$.
A word $U$ has $K$ digits. Its $i$th block contains a prefix digit
$p_i$ followed by a suffix $\eta_i$ of $\ell$ digits, all in
$[m_i]_0$. The last digit of the word is $t\in[M]_0$. Decode
block $i$ as
\[
           \gamma_i(p_i)\gamma_i(\eta_{i,1})\cdots
                         \gamma_i(\eta_{i,\ell}),
\]
keeping $t$ unchanged. Denote the decoding by $D$. For any tuple
$\eta$ of suffixes and any $x$ there is a unique word $U_\eta(x)$
with these suffixes and $D(U_\eta(x))=x$.

Within one block suppress the index $i$. To multiply the product
of the suffix on the left by a specified residual $R\in G$, read
the suffix in order. At input digit $v$ output $v'$ and update $R$
by
\[
          v'=(v+\gamma^{-1}(R))\bmod m,\qquad
          R_{\rm new}=\gamma(v')^{-1}R\gamma(v).
\]
The shift is fixed before reading $v$. Since
$\gamma(v')R_{\rm new}=R\gamma(v)$, the rule gives the required
product provided the final residual is the identity. At a zero
digit the new residual is always the identity, and all subsequent
digits are copied. Call $\eta$ good if each suffix has a zero.
The fraction of tuples that are not good is at most
\[
             \sum_{i=1}^k(1-1/m_i)^\ell\le k\exp(-\ell/B)
                                         \le1/10 .
\]
A good tuple works for every choice of starting residuals.

Put $\Sigma=\prod_i[m_i]_0$. To align the words at the two ends
of a test, we define a transformation $T_{j,\sigma}$ for each
$\sigma\in\Sigma$ and $0\le j\le d$.
In block $i$, with $x=D(U)$, take
\[
 p'_i=(p_i+\sigma_i)\bmod m_i,\qquad
 R_i=\gamma_i(p'_i)^{-1}a_{j,i}(x_1,\ldots,x_{i-1})\gamma_i(p_i).
\]
Use the correction rule on $\eta_i$ with initial residual $R_i$.
On the last digit use the shift $s_j$. All shifts are determined
by the seed and the preceding input digits. Thus $T_{j,\sigma}$
is a controlled cyclic shift of the $K$ digits. Use it for a test
only if all corrections succeed. On that domain
$D(T_{j,\sigma}(U))=F_j(D(U))$.

Fix a good $\eta$, a test $(x,j)$ and a seed $\sigma$.
Set $y=F_j(x)$, $U=U_\eta(x)$ and $V=U_\eta(y)$. Let $p_i,v_i$
be the respective prefix digits. The common suffix products
cancel on the right to give
$\gamma_i(v_i)=a_{j,i}(x_1,\ldots,x_{i-1})\gamma_i(p_i)$.
With $\sigma'_i=(p_i+\sigma_i-v_i)\bmod m_i$ the new prefixes
in $T_{j,\sigma}(U)$ and $T_{0,\sigma'}(V)$ coincide. The starting
residuals coincide by the same cancellation, so the corrections
are identical. The last digits also agree by definition of $y$.
Thus
\begin{equation}\label{ord:align}
                T_{j,\sigma}(U)=T_{0,\sigma'}(V).
\end{equation}
For fixed $\eta,x,j$ the map $\sigma\mapsto\sigma'$ is bijective.

We assign a period to each digit. Use variables $(\sigma,b,U,z)$ with seed
$(\sigma,b)\in\Sigma\times[L]_0^K$ and period vector
$z\in[r]_0^K$. If the $i$th digit of $U$ is $u_i$ of radix
$n_i$, order variables lexicographically by the seed first,
then by
\[
                    (n_1z_1+u_1,\ldots,n_Kz_K+u_K).
\]
There are $|X|\prod_i m_i^\ell$ words, giving the stated $N$.
Place the $a$ increasing expander matchings on the whole ordered
seed space at fixed $U,z$, with equality predicates. Use the
same matchings for every $U,z$, so each of the $a$ maps is
increasing in the full order as well.

For $0\le j\le d$ set $W=T_{j,\sigma}(U)$ and let
$c_j(U,\sigma)\in\{0,1\}^K$ be the vector of carries in these
cyclic additions, always using least nonnegative shifts.
Add a test from $(\sigma,b,U,z)$ to
\[
                  (\sigma,b,W,z+b+c_j(U,\sigma))
\]
when every correction succeeds and the target periods are in range.
Require equality for $j=0$. For $j\ge1$ check the input predicate
of $(D(U),j)$. This gives one increasing matching per $j$. In
fact each extended digit $n_i z_i+u_i$ increases by $n_i b_i$
plus the cyclic shift specified before reading $u_i$. For two
inputs with the same seed, the amounts added agree through the
first differing extended digit. This preserves strict order, also
on the restricted domain. Copying the answer at $D(U)$ to all
its representatives proves completeness.

Suppose $W_{\rm bad}$ output tests fail. At fixed $U,z$, replace
the answers over all seeds by a most frequent one $A(U,z)$.
Each other answer class has size at most half the seed space, so
the expander bound changes at most $W_{\rm bad}/h$ entries in
total. Each changed variable occurs in at most $2(d+1)$ tests
outside the seed expander by the matching property. Thus the
number of failures there after rounding is at most
$(1+2(d+1)/h)W_{\rm bad}$.

For every good $\eta$ and every $z\in[r-L]_0^K$ consider the
assignment $x\mapsto A(U_\eta(x),z)$. For each violated test
$(x,j)$ of this assignment take every $\sigma\in\Sigma$ and
$b\in\{1,\ldots,L-2\}^K$. Use $U,V,\sigma'$ from~\eqref{ord:align}
and put
\[
                b'=b+c_j(U,\sigma)-c_0(V,\sigma').
\]
This lies in $[L]_0^K$ since the difference of carries is in
$\{-1,0,1\}^K$. Compare the lifted test at $(\sigma,b,U,z)$
with the equality test for $j=0$ at $(\sigma',b',V,z)$.
Both tests exist. Their target periods are equal and in range,
and~\eqref{ord:align} gives equal target words. Their target
answers therefore coincide after rounding. At least one test
must fail, as illustrated in Figure~\ref{fig:agree}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
entry/.style={draw=ink,fill=ink!4,minimum width=3.2cm,minimum height=.73cm}]
\node[entry] (u) at (0,1.05) {$(\sigma,b,U,z)$};
\node[entry] (v) at (0,-1.05) {$(\sigma',b',V,z)$};
\node[entry,fill=pale,draw=sea] (a) at (8,1.05) {$(\sigma,b,W,z^*)$};
\node[entry,fill=pale,draw=sea] (b) at (8,-1.05) {$(\sigma',b',W,z^*)$};
\draw[->,thick,ink] (u)--node[above]{predicate $j$}(a);
\draw[->,thick,ink] (v)--node[below]{equality $0$}(b);
\draw[dashed,sea,thick] (a)--node[fill=white,inner sep=2pt]{same rounded answer}(b);
\node[ink] at (0,0) {$U=U_\eta(x),\ V=U_\eta(F_j(x))$};
\end{tikzpicture}
\caption{Decoding one violated test. The two targets have
the same word $W$ by \eqref{ord:align} and the same period
$z^*=z+b+c_j(U,\sigma)=z+b'+c_0(V,\sigma')$. The seeds can
differ. Only after rounding can we identify the target answers.}
\label{fig:agree}
\end{figure}

A lifted predicate test can occur in at most one comparison, since
its source and $j$ determine $\eta,x,z,\sigma,b$. A lifted equality
test can occur in at most $d$ comparisons. Indeed for given
$j\ge1$ its source determines $\eta$ from $V$, then
$x=F_j^{-1}(D(V))$, then $U=U_\eta(x)$. Inverting the seed
translation recovers $\sigma$ and the carry equation recovers $b$.
The fractions of admissible periods and offsets are
$(1-L/r)^K$ and $(1-2/L)^K$, each at least $9/10$. At least
$9/10$ of suffix tuples are good. Write $G$ for their number
and $\delta$ for the smallest decoded error. There are at least
\[
 \delta d|X|\cdot G\cdot(r-L)^K\cdot|\Sigma|\cdot (L-2)^K
 \ \ge\ (9/10)^3\delta dN
\]
comparisons. Each requires a failed test, counted at most $d$
times. Therefore
\[
  (9/10)^3\delta dN\le
            d\bigl(1+2(d+1)/h\bigr)W_{\rm bad}.
\]
There are at most $(a+d+1)N$ tests. This proves the stated bound
by trying all good suffix tuples and interior periods.
All lists have size polynomial in the input and output sizes.
Finally $K=O_B(k\log(k+1))$ and
$\log(rL)=O_B(\log(k+1))$, giving the claimed size estimate.
\end{proof}

\section{Clique on grounded paths and concave quadrilaterals}\label{sec:nonconvex}

A \emph{grounded} path has one endpoint on a fixed line and all its other
points in one of the open halfplanes bounded by that line, the same for
all paths. We give a polynomial reduction from arbitrary bipartite
two-variable constraint satisfaction to maximum clique. It uses two
straight segments per path. Any two paths are disjoint or have a single
proper crossing.

\begin{theorem}\label{grid:th:reduction}
Consider a bipartite constraint system with alphabet size at most $q$
on each side. Let $Z$ be the sum of the numbers of accepting answer pairs
over all tests. For $0<\eps\le1$ set $M=\lceil 2q^2/\eps\rceil$.
In time polynomial in the explicit input size and $M$, one can construct
the same graph on $N=M^2 Z$ vertices in each of the following forms.
\begin{enumerate}
\item Grounded one-bend paths with at most one crossing per pair.
\item Simple concave quadrilaterals, each with one vertex on the grounding
line, and with a common line through their interiors.
\end{enumerate}
All coordinates are rational with polynomial bit length. For polygons,
closed intersection, interior intersection and boundary intersection give
the same graph. If $\OPT$ is the maximum number of simultaneously
satisfied tests, its clique number satisfies
\[
                  M^2\OPT \ \le\ \omega\ \le\ (1+\eps)M^2\OPT .
\]
From any clique of size $z$ one can recover, in polynomial time, an
assignment satisfying at least $z/((1+\eps)M^2)$ tests.
\end{theorem}

The same graphs admit orthogonal representations on an
$O(N)\times O(N)$ integer grid (Appendix~\ref{grid:sec:orth}).

\begin{corollary}\label{grid:cor:hardness}
For each class in Theorem~\ref{grid:th:reduction} the following
hardness results hold.
\begin{itemize}
\item For every fixed $C>0$, approximation within $(\log N)^C$ is NP-hard.
\item If $\NP\not\subseteq\SUBEXP$, there is a constant $c>0$ for which
no polynomial-time algorithm approximates within
$2^{c(\log N)(\log\log\log N)/\log\log N}$ for all large $N$.
\item Under the Projection Games Conjecture, approximation within
$N^\delta$ is NP-hard for some constant $\delta>0$.
\end{itemize}
\end{corollary}

We prove the corollary in Section~\ref{grid:sec:hardness}. The last
part addresses the question of Fox and Pach~\cite[Theorem~5.1
and concluding remarks]{fp} even for curves with at most one
crossing per pair.

\subsection{An ordered grid}\label{grid:sec:grid}

If $Z=0$, use the empty graph and any assignment. Otherwise
the following construction has at least one record.

Our starting point is a grid of records. Each record $i$ has a row $r_i$,
a column $c_i$, a row answer $a_i$, a column answer $b_i$ and a unique
index $i$. Repetitions of the four data values are allowed. Each order
is total. Replace occupied row and column indices by their ranks starting
at one. For $N$ records let $u_i,v_i$ denote the increasing lexicographic
ranks, also starting at one, of
\[
          (r_i,a_i,-c_i,i)
        \qquad\text{and}\qquad
          (c_i,b_i,-r_i,-i),
\]
respectively. Form the graph in which two distinct records are adjacent if
\begin{equation}\label{grid:eq:grid}
   (r_i\ne r_j\ \text{and}\ c_i\ne c_j)
    \qquad\text{or}\qquad
    (u_i-u_j)(v_i-v_j)<0 .
\end{equation}
For $c_i<c_j$ in the same row, adjacency means $a_i\ge a_j$.
For $r_i<r_j$ in the same column, it means $b_i\ge b_j$.
Two identical records with different indices are adjacent by the
opposite signs of their indices. Inside one cell, arbitrary answer pairs
need not be adjacent.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.84cm,y=.74cm,font=\small]
\foreach \i in {0,1,...,6}{
  \foreach \j in {0,1,...,4}{
     \fill[sea!10] (\i+.04,\j+.04) rectangle (\i+.96,\j+.96);
  }
}
\foreach \i in {0,1,...,6}{
  \fill[clay!17] (\i+.04,2.04) rectangle (\i+.96,2.96);
}
\foreach \j in {0,1,...,4}{
  \fill[clay!17] (3.04,\j+.04) rectangle (3.96,\j+.96);
}
\fill[ink] (3.04,2.04) rectangle (3.96,2.96);
\node[text=white] at (3.5,2.5){$i$};
\foreach \x/\val in {0/7,1/6,2/5,4/4,5/4,6/1}{
 \node[clay] at (\x+.5,2.5){\val};
}
\foreach \y/\val in {4/6,3/5,1/3,0/2}{
 \node[clay] at (3.5,\y+.5){\val};
}
\draw[->,hint] (.2,5.22)--(6.8,5.22) node[midway,above]{Column order};
\draw[->,hint] (-.24,4.82)--(-.24,.18) node[midway,below,sloped]{Row order};
\begin{scope}[xshift=6.85cm]
\fill[sea!10](0,4)rectangle(.65,4.65);
\node[anchor=west] at (.87,4.33){Adjacent to $i$ for all answers};
\fill[clay!17](0,2.64)rectangle(.65,3.29);
\node[anchor=west,align=left] at (.87,2.96){Check one answer\\in the row or column};
\fill[ink](0,1.22)rectangle(.65,1.87);
\node[anchor=west,align=left] at (.87,1.55){Same cell\\check the two orders};
\node[anchor=west,sea] at (0,.27){Here $a_i=5$ and $b_i=3$.};
\end{scope}
\end{tikzpicture}
\caption{Vertices in a clique have weakly decreasing row answers from
left to right and weakly decreasing column answers from top to bottom.
The numbers show one compatible choice around $i$.}
\end{figure}

\blk{Why the grid is useful}
A constraint accepts pairs of answers, one per endpoint.
Put a record for each accepted pair in the cell of its endpoints.
An assignment gives a clique by using its common answers at all
occurrences of each variable. Conversely, a clique can change the answer
as it moves along the row of a variable. Repeating the whole array in
ordered blocks makes the cost of these changes negligible.
Section~\ref{grid:sec:decode} charges each discarded record to a single block.

\subsection{One bend and at most one crossing}\label{grid:sec:one}

Keil, Mondal, Moradi and Nekrich~\cite{kmmn} proved APX-hardness
for grounded one-bend paths, including a monotone subclass.
Our paths turn back towards the grounding line. This lets us
use the two arms to test the row and column orders separately.

\begin{lemma}\label{grid:lem:one}
Graph~\eqref{grid:eq:grid} has a polynomial-time representation by grounded
one-bend paths. Every adjacent pair has exactly one proper crossing and
no other contact. Every path meets $x=0$ in two points.
\end{lemma}

\begin{proof}
Use $x=-1$ as the grounding line. For each vertex $i$ we draw one segment
on $f_i$ from the grounding line to a positive abscissa $d_i$, and then
one on $g_i$ returning to $x=-\eta_i$, where $0<\eta_i<1$. Use
\[
\begin{array}{lll}
  f_i(x)=-K_i\Delta_i-W_i x, & -1\le x\le d_i, & d_i=\Delta_i/W_i,\\[2pt]
  g_i(x)=\eta_i-B_i x, & -\eta_i\le x\le d_i, &
  B_i=W_i(K_i+1+\eta_i/\Delta_i).
\end{array}
\]
They meet at height $-(K_i+1)\Delta_i$ at the bend.
The return lies strictly above the first segment elsewhere on their
common domain.

\blk{Parameters}
Let $R$ be the number of rows. Use
\[
 A=1000(N+1)^2,\qquad H=A^{R+2},\qquad
 W_i=(A+u_i)A^{r_i-1}.
\]
Put $t(c)=\min\{v_j:c_j=c\}$ for each occupied column. Set
\[
   K_i=10N+4(N-r_i)-2u_i/A,\qquad
   \Delta_i=H^{-8t(c_i)},\qquad
   \eta_i=H^{-8v_i-4}.
\]
We have $9N<K_i<14N$, $1<W_i<B_i<H$, and
$\eta_i\le H^{-4}\Delta_i$. All the numbers and endpoint coordinates
have $O(N^2\log(2N))$ bits. The order at $x=-1$ is the order of
$W_i$, hence that of $u_i$, since the $W_i$ are distinct integers and
$0<K_i\Delta_i<1$.

\blk{Different columns}
Suppose $c_i<c_j$. The scales give
\[
      \Delta_j\le H^{-4}\eta_i,\qquad
      \eta_j\le H^{-4}\Delta_j,\qquad d_j<d_i .
\]
At $x=d_j$ the bend of $j$ lies strictly between $f_i$ and $g_i$.
Indeed $f_i(d_j)\le-K_i\Delta_i<-(K_j+1)\Delta_j$ and
$g_i(d_j)\ge\eta_i-H\Delta_j>0$.
At $x=-\eta_j$, we have $f_i<0<g_j<g_i$ by the same scale separation.
Thus the return of $j$ misses both segments of $i$, by affine interpolation.
The first segments cross precisely when $u_i>u_j$.

It remains to compare $g_i$ and $f_j$. At the left end $x=-\eta_i$
of their overlap, the difference is
\[
                g_i-f_j=(1+B_i-W_j)\eta_i+K_j\Delta_j .
\]
If $r_j\le r_i$, then $W_j<2W_i<B_i$. If $r_j>r_i$, then
$W_j>(A/2)W_i>B_i+2$ and $K_j\Delta_j<\eta_i$.
Since the difference at $d_j$ is positive, this last pair crosses
exactly when $r_i<r_j$. These two possible crossings are mutually
exclusive. If the rows differ we get one, and in a common row we get
one just for an inversion of $u$ relative to $v$.

\blk{One column}
Suppose $c_i=c_j$ and $u_i<u_j$. Write
$\Delta=\Delta_i=\Delta_j$ and $\rho=W_i/W_j<1$. Then $d_j<d_i$.
Again the bend of $j$ lies strictly between the two segments of $i$, giving
\begin{equation}\label{grid:eq:bracket}
       f_i(d_j)<-(K_j+1)\Delta<g_i(d_j).
\end{equation}
Indeed the two strict inequalities follow from
\begin{equation}\label{grid:eq:k}
             1-\rho<K_i-K_j<(K_i+1)(1-\rho).
\end{equation}
For the first inequality in~\eqref{grid:eq:bracket} use
$f_i(d_j)=-(K_i+\rho)\Delta$. For the second use
$g_i(d_j)=-\rho(K_i+1)\Delta+(1-\rho)\eta_i$.
When $r_i<r_j$, we have $\rho<2/A$, $K_i-K_j\ge 4$ and
$K_i-K_j<4N+1$, giving~\eqref{grid:eq:k}. In the same row the small term
$-2u_i/A$ is important, since
\[
           1-\rho=\frac{u_j-u_i}{A+u_j},
   \qquad K_i-K_j=\frac{2(u_j-u_i)}A .
\]
This proves~\eqref{grid:eq:k} also in this case.

The first segments start in increasing order and remain so
at~$d_j$. At $-\eta_i$, the return of $i$ is positive while
$f_j<0$, since $W_j\eta_i<H^{-3}\Delta$. Similarly $g_j$ starts
above $f_i$. By~\eqref{grid:eq:bracket}, the only possible crossing
is between the returns.
At $x=-\min(\eta_i,\eta_j)$ the higher return is the one with
larger $\eta$, since their ratio of $\eta$ values is at least $H^8$
in one direction and both $B$ values are less than $H$. At $d_j$
the higher return is $g_i$. They cross exactly when $\eta_i<\eta_j$,
equivalently $v_i>v_j$, as required. All comparisons at the ends of
the tested intervals were strict, so every crossing is proper.
\end{proof}

\subsubsection{Four sides suffice}

Write the path of vertex $i$ as $P_iD_iQ_i$, with bend $D_i$.
Insert a point $C_i$ in the open triangle $P_iD_iQ_i$ very close to
$D_i$, and take the quadrilateral $P_iD_iQ_iC_i$ in this order.
It is simple, has a reflex angle at $C_i$, and contains the original
path on its boundary. Its two triangles with common side $C_iD_i$
lie within distance $\lVert C_i-D_i\rVert$ of the path. Hence a
sufficiently small choice creates no new intersections.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.06cm,y=.83cm,line join=round,line cap=round,font=\small]
\coordinate (P) at (0,3.5);
\coordinate (D) at (5,0);
\coordinate (Q) at (3.35,3.73);
\coordinate (C) at (3.98,1.5);
\fill[sea!17] (P)--(D)--(Q)--(C)--cycle;
\draw[hint,dashed] (0,-.18)--(0,3.99);
\draw[hint,dashed] (3.62,-.18)--(3.62,3.99);
\draw[clay,thick] (P)--(C)--(Q);
\draw[clay,densely dotted] (C)--(D);
\draw[sea,very thick] (P)--(D)--(Q);
\foreach \p/\pos in {P/left,D/right,Q/above}{
  \fill[ink] (\p)circle(1.65pt) node[\pos]{$\p_i$};
}
\fill[ink] (C)circle(1.65pt);
\node at (3.03,2.32){$C_i$};
\draw[hint,thin] (3.26,2.07)--(3.93,1.58);
\node[hint,below] at (0,-.15){$x=-1$};
\node[hint,below] at (3.62,-.15){$x=0$};
\node[sea] at (1.54,1.96){$f_i$};
\node[sea] at (4.80,2.20){$g_i$};
\begin{scope}[xshift=7.1cm]
\fill[sea!15] (0,1.8)--(4.65,1.8)--(4.65,1.33)--(0,1.33)--cycle;
\fill[clay!17] (1.1,.1)--(1.55,.1)--(3.35,3.65)--(2.9,3.65)--cycle;
\draw[sea,very thick] (0,1.8)--(4.65,1.8);
\draw[clay,very thick] (1.1,.1)--(2.9,3.65);
\fill[ink] (1.962,1.8)circle(1.7pt);
\draw[hint,->] (.46,2.85)--(1.88,1.88);
\node[hint,anchor=west] at (-.23,3.13){Proper crossing};
\node[hint,below] at (2.35,-.15){Local view};
\end{scope}
\end{tikzpicture}
\caption{Closing a path near its bend. The quadrilateral is widened
for visibility. The two interior halfplanes at a proper crossing share
an open sector.}
\end{figure}

\noindent
Every old crossing remains on both boundaries. Near the crossing the
two polygons occupy open halfplanes locally on their respective interior
sides, so their interiors intersect. Also $x=0$ meets each polygon's
interior. Take $C_i$ on the median from $D_i$, with a common small
dyadic fraction of its length.
Halving and testing disjoint pairs takes polynomial time, since
positive distances between rational segments have inverse-exponential
lower bounds in their bit length by the point-to-segment distance formula.

\subsection{Encoding and decoding the tests}\label{grid:sec:decode}

The variables of the given instance form two ordered sets $U,V$.
Each test $e$ has endpoints $u\in U,v\in V$ and an explicit set of
accepted pairs $A_e\subseteq[q]\times[q]$. Renumber answers locally
and pad alphabets to $[q]$ if necessary. Parallel tests are allowed.
Let $Z=\sum_e |A_e|$. Empty relations contribute nothing to the number
of satisfied tests. If $Z=0$, return the empty graph.

For any positive integer $M$, take row variables $(s,u)$ and column
variables $(t,v)$ in lexicographic order, with $s,t\in[M]$.
For every block pair $(s,t)$ and every $(a,b)\in A_e$ add a record
\[
               \big((s,u),(t,v),a,b\big).
\]
Keep the test identity even for identical records. There are $M^2Z$
records. From any assignment satisfying $p$ tests, take in every
block pair the $p$ records corresponding to its answers on the
satisfied tests. They form a clique by~\eqref{grid:eq:grid}, including
coincident answer pairs of parallel tests. Thus $\omega\ge M^2\OPT$.

\begin{lemma}\label{grid:lem:decode}
From any clique of size $z$, one can find $M^2$ assignments whose total
number of satisfied tests is at least $z-2MZ$.
\end{lemma}
\begin{proof}
For each block pair $(s,t)$, assign to $u$ the largest row answer at
$(s,u)$ in a selected record of that block pair. Assign to $v$ the
largest column answer at $(t,v)$ analogously. Use defaults at variables
with no such record.

Fix an original test $e=uv$, an accepted pair $(a,b)$ for it, and a
row block $s$. Among the $M$ copies indexed by $t$, at most one selected
copy can fail to match the decoded row answer. Indeed if the pair is
selected in block $t_1$, then every selected record in the same row
in any block $t_2>t_1$ has row answer at most $a$. If the pair is
selected in $t_2$ as well, the maximum in $t_2$ must be $a$.
Thus only the first occurrence can fail. Summing costs at most $MZ$.

Interchanging the sides costs at most another $MZ$. Every remaining
record certifies a satisfied test. In one block pair, at most one
surviving record per test is possible, because both answers are fixed
by the decoded assignment. This proves the bound.
\end{proof}

\blk{Finishing Theorem~\ref{grid:th:reduction}}
Independent uniform answers satisfy $Z/q^2$ tests in expectation.
By fixing answers successively to maximize the conditional expectation
we can attain this lower bound deterministically. Take the best of
that assignment and those in Lemma~\ref{grid:lem:decode}. Its score $p$ satisfies
\[
                    p\ge Z/q^2,\qquad
                    z/M^2\le p+2Z/M\le(1+\eps)p.
\]
Applying this to a maximum clique gives the claimed upper bound too.
The explicit constructions prove the running time. In particular one may
discard unused labels, so the alphabet bound needed in the construction
is polynomial in the size of the constraint system.\hfill$\square$

\subsection{Hardness consequences}\label{grid:sec:hardness}

We prove Corollary~\ref{grid:cor:hardness}.

Use binary logarithms. A projection game is a bipartite system in which
an answer on the first side determines the required answer on the second.
Its value is the largest fraction of tests satisfied by a single assignment.
We use $\eps=1$ in Theorem~\ref{grid:th:reduction}.
For an instance of size $n$ with polynomially many tests and polynomial
alphabet, $N\le n^{C_0}$ for some fixed $C_0$.
A factor $F(N)$ for maximum clique therefore gives a factor $2F(N)$
for the number of satisfied tests. A gap between value one and value
at most $\theta$ gives clique bounds $M^2m$ and $2\theta M^2m$,
respectively, where $m$ is the number of tests.

\blk{Parallel tests and weights}
If a source game gives normalized probabilities $p_e$ to its $m$ tests,
take $\lceil m p_e/\theta\rceil$ copies of test $e$.
Value one is preserved and value at most $\theta$ becomes at most
$2\theta$, since the denominator is at least $m/\theta$ and the
number of additional copies from rounding is at most $m$.
One may replace $1/\theta$ by an integer upper bound within a factor
two. The resulting constant factor has no effect on the bounds below.
For $t$ repetitions the instance still has size $n^{O(t)}$.

\blk{NP-hardness and repetition}
Dinur and Steurer~\cite[Corollary~1.4]{ds} give NP-hardness of
distinguishing value one from value at most $(\log n)^{-a}$ for
each fixed $a>0$, with alphabet size at most $n$. Taking $a>C$
proves the polylogarithmic assertion since $\log N=O(\log n)$.

Now take $a=1$ and repeat the game $t$ times independently. By
\cite[Corollary~1.3]{ds}, the value in the soundness case is at most
\[
             \theta_t=(4/\log n)^{t/4}
                        =2^{-\Omega(t\log\log n)}
\]
for sufficiently large $n$, while value one is preserved.
Constructing the game, listing all accepting tuples and applying our
reduction takes $n^{O(t)}$ time, with $N\le n^{O(t)}$.

Suppose $\NP\not\subseteq\SUBEXP$, where
$\SUBEXP=\bigcap_{b>0}\mathsf{DTIME}(2^{n^b})$.
For some $\beta>0$, the initial NP-hard promise problem therefore
admits no $2^{O(n^\beta)}$-time algorithm. Otherwise its polynomial
reductions would put every language in $\NP$ in $\SUBEXP$.
Take $t=\lceil n^{\beta/2}\rceil$. Since $x\log\log x/\log x$ is
eventually increasing,
\[
       \frac{(\log N)\log\log\log N}{\log\log N}
           = O_\beta(t\log\log n).
\]
For sufficiently small positive $c$, the asserted approximation would
separate the two cases in time $n^{O(t)}=2^{o(n^\beta)}$, a contradiction.
Bounded $N$ can be handled by exhaustive search.

\medskip\noindent
For completeness, with $\NP\not\subseteq\QP$ and any fixed
$0<\gamma<1$ this also rules out a quasipolynomial-time
$2^{(\log N)^{1-\gamma}}$ approximation. Take
$t=\lceil(\log n)^{2/\gamma}\rceil$. Then
$(t\log n)^{1-\gamma}=o(t)$ and all running times remain quasipolynomial.

\blk{Projection Games Conjecture}
Use the polynomial-soundness consequence of Moshkovitz's
conjecture~\cite[Conjecture~2.2]{pgc}. Under that conjecture, for some $b>0$ it is NP-hard to
distinguish value one from value at most $n^{-b}$ in projection games of
size $n$ with polynomial alphabet. Polynomial changes to the definition
of size only change the constant. Choose $0<\delta<b/C_0$. For
large $n$, $2N^\delta<n^b$, proving the last assertion.

\subsection{The role of nonconvexity}

The two arms of the one-bend path perform different comparisons.
Different columns use a crossing of two first segments or a crossing
between a return and a first segment. Within a column the only possible
crossing is between the returns. Filling the gap between each pair of arms
would destroy this distinction. In particular the argument does not
apply to triangles or straight segments. The quadrilateral realization
uses a single reflex vertex per object.

\section{Open problems}
Several interesting questions remain open.
Can we approximate maximum-weight independent set on segments
within a factor of $(\log\log(4n))^{O(1)}$ in polynomial time?
We believe that even a PTAS may be possible. Can our approximation
guarantees for independent set be extended to string graphs?

On the hardness side, can we rule out a polylogarithmic approximation
for maximum clique on segments under $\mathrm P\ne\NP$ alone?
For concave quadrilaterals, Corollary~\ref{grid:cor:hardness} already
rules out every polylogarithmic approximation unless $\mathrm P=\NP$.
Can we establish hardness of approximation within $n^\delta$ for some
constant $\delta>0$ under an assumption weaker than the Projection
Games Conjecture?

\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\raggedright

\endgroup

\clearpage
\appendix
\section{An orthogonal representation on a linear grid}\label{grid:sec:orth}

The graph of records in Section~\ref{grid:sec:grid} also has a
representation on an $O(N)\times O(N)$ integer grid. Each record
gives a grounded orthogonal path with five bends, and any two
paths cross at most once. Thickening the paths gives simple
orthogonal polygons with fourteen sides. Thus all three hardness
bounds in Corollary~\ref{grid:cor:hardness} hold for both classes.

Use a square $[0,D]^2$ with $D=2N+1$. Rank together the following
$2N$ triples, taking the two ranks for record $i$ as $W_i,E_i$. Use the triples
\[
                       (r_i,0,u_i),\qquad(r_i,1,u_i).
\]
Independently rank $(c_i,0,v_i),(c_i,1,v_i)$ together to obtain
$S_i,T_i$. Write $d_i=4D-v_i$. These symbols are local to this section.
Dropping the index $i$, the path visits the points
\[
       (0,W),\ (S,W),\ (S,-d),\ (D+d,-d),\
       (D+d,D+d),\ (T,D+d),\ (T,E).
\]
It is simple since $S<T$ and $W<E$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.77,font=\small,line join=round,line cap=round]
\foreach \X/\W/\E/\lab in {0/1.65/2.45/{Same row},8.7/3.02/3.5/{Later row}}{
 \begin{scope}[xshift=\X cm]
 \fill[hint!5] (0,0)rectangle(4.5,4.5);
 \draw[hint,dashed] (0,0)rectangle(4.5,4.5);
 \draw[sea,very thick] (0,.9)--(.78,.9)--(.78,-1.03)--(5.52,-1.03)
       --(5.52,5.52)--(1.76,5.52)--(1.76,2.19);
 \draw[clay,very thick] (0,\W)--(2.62,\W)--(2.62,-.51)--(5.01,-.51)
       --(5.01,5.01)--(3.65,5.01)--(3.65,\E);
 \fill[sea] (1.76,2.19)circle(2.15pt);
 \fill[clay] (3.65,\E)circle(2.15pt);
 \node[left,sea] at (0,.9){$i$};
 \node[left,clay] at (0,\W){$j$};
 \node[hint] at (2.76,-1.53){\lab};
 \end{scope}
}
\draw[ink] (10.46,3.02)circle(.16);
\end{tikzpicture}
\caption{Schematic drawing for $c_i<c_j$ and $W_i<W_j$.
The outer portions are nested. Increasing the row of $j$ moves its
west segment past the free end of $i$.}
\end{figure}

Suppose $v_i<v_j$. Then $S_i<S_j$, $T_i<T_j$ and $d_i>d_j$.
Outside the square the connections are nested and disjoint. In the
square the west segment of $i$ cannot reach either vertical segment of
$j$. The west segment of $j$ meets the lower vertical segment of $i$
exactly when $W_j<W_i$, equivalently $u_j<u_i$. It meets the upper
vertical segment of $i$ exactly when $W_j>E_i$ and $S_j>T_i$,
equivalently $r_j>r_i$ and $c_j>c_i$. These are mutually exclusive
proper crossings. Indeed, when both coordinates differ, $v_i<v_j$
forces $c_i<c_j$ and either $r_j<r_i$ gives the first crossing or
$r_j>r_i$ gives the second. In a common row or column only the
first crossing is possible. This is exactly~\eqref{grid:eq:grid}.

Take the closed $\ell_\infty$-neighborhood of radius $1/4$ of each
path. Nonconsecutive segments in a path are at distance at least one,
as are segments of disjoint paths, by integrality. Thus each widened
path is a simple orthogonal polygon. Its five bends give two corners
each, and its ends four more. At a crossing the two strips overlap in
their interiors and their boundaries cross, since each crossing is at
distance at least one along either segment from its endpoints.
Scaling by four gives the claimed grid.

\end{document}